\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,fullpage}
\usepackage[shortlabels]{enumitem}
\usepackage[pagebackref,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\quad#2\fi}

\hypersetup{pdftitle={Loops and mirrors: the projective case},pdfauthor={Loops and Mirrors project}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\sZ}{\mathcal Z}
\providecommand{\llbracket}{\mathopen{[\![}}
\providecommand{\rrbracket}{\mathclose{]\!]}}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\sL}{\mathscr L}
\newcommand{\sC}{\mathscr C}
\newcommand{\sP}{\mathscr P}
\newcommand{\sB}{\mathscr B}
\newcommand{\sR}{\mathscr R}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\LH}{\mathrm{LH}}
\newcommand{\QH}{\mathrm{QH}}
\newcommand{\can}{\mathrm{can}}

\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\holim}{\operatorname*{holim}}
\newcommand{\fib}{\operatorname{fib}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ba}{\mathbf a}
\newcommand{\one}{\mathbf 1}
\newcommand{\Lplus}{\Lambda_{+}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pt}{\mathrm{pt}}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\makeatletter
\renewcommand*\l@section{\@tocline{1}{0pt}{1pc}{}{\small}}
\makeatother
\title{Loops and mirrors: the projective case}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
Loop cohomology for smooth affine complex varieties was introduced
in \emph{Loops and mirrors} \cite{LM} to give an algebraic interpretation
of symplectic cohomology in terms of formal loops. The intrinsic loop mirrors constructed from it came with mirror certificates and were shown to agree with  Gross-Siebert enumerative mirrors. In this article we consider the projective case. For a smooth projective complex variety and a simple normal crossings
boundary supporting an ample divisor, we construct loop cohomology
by deforming the formal-loop complexes of the complement.
We conjecture that the resulting algebra recovers small quantum
cohomology. For a Fano variety with anticanonical boundary we construct
a multiplicative spectral sequence from the loop cohomology of
the complement to that of the polarized pair. Its first differential
is the BV bracket, up to sign,
with the weighted loop potential, a sum of loop theta functions with
boundary coefficients. If the boundary is maximal and the loop
mirror of the complement is smooth, the spectral sequence degenerates
at the second page and identifies the loop cohomology of the pair,
after a change of coefficients, with
the Jacobian algebra of this potential. By transfer, we obtain this mirror
certificate also for the enumerative LG mirror of the pair arising from the Gross-Siebert construction. 
\end{abstract}
\maketitle
\begingroup\small\setlength{\baselineskip}{11pt}\tableofcontents\endgroup

\section{Introduction}
Loop cohomology for a smooth affine complex variety $X$ was introduced
in \emph{Loops and mirrors} \cite{LM} to give an algebraic interpretation
of symplectic cohomology in terms of formal loops. Collision of formal
loops defines the fusion product on $\LH^*(X)$. The Loop--Floer
conjecture for affine varieties \cite[Conjecture~1.3]{LM} predicts
that this algebra is isomorphic to symplectic cohomology. A proof is proposed in
\cite[Theorems~1.1 and~1.2]{LF}. For affine $X$ we use
the $\Z/2$-grading on loop and symplectic cohomology unless we
specify a nowhere-vanishing volume form $\Omega$ on $X$, which
determines a $\Z$-grading.

In this article we construct loop cohomology for smooth projective complex
varieties using formal loops, and conjecture that it is isomorphic to small quantum
cohomology.  

This shapes the general point of view of the project that started with \cite{LM}, namely, that our formal-loop cohomology theory
should give a direct algebraic
interpretation of Floer theory in algebraic geometry,
and recovers enumerative approaches to mirror symmetry.
For instance, in the affine case, the polyvector comparison of \cite[Theorem~1.8]{LM} with loop cohomology provides a mirror certificate for a smooth affine loop mirror when $X$ admits a polarized log Calabi-Yau compactification with maximal boundary, and
\cite[Theorem~1.9]{LM} identifies its coordinate ring
$\LH^0_\Omega(X;\C)$ with the Gross--Siebert algebra after setting
all curve monomials to one. This transfers the mirror certificate to the
enumerative mirror. The identification of loop cohomology with symplectic cohomology for affine varieties
\cite[Corollaries~1.4 and~1.5]{LF} then gives genuine mirror symmetry results about
symplectic cohomology. 

In the projective case, we construct  the loop potential from
the components of the boundary. Suppose that $M$ is Fano,
that $D$ is a reduced SNC anticanonical divisor with maximal
boundary, and that $A=kD$ is very ample. If the loop mirror
of $X=M\setminus D$ is smooth, we prove here a mirror certificate
identifying the Jacobian algebra of the weighted loop potential
with the loop cohomology of the polarized pair, after a change
of coefficients. By transfer, we obtain
the same mirror certificate for the enumerative Landau--Ginzburg
mirror of the pair arising from the Gross--Siebert construction.

We use the term \emph{loop cohomology} both for the theory of
smooth affine varieties introduced in \cite{LM} and for the theory
of smooth projective varieties constructed here. We usually
distinguish the two by specifying the variety or polarized pair.
When comparing them we occasionally speak of affine and compact
loop cohomology, respectively.

To state the results, let $M$ be a smooth connected projective complex variety of
dimension $n>0$, $D=\sum_{i=1}^rD_i$ a reduced simple normal
crossings (SNC) divisor with irreducible components $D_i$, and
$A=\sum_i k_iD_i$ very ample, with $k_i$ positive integers. We call
$(M,D,A)$ a polarized pair and put $X=M\setminus D$. It suffices
that $D$ support an ample divisor, since we may take a multiple.
We construct the loop cohomology algebra $$\LH^*(M,D,A;\Lambda)$$
of the polarized pair by deforming the marked loop complexes of
fusion after adjoining numerical curve labels.
Here $\Lambda$ is the completed ring of effective curve classes. We use the ample degree of a curve to define a filtration and its
anticanonical degree for the grading.

The construction is motivated by the deformations of symplectic
cochains of Borman, Sheridan and Varolgunes
\cite[Theorems~B and~C]{BSV} and the boundary Maurer--Cartan
element of Borman, El Alami and Sheridan
\cite[Construction~A and Theorem~C]{BEAS}.
Both works assume positive monotonicity and a relation
\[
                 2c_1(TM)=\sum_i\lambda_i[D_i]
\]
with positive rational weights $\lambda_i$. The convergence
of the spectral sequence in \cite[Theorem~C]{BSV} and the
recovery of quantum cohomology by the Maurer--Cartan
deformation in \cite[Theorem~C]{BEAS} require in addition
$\lambda_i\leq 2$. Without this last condition, the latter
deformation is conjectured to compute the relative symplectic
cohomology of the skeleton of the complement
\cite[Conjecture~1.1]{BEAS}, which can differ from the quantum
cohomology of the compactification.

Both works anticipate generalizations to the Calabi--Yau
case \cite[Remark~1.8]{BSV}, \cite[\S1.4]{BEAS}, and further
generalizations are discussed in \cite[Remark~1.29]{BSV}.
A construction recovering the full quantum cohomology algebra
for arbitrary polarized pairs as above is left open even
at the conjectural level.

One of our motivations is to formulate such a construction
using formal loops. We impose no positivity assumption on
the anticanonical bundle and no relation between its class
and the classes of the boundary components. The polarization
controls the filtration independently of the anticanonical
class, which controls the grading. We will see that even
when the loop cohomology of the complement vanishes, the
collision families used to construct it can retain enough
information to recover the quantum cohomology of the
compactification. Since our construction contains a few novel techniques, we devote a good portion of this introduction to explaining it.


\subsection{Collisions and curve classes} We denote by $\sL X$ the formal-loop space.
A formal loop, henceforth simply a loop, in $X$ is a map from a punctured formal disk to $X$.
Over a field $F\supset\C$, with local coordinate $w$, it is a point
of $X(F(\!(w)\!))$. Properness extends the loop uniquely to an arc
in $M$. Its value at the origin is the \emph{center} of the arc. 
Embed $M$ by $A$ so that one homogeneous coordinate cuts out $A$.
Dividing the other coordinates by this one gives affine coordinates
$g_\nu$ on $X$. The pole stages $F_m\sL X\subset \sL X$ have $F$-points
\[
 (F_m\sL X)(F)=
 \{\gamma\in X(F(\!(w)\!)):w^m g_\nu(\gamma)\in F\llbracket w\rrbracket
                            \text{ for every }\nu\},\qquad m\ge0.
\]
In particular $F_0\sL X=\sL^+X$ is the arc space of $X$.
Write $B_m(X)$ for the normalized Borel--Moore complex of
$F_m\sL X$ with complex coefficients of \cite{LM}, obtained using Drinfeld's finite factors and volume indices. The closed  inclusions between the pole stages
give proper trace maps
\[
 B_0(X)\longrightarrow B_1(X)\longrightarrow B_2(X)
                         \longrightarrow\cdots .
\]
Their homotopy colimit is by definition the loop complex $B(X)$ of $X$ and loop cohomology was defined in \cite{LM} as
$\LH^*(X;\C):=H^*(B(X))$. We write $B_{\Omega,m}(X)$, 
$B_\Omega(X)$, $\LH^*_\Omega(X;\C)$ when we need to insist on the relevance of $\Omega$.

The collision families of loops
parametrize loops placed at marked points of a common source line together with simultaneous morphisms into $X$. \emph{Collision} is a term introduced in \cite{LM} to replace the technical-sounding ``factorization monoids'' of
Kapranov and Vasserot who introduced these families in \cite{KV}. This was combined in \cite{LM} with pole bounds, finite factors, and volume indices, to define the fusion product on loop cohomology. For two marked
points with pole bounds $m$ and $m'$ on the source line, the fiber in such collision family is
$F_m\sL X\times F_{m'}\sL X$ while the points are distinct and
$F_{m+m'}\sL X$ when they coincide. Normalized Borel-Moore specialization 
gives
the \emph{fusion} map
$B_m(X)\otimes B_{m'}(X)\to B_{m+m'}(X)$
from which the product on $\LH^*(X;\C)$ is defined in \cite{LM}.

To obtain all pole stages of $B(X)$ and the fusion maps it suffices to use marks
of pole bounds one and zero, allowing points to carry multiple marks if necessary.
A \emph{pole mark} contributes one to the bound at its position on the source line
$\A^1_w$. An \emph{evaluation mark} contributes zero and specifies
a point at which we wish to evaluate the extended arc. In particular
a point carrying $m$ pole marks and any number of evaluation marks
has pole bound $m$.

We would like now to use these same collision families to recover
the cohomology of $M$ and deform its cup product. 
Consider first an evaluation mark $*$ fixed at $0$ on the
source line. The corresponding loop space is $\sL^+X$.
Evaluation at the center of the arc gives a map
\[
 H^*(M;\C)\longrightarrow H^*(\sL^+X;\C)
                     \simeq H^*(X;\C),
\]
which is simply restriction to $X$. We lose, for instance,
all the divisor classes $[D_i]$.
There is however a way for the center at $*$ to reach $D$
using the collision families of \cite{LM}. Allow a pole mark
to move at $s$. The fiber is $\sL^+X\times F_1\sL X$ for
$s\ne0$ and $F_1\sL X$ for $s=0$. When the marks collide,
the loop at $*$ may acquire a pole, and the center of its
extension to $M$ may lie on $D$.

This suggests that we should represent a class on $M$ by
a compatible system of cocycles on the collision families
with one fixed evaluation mark and arbitrarily many moving
pole marks. Away from the evaluation mark we prescribe
cocycles describing contacts with $D$. Wherever the moving
marks are separated from the evaluation mark, we take the
exterior product of these cocycles with the pullback of
the given class by evaluation at $*$.

In the affine construction we specialize such exterior
products to the collision fiber to define fusion. Here we
ask how to \emph{extend} them over the whole collision
family. The extension can carry information supported on
the collision locus even when the prescribed exterior
product represents the zero class. It is precisely this
possibility that will allow us to recover the cohomology
of $M$ (Theorem~\ref{thm:fil}).

What happens to the contact with $D$ when a pole disappears?
Can we still evaluate at $*$ by taking the center of the
limiting loop? Both questions arise with a single pole mark.

\emph{A collision on the affine line.}
Take $M=\PP^1$, $A=D=\{\infty\}$ and $X=\A^1$. In the affine
coordinate $Y/X_0$ consider the two-parameter family
\[
                         f_{s,r}(w)=\frac{r}{w-s}.
\]
Over the $(s,r)$-plane this defines a morphism to $X$ from
the punctured formal neighborhood of the sections $w=0$ and
$w=s$ of $\A^1_w$. Multiplication by $w-s$ clears the allowed
pole even when the sections coincide.
For $r=1$ the pole persists. As $s\to0$, the value $-1/s$
at $*$ tends to $\infty$ in $M$, the center of the arc
extending $1/w$. For $r=-bs$ with $b\in\C^\times$ we have
\[
                 f_{s,-bs}(0)=b\quad(s\ne0),\qquad f_{0,0}(w)=0.
\]
The pole disappears, and the center of the limiting arc is $0$
for every $b$. Thus taking centers does not commute with
specialization in this family.
To find the missing contact, keep the path $r=-bs$ and
consider the rational map $(s,w)\mapsto[w-s:-bs]$ to $M$.
It has a base point at the origin of the $(s,w)$-plane.
Blow up this base point. In the coordinate $u=w/s$ the
exceptional line maps to $M$ by
\[
                            u\longmapsto\frac{b}{1-u}.
\]
The strict transforms of the evaluation and pole sections meet
this line at $u=0$ and $u=1$, with images $b$ and $\infty$.
The strict transform of the special fiber meets it at
$u=\infty$, with image $0$.
Thus the exceptional curve carries both the missing contact
and the limiting evaluation.

The first path shows how the evaluation mark can reach
$\infty$ and hence detect the point class. Along the second,
the limiting loop alone tells us neither that a curve of degree
one appeared nor which value $b$ to record at $*$. We retain
the curve class by labelling the loop and the limiting value
by taking the closure of the graph of evaluation. We explain
the two constructions in turn.

\emph{The curve class of a collision.}
In a one-parameter family, consider the distinct marked
positions $x$ that coalesce at a given point of the special fiber.
Resolve the rational map to $M$ from the completed source
surface by point blowups. Let $\alpha$ be the numerical class
of the pushforward of the exceptional part of the special fiber,
with its multiplicities. Write $v_{x,i}^{\rm gen}$ for the
contact order of the incoming arc at $x$ with $D_i$, and
$v_i^{\rm sp}$ for that of the arc on the remaining disk.
Intersecting with $D_i$ gives (Lemma~\ref{lem:wedge})
\begin{equation}\label{eq:balance}
 \underbrace{\sum_x v_{x,i}^{\rm gen}}_{\text{incoming contact}}
   =\underbrace{v_i^{\rm sp}}_{\text{remaining contact}}
    +\underbrace{D_i\cdot\alpha}_{\text{exceptional contribution}} .
\end{equation}
For the two paths above we get $1=1+0$ and $1=0+1$, respectively.

The maximum pole order of the affine coordinates $g_\nu$ is
$\sum_i k_i v_i$ for contact vector $v=(v_i)_i$
(Lemma~\ref{lem:separate-marks}). Thus the sum of the incoming
pole orders drops by $A\cdot\alpha$, even though an individual
$D_i\cdot\alpha$ can be negative. The intersections with all
$D_i$ together need not determine $\alpha$. For the boundary $x=y^2$ of
bidegree $(1,2)$ on $\PP^1_x\times\PP^1_y$, two families in
Section~\ref{sec:degree} have the same limiting loop and the
same drop of two. One gives twice the class of the $x$-ruling
and the other the class of the $y$-ruling.

\emph{Numerical curve labels.}
Let $E$ be the monoid of effective integral one-cycles on $M$
modulo numerical equivalence, including zero. At each distinct
marked point carrying $m$ pole marks we record a label $\beta\in E$
accounting for the unused pole bound. We allow all solutions of
the first equation below. The second specifies how the labels
specialize when points coalesce (Definition~\ref{def:sheets}).
\begin{equation}\label{eq:summary}
 m=\sum_i k_i v_i+A\cdot\beta,\qquad
 \beta_{\rm out}=\sum_x\beta_x+\alpha .
\end{equation}
By \eqref{eq:balance} the output label satisfies the first
equation with the sum of the incoming bounds. We call
$d(\beta)=A\cdot\beta$ the \emph{pole loss} at the point.
The total pole loss is the sum over distinct marked points,
and the \emph{weight} is the total number of pole marks.
For $f_{s,-bs}$ the weight stays one, the pole loss increases
from zero to one and the output label is $[\PP^1]$.

Write $Q^\beta$ for the monomial recording $\beta$, with
$Q^\beta Q^\gamma=Q^{\beta+\gamma}$. We use the coefficient ring
\[
 \Lambda=\prod_{\beta\in E}\C Q^\beta,\qquad
 |Q^\beta|=2c(\beta),\qquad c(\beta)=c_1(TM)\cdot\beta .
\]
This is the completion of $\C[E]$ by ample degree $d$. Only finitely
many classes have bounded ample degree (Lemma~\ref{lem:bounded-degree}).
Write $\Lplus$ for the series with zero constant term. We use ordinary
cohomological degrees on $H^*(M;\C)$. The loop cohomology of
$(M,D,A)$ and the small quantum cohomology of $M$ have the total
$\Z$-grading $|uQ^\beta|=|u|+2c(\beta)$. Over $\Lambda$ we take
the inverse limit of the graded truncations in ample degree, so
a series may have infinitely many homogeneous components.

\subsection{The loop complex of a polarized pair}
We return to the extension problem of Section~1.1, now
on the collision families with numerical curve labels.
Fix an evaluation mark $*$ at $0$ and allow an arbitrary
number of pole marks to move on the source line.

Starting with a cocycle on $\sL^+X$, we wish to extend
its exterior product with prescribed cocycles at the
moving pole marks from the locus where these marks are
separated from $*$ to the entire collision family.
We require these extensions to be compatible with
separation into groups of marks.

We first construct the complex of such extensions for
a given system of prescribed cocycles, called a
\emph{boundary system}. We then use evaluation in $M$
to construct a family of boundary systems $b(t)$ and
hence a family of complexes $\sC_t$.

\emph{The complexes on the collision families.}
For finite sets $I$ of pole marks and $J$ of evaluation marks,
write
\[
 \sZ^{\rm num}_{I;J}\longrightarrow
 \sZ_{I;J}=\sZ_{I\sqcup J,(\one_I,0_J)}
\]
for the map forgetting the labels in \eqref{eq:summary}.
The target is the collision family of \cite[Definition~6.4]{LM}
with the indicated bounds (Definition~\ref{def:poles}).
As in \cite{LM}, we work locally with a finite factor $Y$,
keeping only the coordinates needed for the positions, contact
conditions and evaluations.
Adjoining the labels gives a space $\widehat Y$ proper over $Y$
with finite fibers (Proposition~\ref{prop:finite-charts} and
Lemma~\ref{lem:finite}). The normalized Borel--Moore complexes
on these factors are graded cohomologically and independent of
the choice of presentation (Definition~\ref{def:chains} and
Lemma~\ref{lem:chains}).

When $m$ pole marks coincide at $0$, write $B_m^{\rm num}$ for
the resulting one-point complex (Definition~\ref{def:index}).
For $\PP^1$ with $D=A=\{\infty\}$ put $\ell=[\PP^1]$ and
$q=Q^\ell$. For a label $\beta=d\ell$ and contact order $v$,
\eqref{eq:summary} reads $m=v+d$. Thus every loop in
$F_m\sL\A^1$ has a unique label at weight $m$. The first two
weights give the following strata.
\[
\begin{array}{c|c|c|c|l}
 \text{Weight }m & \text{Contact }v & \text{Pole loss }d
       & \text{Label} & \text{Loop}\\ \hline
 0&0&0&0&\text{an arc in }\A^1\\
 1&1&0&0&\text{a loop with a simple pole}\\
 1&0&1&\ell&\text{an arc in }\A^1
\end{array}
\]
The last two rows describe the limits along $r=1$ and $r=-bs$,
respectively. The constant loop $0$ occurs in both the first
and last rows, with different labels.

In general a loop can have several labels, as in the example
of the two rulings, or none. For instance, change the boundary
on $\PP^1$ to $D=A=\{0\}+\{\infty\}$. The constant loop $1$
belongs to $F_1\sL\mathbb G_m$, but a label would require
$1=2\deg\beta$.

For each allowed pair $(v,\beta)$ the corresponding stratum
is the locus $\sP_v$ of arcs of exact contact $v$ from
\cite[(9)--(10)]{LM}. Its normalized complex is
\[
 B_m^{\rm num}(v,\beta)\simeq
 C^*(\sP_v;\C)[-2(|v|+c(\beta))],\qquad |v|=\sum_i v_i
\]
by Proposition~\ref{prop:site-actions}. The full complex also
records how these strata specialize. At weight zero we retain
one evaluation mark at $0$ and get $B_0^{\rm num}\simeq C^*(X;\C)$.

\emph{The moving marks.}
Two groups of marks are \emph{separated} if their sets of
positions are disjoint. Repetitions within a group are allowed.
On the open locus of separation the family factors. Which
cocycle do we use when several moving marks coincide away
from $0$?

A \emph{boundary system} $b$ supplies a symmetric degree-zero
cocycle $b_I$ on $\sZ^{\rm num}_{I;\varnothing}$ for every $I$,
with $b_\varnothing=1$. For $I=I_1\sqcup I_2$ it includes
coherent homotopies
\[
          b_I|_U\simeq(b_{I_1}\boxtimes b_{I_2})|_U
\]
on the opens $U$ separating the two groups. Thus $b_{\{1,2\}}$
extends the exterior product of two one-mark cocycles across
the diagonal. A path of systems is a gauge path
(Definition~\ref{def:mc}).

\emph{The fixed evaluation mark.}
Fix $b$ and put $*$ at $0$. The \emph{pointed complex} $\sR_b$
records compatible extensions of a variable input
$x_\varnothing\in B_0^{\rm num}$. A cocycle consists of symmetric
cocycles $x_I$ on $\sZ^{\rm num}_{I;\{*\}}$ with $*$ fixed,
together with coherent homotopies
\[
 x_I|_U\simeq(x_{I_1}\boxtimes b_{I_2})|_U
\]
on the opens $U$ separating $I_1\sqcup\{*\}$ from $I_2$
(Definition~\ref{def:root}). Only the factor containing $*$
depends on $x$. This makes the extension problem linear.

Write $w_i$ for the position of pole mark $i$.
For one pole mark we extend $x_\varnothing\boxtimes b_{\{1\}}$
across $w_1=0$. For two, the prescription on $w_1,w_2\ne0$ is
$x_\varnothing\boxtimes b_{\{1,2\}}$, including on $w_1=w_2$.
Near $w_1=0$ with $w_2\ne0$ we use $x_{\{1\}}\boxtimes b_{\{2\}}$,
and similarly with the marks exchanged. Only the origin remains.

In general let $R_m$ record these data through weight $m$.
Outside the origin of $\C^m$ at least one group separates from
$*$. Thus $b$ and the data through weight $m-1$ prescribe a
cocycle there, up to the specified homotopies. Over the origin
all $m$ pole marks coincide with $*$. On each finite factor
the localization triangle identifies the fiber of restriction
to the open complement with the chains supported over the
origin. Thus
\[
 R_0=B_0^{\rm num},\qquad
 \fib(R_m\longrightarrow R_{m-1})\simeq B_m^{\rm num}\quad(m>0),
 \qquad \sR_b=\holim_m R_m .
\]
A class in $H^j(R_{m-1})$ extends through weight $m$ precisely
when its image under the connecting map to $H^{j+1}(B_m^{\rm num})$
vanishes (Lemma~\ref{lem:prescriptions}).

\emph{The first extension on a finite factor.}
Return to $\PP^1$ with $D=A=\{\infty\}$. For one pole mark at
$s$ and evaluation at $0$, divide the cleared numerator
$(w-s)f(w)$ by $w(w-s)$. Writing the remainder as $r+c(w-s)$
gives
\[
 f(w)=c+\frac{r}{w-s}+wR(w),
\]
where $R$ is regular on the formal neighborhood of the marked
sections. The pole order at $s$ and the center at $0$ depend
only on the finite factor $\A^3_{s,r,c}$. On each plane of
constant $c$ we have
\[
\begin{array}{c|l}
 s\ne0 & \text{the two marks are separated}\\
 s=0   & \text{the marks collide}\\
 r\ne0 & \text{the pole persists and the pole loss is zero}\\
 r=0   & \text{the pole is absent and the pole loss is one}.
\end{array}
\]
We must extend $x_\varnothing\boxtimes b_{\{1\}}$ from
$s\ne0$ across $s=0$. To do so we use evaluation on $r\ne0$.
This open includes the collisions at which the center reaches
$\infty$. At $s=r=0$ the remaining arc has center $c$, but
this need not be the limiting evaluation.

\emph{Constructing extensions by evaluation.}
We now construct a boundary system for which every class
$u\in H^*(M;\C)$ gives an extension of $u|_X$. On the plane
$c=0$ take the graph of evaluation $(s,r)\mapsto[-s:r]$
over $r\ne0$. Its closure is
\[
 \bigl\{((s,r),[U:V]):rU+sV=0\bigr\}
                  \subset\A^2_{s,r}\times\PP^1 .
\]
Blowing up the source surface with coordinates $(s,w)$ gave
the curve class. Here we have blown up the parameter plane
with coordinates $(s,r)$. The paths $r=-bs$ in Section~1.1
have the same limiting loop with label $\ell$, but their strict
transforms meet the exceptional line at the respective values
$[1:b]$. For arbitrary $c$ the evaluation is $[-s:r-sc]$, so
the graph equation becomes $rU+s(V-cU)=0$.

In general, where the pole loss is zero, clearing the allowed
poles gives homogeneous coordinates without a common zero.
Hence the extended arcs can be evaluated in families, even
at coincident marks. On each finite factor we close the graph
of these evaluations in $\widehat Y\times M^J$. This gives the
\emph{principal graph} of Definition~\ref{def:principal-graph}
and the correspondence
\[
 \sZ^{\rm num}_{I;J}\xleftarrow{\ \pi\ }\Gamma_{I;J}
                         \xrightarrow{\ (\ev_j)_{j\in J}\ } M^J .
\]
The projection $\pi$ is proper since $M$ is projective. For
$J=\varnothing$ the graph is simply the closure of the locus
of pole loss zero.

On a dense open of the graph the contacts are transverse
and separate from one another and from the evaluation marks.
Each contact with $D_i$ uses $k_i$ coincident pole marks,
giving multiplicity $k_i!$ for ordered marks. The complement
has real codimension at least two on each finite factor of
fixed index. Thus the top Borel--Moore class weighted by the
product of these multiplicities extends uniquely to a class
$[\Gamma_{I;J}]$ on the graph (Lemma~\ref{lem:principal}).

We cap with the pullback of $u$ before projecting from the
graph. With $*$ fixed at $0$ this gives
\[
 b(0)_I=\pi_*[\Gamma_{I;\varnothing}],\qquad
 F_0(u)_I=\pi_*\bigl(\ev_*^*u\cap[\Gamma_{I;\{*\}}]\bigr).
\]
Over a separation locus the graph factors, the multiplicities
multiply and $\ev_*$ is read on the factor containing $*$.
This gives the prescribed exterior products and, with the
homotopies of Proposition~\ref{prop:systems}, a boundary system
$b(0)$ and a cocycle $F_0(u)$ in $\sR_{b(0)}$ for a chosen
representative of $u$.

\emph{The point class.}
Represent $h=[\infty]\in H^2(\PP^1;\C)$ by a Thom class
supported at $\infty$. On the graph above we impose $U=0$.
Since $V\ne0$ there, the graph equation gives $s=0$ with
multiplicity one. Thus the restriction to $s\ne0$
vanishes, but the extension has a term supported on the
collision locus. Where $r\ne0$ this term is the constant class
on the stratum $\sP_1$ of simple contact, in degree two by
Proposition~\ref{prop:site-actions}. Keeping track of support
is essential here. The line $s=0$ by itself represents zero
in $H^{\BM}_2(\A^2_{s,r};\C)$.

\emph{Insertions and the complex $\sC_t$.}
On the principal graph a positive label can arise from an
exceptional curve in a specialization. We can also introduce
a positive label at a moving point and impose an evaluation
condition there. This gives us a way to vary the boundary
system without changing its restriction to pole loss zero.
We use this freedom to normalize the deformation in
Section~1.4.

At an additional moving evaluation mark, cap the principal
class with the pullback of a class $t_\beta$ on $M$. When
forgetting this evaluation, add the label $\beta\ne0$ and
$d(\beta)$ pole marks at its position. The label contributes
degree $2c(\beta)$ and the moving point contributes $-2$.
For the operation to preserve degree we therefore require
$|t_\beta|+2c(\beta)=2$. Writing
$H^*(M;\C)\widehat\otimes\Lambda=\prod_{\beta\in E}H^*(M;\C)Q^\beta$,
we obtain the parameter space
\begin{equation}\label{eq:bulkspace}
 \mathcal T=(H^*(M;\C)\widehat\otimes\Lplus)^2
       =\prod_{\beta\ne0}Q^\beta H^{2-2c(\beta)}(M;\C).
\end{equation}
For $\PP^1$ we have $c(d\ell)=2d$, so
\[
 \mathcal T=\prod_{d\ge1}q^d H^{2-4d}(\PP^1;\C)=0 .
\]
Here the principal graph alone suffices.

For a smooth quintic threefold containing a line $\ell$, with
a smooth hyperplane section of class $h$ as boundary,
$c(d\ell)=0$. With $q=Q^\ell$ this gives
$\mathcal T=q\C\llbracket q\rrbracket{}h$, one scalar for each
positive power of $q$ (Example~\ref{ex:quintic}).

For $t=\sum_{\beta\ne0}Q^\beta t_\beta$ we sum in both graph
formulas over all collections of insertions, including the
empty one, with the multiplicities in \eqref{eq:insweight}.
Only finitely many terms contribute at a given weight since
each insertion uses $d(\beta)>0$ pole marks and there are
finitely many classes of bounded ample degree. We obtain a
boundary system $b(t)$ and, for each $u$, a cocycle $F_t(u)$
in the corresponding pointed complex
\[
                       \sC_t:=\sR_{b(t)}
\]
(Definitions~\ref{def:insertions} and~\ref{def:evaluation-lift}).
The parameter $t$ specifies the moving inputs. The class $u$
is evaluated at the fixed mark and gives $u|_X$ in weight zero.

The choice of extensions, together with the coherent homotopies
on the separation loci, is part of the data of a cocycle in
$\sC_t$. For an arbitrary initial cocycle $x_\varnothing$,
compatible extensions need not exist and, when they do,
need not be unique.

Multiplication by $Q^\beta$ adds the label $\beta$ and $d(\beta)$
pole marks at $*$ (Proposition~\ref{prop:root-action}).
To multiply two pointed cochains we first place their evaluation
marks at distinct points and then bring them together
(Definition~\ref{def:radial}).

\begin{main}[The deformation]\label{thm:mc}
The space of boundary systems is equivalent to the Maurer--Cartan
space of an $L_\infty$-algebra completed by the number of pole
marks. The corresponding pointed complexes are quasi-isomorphic to the twists
of a single module over this algebra.

For every $t\in\mathcal T$ the principal graph with insertions
defines $b(t)$ up to gauge. Each transverse contact has coefficient
one when the pole marks are unordered (Remark~\ref{rem:principal-transfer}).
Collision gives $H^*(\sC_t)$ an associative graded-commutative
$\Lambda$-bilinear product of degree zero.
\end{main}

\emph{Comparison with the loop complex of $X$.}
The maps between the pole stages in \cite{LM} are proper traces.
Here the maps $R_m\to R_{m-1}$ forget the last extension.
Filter $\sC_t$ by weight, with $m$-th term the fiber of
restriction to weights $<m$. Localization and the module in
Theorem~\ref{thm:mc} give the comparison
\[
\begin{aligned}
 B(X)&=\operatorname*{hocolim}_{m\ge0} B_m(X),\\
 \gr_{\wt}^m\sC_t&\simeq B_m^{\rm num},\\
 \sC_t&\simeq
     \left(\prod_{m\ge0}B_m^{\rm num},\,d^{b(t)}\right).
\end{aligned}
\]
The last line uses the one-point models of Lemma~\ref{lem:CE}.
In the coordinates of \eqref{eq:MC} the shift
$B_m^{\rm num}[2]$ gives $b=b(t)$ degree two. The differential is
\[
 d^b x=\ell_1^*(x)+
      \sum_{j\ge1}\frac{1}{j!}\ell^*_{j+1}(b,\ldots,b;x).
\]
The first term is the differential on each weight piece.
The other terms raise weight and encode the extensions between
weights. Even for $t=0$ they include the contributions of the
principal graphs.

We next show that all $\sC_t$ have the same classical limit.
Theorem~\ref{thm:cal} will then single out the parameter $t^{\can}$
used to define loop cohomology.

\subsection{The classical limit}
The point class $h$ on $\PP^1$ vanishes on $\A^1$. How does
its simple-contact term in weight one survive? The classical
limit keeps all weights at pole loss zero. Thus in the table
of Section~1.2 we keep the first two rows and discard the third.
In general let $G^e\sC_t$ be the complex with support in total
pole loss at least $e$ and put
$K=\sC_t/G^1\sC_t$ (Definition~\ref{def:rootfil}).
Every insertion has positive pole loss, so $K$ is independent
of $t$.

\emph{The local calculation.}
Filter $K$ by the sum of the contact orders. First work over
a small disk about $\infty$ in $\PP^1$, using the center at
$*$ to restrict to this disk. For $f_{s,1}(w)=1/(w-s)$ the
reciprocal coordinate of the center is $-s$. As $s$ goes once
around $0$, the center winds once around $\infty$. At $s=0$
the contact is simple. The connecting map therefore takes the
meridian class $\eta$ of the punctured disk to the simple-contact
class $y$ with coefficient one.

More generally, near a smooth point of $D$ the first page
and its differential are
\[
 \C[y]\otimes\bigwedge(\eta),\qquad
 |\eta|=1,\quad |y|=2,\quad d_1\eta=y,\quad d_1y=0,
\]
where $y^j$ records contact of order $j$
(Lemma~\ref{lem:koszul}). Only the constants survive locally.
At a crossing one takes the tensor product over the branches.
Thus evaluation identifies the constant sheaf on $M$ with
the complex of sheaves obtained by restricting the center at
$*$ to open sets of $M$. Taking derived global sections gives
a quasi-isomorphism $C^*(M;\C)\to K$
(Proposition~\ref{prop:class-eval}).

\emph{The global point class.}
Globally on $\PP^1$, contact order zero contributes
$H^*(\A^1;\C)$ to the first page. Since $H^1(\A^1;\C)=0$,
there is no global meridian class whose differential could
kill the generator of $H^0(\sP_1;\C)$ in total degree two.
Contact orders at least two start in degree four
(Lemma~\ref{lem:length}), so no differential can leave this
generator either. It represents the image of $h$ under
evaluation. Thus
\[
                    H^*(K)=\C\one\oplus\C h,\qquad |h|=2.
\]

\emph{Lifting the classical classes.}
For any polarized pair,
multiplication by $Q^\beta$ adds $d(\beta)$ to the pole loss
and $2c(\beta)$ to the degree. Lemma~\ref{lem:translate} gives
\[
 \gr_G^e\sC_t\simeq\bigoplus_{d(\beta)=e} K[-2c(\beta)] .
\]
The cocycle $F_t(u)$ lifts the image of $u$ in $K$ through
this filtration. Extending by curve monomials gives the evaluation map
\[
 \Phi_t:H^*(M;\C)\widehat\otimes\Lambda\longrightarrow H^*(\sC_t),
 \qquad uQ^\beta\longmapsto Q^\beta[F_t(u)] .
\]
The target is the completed total cohomology of
Definition~\ref{def:rootfil}.

\begin{main}[The pole loss filtration]\label{thm:fil}
For every $t\in\mathcal T$ the loss filtration is complete and
multiplicative. Its spectral sequence converges strongly to
$H^*(\sC_t)$ and degenerates at
\[
 E_1=\bigoplus_{\beta\in E} H^*(M;\C) Q^\beta ,
 \qquad (uQ^\beta)(vQ^\gamma)=(u\smile v)Q^{\beta+\gamma},
\]
where $uQ^\beta$ has filtration degree $d(\beta)$ and total
degree $|u|+2c(\beta)$. The algebra $H^*(\sC_t)$ is unital.
Evaluation gives a filtered graded $\Lambda$-module isomorphism
\[
 \Phi_t:H^*(M;\C)\widehat\otimes\Lambda\xrightarrow{\ \sim\ }H^*(\sC_t)
\]
inducing the displayed identification on associated graded objects.
\end{main}

\subsection{The normalization of the deformation}
How do we select a deformation when they all have the same
classical limit? Put $a=[A]=c_1(\mathcal O_M(A))$ and
$\one=1\in H^0(M;\C)$. Consider the classical identity
$a\smile\one=a$. At pole loss zero we can represent its
right side by requiring the evaluation at $*$ to lie on $A$.
For the left side, require a pole mark to lie at $0$ and sum
over the marks. This incidence operation acts by cup product
with $a$, since the pole marks cut out the pullback of $A$
with its multiplicities (Lemma~\ref{lem:inc-open}).

These conditions can differ at positive pole loss. On the
blowup of the $(s,r)$-plane write $\rho=U/V$ near $\infty$.
The graph equation is $s=-r\rho$. Evaluation at $\infty$ cuts
out the strict transform $\rho=0$ of $s=0$. Incidence of the
pole mark with $0$ cuts out $s=0$, hence both $\rho=0$ and
the exceptional divisor $r=0$, each with multiplicity one.

To select the deformation we ask that incidence on a lift
of $\one$ give the lift of $a$. Even for fixed $t$ the
expression for incidence depends on the choice of lifts.
We use rotation of the source about $0$ to fix this choice.

Let $z$ be the degree-two equivariant Euler class of the source
line and $\sC_t^z$ the equivariant complex completed in $z$.
Intersecting with the condition that a pole mark is at $0$ and
summing over the marks defines the \emph{incidence operator}
$\mathcal J$ on $H^*(\sC_t^z)$
(Definitions~\ref{def:evaluation-lift}, \ref{def:rootfil}
and~\ref{def:inc}). A pole mark fixed at $0$ contributes $z$
by self-intersection. The $d(\beta)$ marks added by $Q^\beta$
therefore give, for $\xi\in H^*(\sC_t^z)$,
\[
 \mathcal J(Q^\beta \xi)=Q^\beta\mathcal J(\xi)+
                           z\,d(\beta)Q^\beta \xi .
\]

The extra term records the ample degree of each monomial.
It allows us to detect a change of lifts in positive pole loss
by its effect on the $z$-dependence of incidence.

A choice of lifts $u\mapsto\widetilde u$ of the classes $u\in H^*(M;\C)$
is a filtered graded $\Lambda\llbracket z\rrbracket$-module isomorphism
\[
 (H^*(M;\C)\widehat\otimes\Lambda)\llbracket z\rrbracket
                 \xrightarrow{\ \sim\ } H^*(\sC_t^z)
\]
agreeing at pole loss zero with classical evaluation over $\C\llbracket z\rrbracket$.
Call the lifts
\emph{normalized} if, for every $u\in H^*(M;\C)$, the expansion of
$\mathcal J(\widetilde u)$ in these lifts has coefficients in
$\Lambda$, independent of $z$.

\begin{main}[The mirror map]\label{thm:cal}
For each $t\in\mathcal T$ equivariant evaluation gives a choice
of lifts. There is a unique normalized choice. In the normalized
lifts define $\tau_{A,\beta}(t)\in H^*(M;\C)$ by
\[
 \mathcal J(\widetilde{\one})=\widetilde a+
       \sum_{\beta\ne0}d(\beta)Q^\beta\,
                       \widetilde{\tau_{A,\beta}(t)} .
\]
The map $\tau_A:t\mapsto\sum_{\beta\ne0}Q^\beta\tau_{A,\beta}(t)$
is a bijection of $\mathcal T$, independent of the initial choice
of lifts. For each $\beta\ne0$,
\[
 \tau_{A,\beta}(t)-t_\beta
 \quad\text{depends only on the }t_\gamma
                \text{ with } d(\gamma)<d(\beta).
\]
\end{main}

First fix $t$. The requirement of $z$-independence uniquely
determines the lifts. We can now vary $t$ and ask for the
classical identity in these normalized lifts,
\[
                    \mathcal J(\widetilde{\one})=\widetilde a .
\]
The factor $d(\beta)$ in Theorem~\ref{thm:cal} counts the pole
marks of a single insertion. At the first loss where an insertion
changes, each of these marks contributes the same class at $0$
(Proposition~\ref{prop:inc-variation}), and normalization preserves
this contribution (Section~\ref{ss:normalized}). Thus the displayed
identity determines the coefficients $t_\beta$ successively in
increasing ample degree. It selects a unique parameter and hence
a boundary system up to gauge in the family $b(t)$.

\begin{definition}\label{def:algebra}
Put $t^{\can}=\tau_A^{-1}(0)$ and $b^{\can}=b(t^{\can})$.
The \emph{loop complex} of the polarized pair $(M,D,A)$ and
its \emph{loop cohomology} are
\[
 \sC_{t^{\can}}=\sR_{b^{\can}},\qquad
 \LH^*(M,D,A;\Lambda)=H^*(\sC_{t^{\can}}).
\]
The element $b^{\can}$ is defined up to gauge.
\end{definition}

On $\PP^1$ with $D=A=\{\infty\}$ there are no insertions to
choose. In this case the evaluation lifts are already normalized
and
\[
 \mathcal J(\widetilde{\one})=\widetilde h,\qquad
 \mathcal J(\widetilde h)=q\widetilde{\one}
\]
(Proposition~\ref{prop:linear-inc}). The second identity shows
that positive pole loss can contribute even when $t^{\can}=0$.

\subsection{Quantum cohomology}
How does the classical relation $h^2=0$ on $\PP^1$ deform?
Keep $D=A=\{\infty\}$ and put $x=\Phi_0(h)$. We compute $x^2$
by colliding two evaluation marks. By Theorem~\ref{thm:fil},
$\one,x$ form a basis over
$\C\llbracket q\rrbracket$. Since $|x|=2$ and $|q|=4$, we have
\[
                          x^2=\lambda q\one,\qquad \lambda\in\C .
\]
We can read $\lambda$ at weight one. Indeed the term of pole
loss one in degree four is $qH^0(\PP^1;\C)$, and its projection
to weight one is restriction to $qH^0(\A^1;\C)$, an isomorphism
(Lemma~\ref{lem:translate}).

Represent $h$ twice, by the distinct points $0,1\in\A^1$.
Place the evaluation marks at $0,\epsilon$ on the source and
let the pole mark move at $s$. In the family
\[
                     f(w)=c+\frac r{w-s},\qquad c\ne0,1,
\]
the conditions $f(0)=0$ and $f(\epsilon)=1$ for $\epsilon\ne0$
give the linear system
\[
 r-cs=0,\qquad r+(1-c)s=(1-c)\epsilon .
\]
Its determinant in $(r,s)$ is one and its unique solution is
\[
             s=(1-c)\epsilon,\qquad r=c(1-c)\epsilon .
\]
As $\epsilon\to0$ the pole disappears, leaving the constant
loop $c$ with label $\ell$.

The same calculation works with all remaining coefficients
free. By division by $w(w-\epsilon)$ the cleared numerator
has the form
\[
           (w-s)f(w)=c(w-s)+r+w(w-\epsilon)R(w).
\]
The added term vanishes at both evaluation marks and has
order at least two in $\epsilon$ at $w=s$ along the solution.
Thus the pole persists for general $\epsilon\ne0$. At the
collision, division by $w$ leaves an arbitrary arc $c+wR(w)$
with general center $c$. The two conditions therefore meet transversely
along the stratum with label $\ell$, with multiplicity one
(Lemma~\ref{lem:linear-mult}). Hence $\lambda=1$ and
\[
 \LH^*(\PP^1,D,D;\Lambda)
          \simeq \C\llbracket q\rrbracket[x]/(x^2-q).
\]
Thus the collision families of $\A^1$ recover the small quantum
cohomology algebra of $\PP^1$ even though $\LH^*(\A^1;\C)=0$
(Lemma~\ref{lem:linear-open} and Corollary~\ref{cor:linear-ring}).

Interestingly, projective space with a single hyperplane
as boundary is precisely the example used in
\cite[Remark~1.5]{BSV} to illustrate the failure in general
of the proposed spectral sequence from symplectic to quantum
cohomology, and in \cite[\S1.4]{BEAS} to illustrate the
scope of their conjectural Maurer--Cartan deformation.
The distinction between the collision families and the
cohomology obtained from them is essential here.

\emph{The comparison problem.}
Does the same agreement hold for every polarized pair?
Write $\QH^*(M;\Lambda)$ for $H^*(M;\C)\widehat\otimes\Lambda$ with
the ample-degree filtration and small quantum product $\star$.
For $\alpha,\gamma,\xi\in H^*(M;\C)$ its Poincar\'e pairing is
\[
 \langle\alpha\star\gamma,\xi\rangle
   =\sum_{\beta\in E}Q^\beta
                 \langle\alpha,\gamma,\xi\rangle_{0,3,\beta}.
\]
Here the three-point genus-zero invariants are summed by numerical
class \cite[Theorem~6]{Behrend}, \cite[Theorem~9.2 and the ensuing
remarks]{BehrendManin}. See also \cite[(66)]{FP}. Finiteness at bounded
degree follows from Lemma~\ref{lem:bounded-degree}.

\begin{conjecture}[Loop--Floer conjecture for projective varieties]\label{conj:main}
For every polarized pair $(M,D,A)$ there is an isomorphism
of filtered graded unital $\Lambda$-algebras
\[
       \LH^*(M,D,A;\Lambda)
              \xrightarrow{\ \sim\ }\QH^*(M;\Lambda)
\]
reducing to $\id_{H^*(M;\C)}$ modulo $\Lplus$.
\end{conjecture}

This would make the isomorphism class independent of $D$ and
$A$, so one could write $\LH^*(M;\Lambda)$. The conjecture does
not require $\Phi_{t^{\can}}$ itself to be multiplicative.

When does the principal graph already give the required
normalization, without insertions? For $M$ Fano consider the classes
with finite support in the evaluation coordinates of
Theorem~\ref{thm:fil} at $t=0$. Put
\[
 \LH^*(M,D,A;\C[E])=\Phi_0\bigl(H^*(M;\C)\otimes_\C\C[E]\bigr).
\]

\begin{main}[Vanishing of the correction]\label{thm:pos}
If $-K_M$ has positive degree on every rational curve in $M$,
then $t^{\can}=0$. If $M$ is Fano, $\LH^*(M,D,A;\C[E])$ is a unital
$\C[E]$-subalgebra of the loop cohomology of $(M,D,A)$, and
\[
 \LH^*(M,D,A;\C[E])\otimes_{\C[E]}\Lambda
                   \simeq\LH^*(M,D,A;\Lambda).
\]
\end{main}
We call $\LH^*(M,D,A;\C[E])$ the \emph{polynomial form}.
For $M$ Fano and a $\C[E]$-algebra $R$ we write
\[
 \LH^*(M,D,A;R)=\LH^*(M,D,A;\C[E])\otimes_{\C[E]}R.
\]
A graded coefficient map preserves the integer grading. At unit
weights we write $\LH^*(M,D,A;\C)$ for the specialization
$Q^\beta\mapsto1$, which retains the parity grading.

Only classes
of sums of rational curves can contribute to $t^{\can}$.
Under the first hypothesis the grading leaves only anticanonical
degree one. Curves of any fixed such class miss a general point
of $M$, which forces the corresponding scalar correction to vanish
(Proposition~\ref{prop:scalar-test}). In the Fano case the grading
also bounds the ample degrees occurring in each product.

\subsection{From the complement to the compactification}
For the single boundary point on $\PP^1$ we used the pole
stages of the complement before passing to their colimit.
When can we recover the algebra of the polarized pair from
the loop cohomology of the complement itself?

Suppose now that $M$ is Fano, $D\in|-K_M|$ is reduced SNC,
$A=kD$ is very ample and $\operatorname{div}_M\Omega=-D$.
We take complex coefficients. Put
\[
 A_X=\LH_\Omega^0(X;\C),\qquad Y=\Spec A_X.
\]
We call $Y$ the \emph{loop mirror} of $X$. For each component
$D_i$ let $\vartheta_i\in A_X$ be the \emph{loop theta function}
of simple contact with $D_i$ \cite[Theorem~1.6]{LM}. These are
distinguished lifts of the primitive contact symbols. Their sum
$W_D=\sum_i\vartheta_i$ is the \emph{loop potential} of $(M,D)$.
We call the Landau--Ginzburg model $(Y,W_D)$ the \emph{loop mirror}
of $(M,D)$.
To see why this function occurs, give the boundary components
independent coefficients and form the \emph{weighted loop potential}
$\mathcal W_D$. Put
\begin{equation}\label{eq:boundary-torus}
\begin{gathered}
 R_D=\C[q_1^{\pm1},\ldots,q_r^{\pm1}],\qquad |q_i|=2,\qquad
 \mathcal W_D=\sum_iq_i\vartheta_i,\\
 \nu(\beta)=(D_i\cdot\beta)_i,\qquad
 \C[E]\longrightarrow R_D,\quad Q^\beta\longmapsto q^{\nu(\beta)} .
\end{gathered}
\end{equation}
Write $(R_D)_p$ for the span of monomials with exponent sum $p$.
This change of coefficients retains the intersections of a curve
with the boundary. In general it identifies different numerical
classes. We always make it on the polynomial form.

\emph{Two boundary points on the projective line.}
Keep $M=\PP^1$ and change the boundary to
$D=A=\{0\}+\{\infty\}$. Now $D$ is anticanonical,
$X=\mathbb G_m$ and we take $\Omega=\dd y/y$ in the coordinate
$y$ on $X$. The simple contacts at $0,\infty$ have windings
$1,-1$, respectively. Affine fusion adds windings
(Section~\ref{sec:toric}). With $u$ the character of winding
one, the theta functions are $u,u^{-1}$, so
\[
 Y=\Spec\C[u^{\pm1}],\qquad
 \mathcal W_D=q_0u+q_\infty u^{-1}
\]
(Section~\ref{sec:projective}). Since the line class meets each
boundary point once, the coefficient map sends
$q=Q^\ell$ to $q_0q_\infty$. We shall see how the relation
$x^2=q$ reappears on this mirror.

The spectral sequence of Borman, Sheridan and Varolgunes
\cite[Theorem~C]{BSV} suggests looking for a filtration whose
first page is built from the loop cohomology of the complement.
Here the hypothesis $A=kD$ gives a second filtration. At a marked
point with $m$ pole marks, \eqref{eq:summary} becomes
\[
        \frac{m}{k}=\sum_i v_i+c(\beta).
\]
The left side is the \emph{height} at this point. Its sum over
the marked points measures the entire pole bound in units of $k$.
The filtration of Theorem~\ref{thm:fil} counts only
the part $k c(\beta)$ used by the curve class. In particular, a
transverse contact of label zero has height one and pole loss zero.

How does the full loop complex of $X$ reappear, given that some
loops admit no curve label? By Theorem~\ref{thm:pos} the boundary
system is $b(0)$. Write $T=q_r$ and
$S=\C[(q_i/q_r)^{\pm1}:1\le i<r]$, so $R_D=S[T,T^{-1}]$.
In the auxiliary families of Section~\ref{sec:aux} we require
integral height at every marked position and allow all loops
of the resulting pole bound. Forgetting the curve labels gives
a proper trace weighted by the boundary degrees. It carries
$b(0)$ to a boundary system on these families. Write $\mathcal U$
for its pointed complex. Using the pole loss filtration,
Proposition~\ref{prop:aux-coeff} identifies
$\bigoplus_j H^j(\mathcal U)$ with $\LH^*(M,D,A;S[T])$.

Now filter $\mathcal U$ by height. At height $p\ge0$ the collision
of all $kp$ pole marks at $0$ gives the entire affine stage
\[
 \gr_F^p\mathcal U\simeq B_{\Omega,kp}(X)[-2p]\otimes S .
\]
Multiplication by $T$ induces the usual pole inclusion from bound
$kp$ to bound $k(p+1)$ with these shifts
(Proposition~\ref{prop:height-gr}). Inverting $T$ therefore
recovers the colimit defining the loop complex of $X$. For the
localized complex $\mathcal U_{\rm loc}$ and $p\in\Z$ we obtain
\[
 \gr_F^p\mathcal U_{\rm loc}\simeq
 \left(\operatorname*{colim}_{l\ge\max(0,-p)}
 B_{\Omega,k(p+l)}(X)\right)[-2p]\otimes S
 \simeq B_\Omega(X)[-2p]\otimes S
\]
since these pole bounds are cofinal
(Proposition~\ref{prop:ht-limit}).

\begin{main}[The height spectral sequence]\label{thm:height}
For a Fano variety with reduced SNC anticanonical boundary and
$A=kD$ as above, there is a strongly convergent multiplicative
spectral sequence, indexed by height $p$ and total degree $j$,
\[
 E_1^{p,j}=\LH_\Omega^{j-2p}(X;\C)\otimes (R_D)_p
 \quad\Longrightarrow\quad \LH^j(M,D,A;R_D).
\]
The first differential is $d_1=-\{\mathcal W_D,-\}$.
The first-page product is fusion extended over $R_D$ and
the bracket convention is that of \cite[Definition~12.1]{LM}.
\end{main}

The first differential measures the obstruction to extending a
class across the next collision. A single group of $k$ pole marks
can move away from the evaluation mark. Its principal class is
the sum of the transverse contact closures, with their boundary
coefficients. Applying source rotation to this two-point family
identifies the localization boundary with the stated BV bracket
(Proposition~\ref{prop:rot}). This explains why the weighted loop
potential governs the passage from the loop cohomology of $X$ to
that of $(M,D,A)$.

\subsection{Loop mirrors of projective varieties}
A boundary is \emph{maximal} if it has a zero-dimensional stratum.
For maximal boundary and smooth $Y$, the polyvector theorem
\cite[Theorem~1.8]{LM} identifies the first differential with
contraction by $\dd_Y\mathcal W_D$, with the parameters held fixed.
This leads to a question about critical points. Does the weighted loop
potential have a finite critical scheme, even at the particular coefficients
$q_i=1$? We answer it by working over the full coefficient torus.

For a smooth affine algebra $C$ over $R$ and a function $W\in C$
write
\[
 \Jac_R(C,W)=C/\bigl(\xi(W):\xi\in\operatorname{Der}_R(C)\bigr).
\]
We use the same notation with $\Spec C$ in place of $C$.

\begin{main}[The loop mirror certificate]\label{thm:jac}
Under the hypotheses of Theorem~\ref{thm:height}, suppose in addition
that $D$ is maximal and $Y$ is smooth. The spectral sequence
degenerates at $E_2$. Its edge gives a graded unital algebra
isomorphism
\begin{equation}\label{eq:jac-main}
\begin{gathered}
 \LH^*(M,D,A;R_D)\xrightarrow{\ \sim\ }\Jac_{R_D}(A_X\otimes R_D,\mathcal W_D),\\
 \Phi_0([D_i])\longmapsto[q_i\vartheta_i].
\end{gathered}
\end{equation}
In particular $\Phi_0(c_1(TM))$ maps to $[\mathcal W_D]$.
The critical scheme relative to $\Spec R_D$ is finite flat of
degree $\dim_\C H^*(M;\C)$. Its Koszul complex resolves its structure
sheaf, also after every base change on $R_D$. Moreover
$H^{\rm odd}(M;\C)=0$.
\end{main}

The last assertion restricts when the loop mirror of the
complement can be smooth. The critical points need not be assumed
nondegenerate. For example, after $q_i=T$ for all $i$, the coefficient
of a curve is $T^{c(\beta)}$ and the weighted loop potential is $T\sum_i\vartheta_i$.
Setting $T=1$ gives a parity-graded algebra of dimension $\dim_\C H^*(M;\C)$.

\emph{The point class on the loop mirror.}
For $\PP^1$ with the two-point boundary, $D$ is maximal and
$Y=\mathbb G_m$ is smooth. The logarithmic derivative
$u\partial_u\mathcal W_D=q_0u-q_\infty u^{-1}$ identifies the
two representatives of the point class in the Jacobian algebra.
By Theorem~\ref{thm:jac}, with $R_D=\C[q_0^{\pm1},q_\infty^{\pm1}]$,
\[
 \LH^*(\PP^1,D,D;R_D)
 \simeq \frac{R_D[u^{\pm1}]}{(q_0u-q_\infty u^{-1})}
 \simeq \frac{R_D[x]}{(x^2-q_0q_\infty)},
 \qquad x=[q_0u]=[q_\infty u^{-1}].
\]
Indeed $x$ is a unit and $u=x/q_0$ gives the inverse substitution.
Thus we recover $x^2=q$ from Section~1.5 after extending
the polynomial form along $\C[q]\to R_D$, $q\mapsto q_0q_\infty$.
For both boundaries Section~\ref{sec:projective} proves the
relation already over $\C[q]$ and gives the analogous calculations
for $\PP^n$.

\emph{The mirror with curve coefficients.}
What does Theorem~\ref{thm:jac} say about the family constructed
in \emph{Intrinsic loop mirrors}? Write $P$ for the monoid denoted
by $Q$ in \cite[\S1.3]{ILM}, recalled in Section~\ref{sec:gs}.
The algebra
\[
 R^{\rm loop}_{M,D,P}=\bigoplus_{p\in\Lambda_D}\Q[P]\Theta_p
\]
records numerical curve classes in the multiplication of theta
functions. Here $\Lambda_D$ is the set of contact labels.
By \cite[Theorem~E(ii)--(iii)]{ILM}, setting $Q^\beta=1$ and
extending scalars to $\C$ gives $A_X$, with $\Theta_p$ mapping
to the loop theta function $\vartheta_p$. Before specialization,
the same theorem identifies $\Theta_p$ with $\vartheta_p^{\rm GS}$
in the algebra of punctured logarithmic maps of Gross and Siebert
\cite{GS}. We denote the latter algebra over $\C[P]$ by
$\mathcal R^{\rm GS}_{M,D}$.

Instead of setting $Q^\beta=1$, extend \eqref{eq:boundary-torus}
to $P$ by $Q^\beta\mapsto q^{\nu(\beta)}$. Under this change of
coefficients $\Theta_p$ corresponds to $q^{v(p)}\vartheta_p$,
where $v(p)$ is the contact vector of $p$
(Lemma~\ref{lem:gs-rescale}). In particular the sum of the
primitive theta functions already incorporates the boundary
weights. Under the hypotheses of Theorem~\ref{thm:jac} we thus obtain
\[
 \LH^*(M,D,A;R_D)\simeq
 \Jac_{R_D}\left(R^{\rm loop}_{M,D,P}\otimes_{\Q[P]}R_D,
                         \sum_i\Theta_{e_i}\right),
 \qquad \Phi_0([D_i])\longmapsto[\Theta_{e_i}].
\]
Passing to the enumerative theta basis gives the following
statement for $W^{\rm GS}=\sum_i\vartheta^{\rm GS}_{e_i}$.

\begin{main}[The Gross--Siebert mirror certificate]\label{thm:gs}
Under the hypotheses of Theorem~\ref{thm:jac}, there is an
isomorphism of graded unital $R_D$-algebras
\[
 \LH^*(M,D,A;R_D)\ \simeq\
 \Jac_{R_D}\bigl(\mathcal R^{\rm GS}_{M,D}
               \otimes_{\C[P]}R_D,W^{\rm GS}\bigr).
\]
It sends $\Phi_0([D_i])$ to $[\vartheta^{\rm GS}_{e_i}]$.
Here $\vartheta^{\rm GS}_p$ has degree $2|v(p)|$ for contact
vector $v(p)$.
\end{main}

In the first version of their paper, Gross, Hacking and Keel
\cite[Conjectures~0.8 and~0.12]{GHKfirst} related the multiplication
of theta functions to point descendants and to degree-zero
symplectic cohomology of the complement. Theorem~E(iv) of
\cite{ILM} computes the coefficient of the unit in a product of
theta functions with numerical curve classes retained. At
$Q^\beta=1$, \cite[Corollaries~1.4--1.5]{LF} give the corresponding
descendant formula in symplectic cohomology and identify the
theta algebra with degree-zero symplectic cohomology of $X$.

Conjecture~0.19 of Gross, Hacking and Keel concerns the compactification.
For a del Pezzo surface they predicted that the class of each
boundary theta function in the Jacobian algebra maps to the
corresponding divisor class in small quantum cohomology
\cite[\S0.5.3]{GHKfirst}. They cite the toric case and report
a verification with Oblomkov for a cubic surface with a triangle
of lines at generic parameters \cite[p.~16]{GHKfirst}.
For the comparison of the two surface
mirror constructions see \cite[Example~3.14 and Theorem~6.1]{GSwall}.

Theorem~\ref{thm:gs} gives a loop cohomology analogue in arbitrary
dimension under the stated hypotheses. The new step is to identify
the relative Jacobian quotient with the loop cohomology of the
polarized pair and to compute the images of the divisor classes.
Both certificates are independent of Conjecture~\ref{conj:main}.
That conjecture would give the corresponding algebra presentation
for small quantum cohomology over $R_D$. Identifying the individual
divisors in this presentation also requires a comparison taking
$[D_i]$ to $\Phi_0([D_i])$.

\subsection{The toric boundary}
For toric Fano varieties we can keep the original curve
coefficients and compare directly with the arc construction of
Arkhipov and Kapranov. This also explains the localization needed
to pass from the loop cohomology of $(M,D,A)$ to the Jacobian
algebra of the loop mirror of $(M,D)$.
Suppose $M$ is toric and $D$ is the complement of its dense torus.
Write $r$ for the number of boundary components, $G$ for the
lattice of numerical curve classes and
\[
 G_+=\{\beta\in G:D_i\cdot\beta\ge0\ \text{for every }i\}.
\]
An effective curve can have negative intersection with a boundary
component. Thus the monoid $G_+$ can be strictly smaller than $E$.

Recall the Cox presentation $M=U/T$. The open set $U\subset\A^r$
consists of tuples whose zero coordinates index divisors with
nonempty intersection. The torus
$T=\operatorname{Hom}(\operatorname{Pic}(M),\C^\times)$ acts
with weights $[D_i]$. Arkhipov and Kapranov take arcs in $\A^r$
generically in $U$ and divide by the constant torus $T$.
Write $\Lambda^0M$ for this quotient. Its cohomology is a
$\C[G_+]$-algebra in which $Q^\beta$ acts by the Gysin map for the
simultaneous shifts $f_i(w)\mapsto w^{D_i\cdot\beta}f_i(w)$ of the
coordinate series \cite[\S2.1, Definition~3.2 and Corollary~4.6]{AK}.

When $M$ is Fano, inverting the curve monomials in the polynomial
form of loop cohomology recovers the construction of small quantum cohomology
by Arkhipov and Kapranov \cite[Theorem~4.7]{AK}.
Here $\QH^*(M;\C[E])$ denotes $(H^*(M;\C)\otimes_\C\C[E],\star)$
and $\QH^*(M;\C[G])$ its extension of scalars to $\C[G]$.

\begin{main}[Toric Fano varieties]\label{thm:toric}
For a smooth projective toric Fano variety with its full toric
boundary there is a graded $\C[E]$-algebra isomorphism
\[
             \LH^*(M,D,A;\C[E])\simeq\QH^*(M;\C[E])
\]
reducing to $\id_{H^*(M;\C)}$ at curve degree zero. Its completion gives
Conjecture~\ref{conj:main}. The localized loop cohomology algebra and the
localized arc algebra are related to small quantum cohomology by the isomorphisms
\[
 \LH^*(M,D,A;\C[G])
 \simeq\QH^*(M;\C[G])\simeq
 H^*(\Lambda^0M;\C)\otimes_{\C[G_+]}\C[G].
\]
\end{main}

\subsection*{Organization}
Part~\ref{part:construction} constructs loop cohomology for polarized pairs.
Sections~\ref{sec:stage}--\ref{sec:degree} give the spaces and indices,
Sections~\ref{sec:tower}--\ref{sec:product} prove Theorem~\ref{thm:mc},
and Sections~\ref{sec:classical}--\ref{sec:spec} prove
Theorems~\ref{thm:fil}--\ref{thm:pos}, respectively.
Part~\ref{part:mirror} constructs the loop mirror of $(M,D)$. Sections~\ref{sec:LG}--\ref{sec:first}
prove Theorem~\ref{thm:height}, and Sections~\ref{sec:jac}--\ref{sec:gs}
prove Theorems~\ref{thm:jac} and~\ref{thm:gs}.
Part~\ref{part:examples} proves Theorem~\ref{thm:toric}, compares
two boundaries on projective space and examines the role of the
positivity assumptions.

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}  AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified.

\subsection*{Acknowledgements} The work was supported by KU Leuven
Methusalem METH/21/03 and FWO grants G0B3123N and G021127N.
The project used LLMs available with a ChatGPT Pro subscription.
\endgroup

\part{Construction and properties of loop cohomology}\label{part:construction}

\section{Pole-bounded collision families}\label{sec:stage}

Fix a polarized pair $(M,D,A)$ as in the Introduction. We use the
multipoint collision families of \cite[\S6]{LM}. Two kinds of marks
suffice. At a pole mark we allow one more order of pole. At an
evaluation mark we shall record a point of $M$. We first construct
the family without recording these values. The distinction matters
already for the family $-bs/(w-s)$ of the Introduction.

From now on write $H=H^*(M;\C)$,
$k=(k_1,\ldots,k_r)$ and $\N=\{0,1,\ldots\}$. For
$v\in\N^r$ put $|v|=\sum_i v_i$ and $w_A(v)=k\cdot v$.
We use $w$ for the coordinate on the source line $\A^1$ and
reserve $z$ for the equivariant parameter.

\subsection{The source and the pole bounds}

Choose a basis $s_0,\ldots,s_N$ of $H^0(M,\mathcal O_M(A))$
with $(s_0)=A$. On the affine chart $X=M\setminus D$ of the
resulting projective embedding, put $g_\nu=s_\nu/s_0$ for
$1\leq\nu\leq N$. Thus $g=(g_1,\ldots,g_N)$ embeds $X$ as a
closed subvariety of $\A^N$. Recall the one-point pole stage of
\cite[Definition~3.6 and Proposition~3.8]{LM} with the scheme
structure given by the pole equations
\[
 (F_m\sL X)(R)=
 \{\gamma\in X(R(\!(t)\!)):t^m g_\nu(\gamma)\in R\llbracket t\rrbracket
                      \text{ for all }\nu\},\qquad m\in\N .
\]
Here and below $R$ is a commutative $\C$-algebra. In particular
$F_0\sL X=\sL^+X$ is the arc space of $X$.

\begin{definition}[Marked collision family]\label{def:poles}
Let $I,J$ be disjoint finite sets. A configuration over $R$ is a tuple
\[
 \ba=((w_i)_{i\in I},(a_j)_{j\in J})
           \in T(R),\qquad T=\A^I\times\A^J .
\]
The sections $w=w_i$ of $\A^1_R$ are the \emph{pole marks}, of
pole bound one. The sections $w=a_j$ are the \emph{evaluation marks},
of pole bound zero. The labels are distinct even when the sections
coincide. For $I\sqcup J\ne\varnothing$ put
\[
 h=\prod_{i\in I}(w-w_i),\qquad W=h\prod_{j\in J}(w-a_j),\qquad
 S=\mathcal O_{\ba}=\varprojlim_b R[w]/(W^b),\qquad
 \mathcal K_{\ba}=S[1/W].
\]
Thus $W$ specifies the formal neighborhood of the marked sections
and $h$ specifies the allowed poles. An empty product is one.

The \emph{marked collision family} $\sZ_{I;J}\to T$ assigns to
$\ba$ the set of $\gamma\in X(\mathcal K_{\ba})$ satisfying
\begin{equation}\label{eq:F}
        F=(h,hg_1(\gamma),\ldots,hg_N(\gamma))\in S^{N+1}.
\end{equation}
In the notation of \cite[Definition~6.4]{LM} this is
$\sZ_{I\sqcup J,(\one_I,0_J)}$ with very ample multiple $A$
itself. Set $\sZ_{\varnothing;\varnothing}=\pt$.
\end{definition}

For a partition $\pi$ of $I\sqcup J$, the \emph{separation locus}
is the open subset of $T$ on which marks in different blocks are
disjoint. On $R$-points this means that the corresponding coordinate
differences are units. The \emph{collision stratum} $C_\pi$ is the
closed subscheme of this open on which the marks in each block $B$
coincide at a point $x_B$ \cite[Definition~6.6]{LM}. Put
$m_B=\#(B\cap I)$.

\begin{lemma}[Separation, collision and contact]\label{lem:separate-marks}
The family is independent of the basis above. On the separation
locus it is the product, over the configuration base, of the families
for the individual blocks. In the coordinates $t=w-x_B$ this gives
\[
       \sZ_{I;J}|_{C_\pi}\simeq C_\pi\times
                               \prod_{B\in\pi} F_{m_B}\sL X .
\]
Over a field, let $x$ be a distinct marked point of the source line
and $m_x=\ord_x h$. Extend the loop there to an arc
$\bar\gamma_x$ in $M$ and put
$v_{x,i}=\ord_x\bar\gamma_x^*D_i$. Then
\[
 \min_{0\leq\nu\leq N}\ord_x F_\nu=m_x-w_A(v_x).
\]
In particular \eqref{eq:F} is equivalent over a field to
$w_A(v_x)\leq m_x$ at every such $x$.
\end{lemma}
\begin{proof}
A change of basis preserving the line of $s_0$ changes the affine
coordinates by an invertible affine transformation. On the separation
locus the block polynomials are pairwise comaximal. Apply the Chinese
remainder theorem to their powers and observe that the factors of $h$
from the other blocks are units on each formal neighborhood. Within
a block of coincident marks the powers of $(w-x_B)^{\#B}$ and of
$w-x_B$ are cofinal, whereas the factor of $h$ is exactly
$(w-x_B)^{m_B}$. This proves the first assertions over test rings.

Over a field the valuative criterion for properness gives the unique
extension $\bar\gamma_x$. In a trivialization of the pullback of
$\mathcal O_M(A)$ the tuple $(s_\nu(\bar\gamma_x))_\nu$ has minimum
order zero. Its first entry has order $\sum_i k_i v_{x,i}$.
Multiplication by $h/s_0(\bar\gamma_x)$ gives the asserted minimum.
\end{proof}

For example, a pole mark at $s$ and an evaluation mark at $0$ give
$h=w-s$ and $W=w(w-s)$. Over $s\ne0$ the factors are
$F_1\sL X$ and $\sL^+X$, and over $s=0$ there is just $F_1\sL X$.
Two pole marks instead give $F_2\sL X$ on the diagonal. In either
case the actual pole order can be smaller than the bound.
Call $m_x-w_A(v_x)$ the \emph{pole loss} at $x$. For $X=\A^1$,
$M=\PP^1$ and $A=\{\infty\}$ the tuple $(w-s,-bs)$ has pole loss
zero at each marked point for $bs\ne0$ and one at $s=0$.
The value of the arc at $0$ jumps from $b$ to $0$. In particular
the extension in the lemma does not supply an evaluation morphism
on the entire collision family.

\subsection{Finite factors and exact contact loci}

The family of Definition~\ref{def:poles} is generally infinite
dimensional. We recall how to retain only finitely many coordinates
for any specified calculation. We shall need to do this simultaneously
for the pole inclusions, the contact loci and the maps between them.

A \emph{finite-factor presentation} on an \'etale chart $U$ of the
family is a factorization
\[
 U\simeq Y\times\A^L\xrightarrow{\ \pi\ }Y\xrightarrow{\ f\ }T
\]
of the configuration map, where $\pi$ is projection, $Y$ is affine
of finite type and $L$ is finite or countable. We call $Y$ the
\emph{finite factor}. A function is \emph{retained} if it factors
through $\pi$, and a locally closed condition is retained if it is
the inverse image of such a condition on $Y$. For instance a retained
closed subscheme is $Z\times\A^L$ with $Z$ closed in $Y$. A smooth
refinement on $U$ is a presentation $\pi':U\to Y'$ with
$\pi=v\pi'$ for a smooth map $v:Y'\to Y$.

We use two variants of the construction.
\begin{enumerate}[(i)]
\item For \emph{unordered pole marks} replace $\A^I$ by
$\Sym^m\A^1=\A^m$, $m=\#I$, and $h$ by the universal monic
polynomial of degree $m$. Definition~\ref{def:poles} then applies
verbatim. Ordering the marks amounts to pullback along
$\A^I\to\Sym^m\A^1$.
\item At fixed distinct marked points prescribe contact vectors
$v_x$ with $w_A(v_x)\leq m_x$. On the formal neighborhood of $x$
write $t=w-x$. The \emph{exact contact locus} is defined over $R$ by
\[
 F=t^{m_x-w_A(v_x)}F',\qquad F'\ \text{primitive},\qquad
 x_i([F'])=t^{v_{x,i}}u_i,\quad u_i\in R\llbracket t\rrbracket^\times .
\]
Primitive means that the entries generate the unit ideal in $R\llbracket t\rrbracket$.
Here $x_i$ is a local equation of $D_i$, a unit away from $D_i$.
We impose these conditions locally around the center of $[F']$.
\end{enumerate}

\begin{proposition}[Finite factors for the marked families]\label{prop:finite-charts}
The following hold for both ordered and unordered pole marks.
\begin{enumerate}[(i)]
\item There is a finite Nisnevich covering by charts with finite-factor
presentations. One may retain any finite list of coefficient functions
and finitely presented locally closed conditions. Such presentations
admit common smooth refinements, also for finite strings of chart maps
with the conditions pulled back. There is a finite filtration by
finitely presented closed subschemes whose successive differences
admit Zariski local product presentations.
\item For unordered pole marks and an evaluation mark at $y$, let
$1\le b\le m$. The condition $(w-y)^b\mid F_\nu$ for $0\le\nu\le N$
defines a closed subscheme isomorphic by division to the family of
degree $m-b$ retaining the mark at $y$. The two presentations of
this subscheme admit common smooth refinements.
\item At fixed positions the exact contact loci are locally closed
and identify with the products of the corresponding loci of arcs
in $M$. They admit smooth finite factors retaining the centers,
leading normal coefficients and any prescribed finite jets.
At one marked point put $I(v)=\{i:v_i>0\}$ and
\[
 D_{I(v)}^\circ=\left(\bigcap_{i\in I(v)}D_i\right)
                       \setminus\bigcup_{i\notin I(v)}D_i ,
 \qquad D_\varnothing^\circ=X .
\]
The contact locus is empty if $D_{I(v)}^\circ=\varnothing$.
Otherwise the factor of jets of order $l\ge\max_i v_i$ has
dimension $n(l+1)-|v|$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1. Presenting the pole conditions.}
Write $q=W(w)$ and $p=\deg W>0$. Monic division gives
\[
 S=R\llbracket q\rrbracket[w]/(W(w)-q)=\bigoplus_{j=0}^{p-1}R\llbracket q\rrbracket{}w^j .
\]
Apply \cite[Theorem~7.1]{LM} first to the bound $Wg_\nu\in S$.
To impose $hg_\nu\in S$ we need only set the remainders of
$Wg_\nu$ modulo $W/h$ equal to zero. Indeed $W$ is regular and
$S/(W/h)=R[w]/(W/h)$. These finitely many equations define a
finitely presented closed immersion. The last assertion of that
theorem gives the closed filtration. The same division presents
smaller pole bounds by closed immersions \cite[Lemma~6.5]{LM}.
Retain the finitely many coordinates of $\A^L$ occurring in each
equation. For the refinements, including on \'etale overlaps, apply
\cite[Lemmas~3.12, 3.13 and~3.15 and Proposition~7.9]{LM}.

\emph{Step 2. Dividing out prescribed pole marks.}
For unordered marks the preceding argument applies directly over
the coefficient space of $h$. This avoids descending a smooth map
through the ramified ordering map. Set $P=(w-y)^b$. Since $P\mid W^b$,
division of each entry of $F$ by $P$ has a finite remainder test.
The test on $F_0$ says $h=Ph'$. Put $W'=W/P$. The evaluation mark
ensures $w-y\mid W'$, so the ideals $(W)$ and $(W')$ have cofinal
powers. In the common completion, multiplication by $P$ is injective
even over a nonreduced base since $P$ divides a power of $W$.
Division by $P$ and multiplication by $P$ are therefore inverse on
the indicated families. Retain the remainder conditions before
restricting and use \cite[Lemma~3.15]{LM} on the common family.
Repeated evaluation marks give the same completion by cofinality.

\emph{Step 3. Recovering the extended arcs.}
Work locally where an entry of $F'$ is a unit.
The homogenized equations of $M$ hold on $[F']$ since $t$ is
regular. Its ratios through order $l$ use only coefficients of
$F$ through order $l+m_x$. Conversely, if $\widetilde f$ is
a primitive tuple for an arc of the prescribed contacts, then
$\widetilde f_0=t^{k\cdot v_x}$ times a unit. Thus
$F=(h/\widetilde f_0)\widetilde f$ is regular, independent of
the lift and inverse to division. In \'etale SNC coordinates
the equations kill the coefficients of orders $0,\ldots,v_{x,i}-1$
in each normal coordinate. The coefficient of order $v_{x,i}$
is invertible. At any center in $D_{I(v_x)}^\circ$ we may take
all the leading normal coefficients equal to one and lift the
resulting coordinate arc by formal \'etaleness. The higher
coefficients are free. This proves
smoothness and the dimension formula, and gives the same
linear equations on tangent vectors over the dual numbers.
The reduced geometric contact stratum is the reduction of
this functor, but testing orders only on geometric fibers
does not impose its equations on nilpotents. Compare
\cite[proof of Proposition~3.22]{LM}.
\end{proof}

\subsubsection*{Normalized Borel--Moore chains}

There are two operations to keep distinct. A closed pole inclusion
gives a proper pushforward of chains. Fixing the positions of the
marks is a base change on the configuration space. To treat the
second operation we also keep the relative compactly supported
direct image on that space, as in \cite[\S\S5 and~9]{LM}.

\begin{definition}[Normalization on a finite factor]\label{def:chains}
Use the complex analytic topology and the convention
$K[a]^j=K^{j+a}$. For a finite-factor presentation
$U\xrightarrow{\pi}Y\xrightarrow f T$ let $\delta$ be a locally
constant integer on $Y$ which increases by $e$ under a smooth
refinement of relative dimension $e$. The index counts only loop
directions. In particular we do not include the dimension of $T$.
With $a_Y:Y\to\pt$, put
\begin{equation}\label{eq:BM}
 \sB(Y)=R\Gamma(Y,\omega_Y[-2\delta]),\quad
 \omega_Y=a_Y^!\C,\quad \mathcal E_f=Rf_!\C_Y[2\delta].
\end{equation}
A locally finite real $l$-chain has cohomological degree $2\delta-l$.
On $Y|_V=f^{-1}(V)$ for a locally closed semialgebraic $V\subset T$
use the dualizing complex of $Y|_V$ and the restriction of $\delta$.
The same convention applies to retained supports.
\end{definition}

\begin{lemma}[Duality, supports and base change]\label{lem:chains}
With $(-)^\vee=R\operatorname{Hom}_{\C}(-,\C)$ one has
$\sB(Y|_V)\simeq R\Gamma_c(V,\mathcal E_f|_V)^\vee$.
For $Z\subset Y$ closed there is a triangle
\begin{equation}\label{eq:loc}
 \sB(Z)\xrightarrow{\rm proper\ trace}\sB(Y)
       \xrightarrow{\rm res}\sB(Y\setminus Z)\xrightarrow{+1}.
\end{equation}
These formulas descend to the marked families, also for
bounded complexes of finite-rank constructible coefficients
retained on the factors and pulled back on refinements, using
Verdier dual coefficients on the chain side. For finite
semialgebraic stratifications, supports and parameter sets
as above the resulting complexes are perfect. For indices additive on separated
groups and compatible with fixed-position restrictions, the
separation and diagonal identifications of
Lemma~\ref{lem:separate-marks} induce, respectively, exterior
product and summed-bound identifications of $\mathcal E_f$.
\end{lemma}
\begin{proof}
\emph{Step 1. Duality on a finite factor.}
Base change identifies the complex dual to $\sB(Y|_V)$ with
\[
 R\Gamma_c(Y|_V,\C[2\delta])
       \simeq R\Gamma_c(V,\mathcal E_f|_V).
\]
Here the first identification is Verdier duality. For a constructible
complex $K$ on $Y$ the corresponding pair of coefficients is
$K[2\delta]$ and $\mathbb D K[-2\delta]$, with $\mathbb D$ Verdier
duality. Dualizing the open--closed triangle for compact supports
gives \eqref{eq:loc} with the indicated direction of the arrows.

\emph{Step 2. Independence of the presentation.}
Smooth purity identifies the normalized dualizing complexes by
pullback. Retaining $e$ additional affine coordinates preserves the
relative image by $R\Gamma_c(\A^e,\C)[2e]=\C$. More generally,
suppose $\pi=v\pi'$ on the same chart. Let $s'$ be the zero
section of $\pi'$ and $H_t$ scalar multiplication by $t$ in the
affine fibers of $\pi$. The homotopy
\[
 v^{-1}(y)\times[0,1]\longrightarrow v^{-1}(y),\qquad
                (u,t)\longmapsto\pi'(H_t(s'(u)))
\]
joins a constant map to the identity. Thus on each component of
relative dimension $e$ the shifted trace $Rv_!\C[2e]\to\C$ is
an equivalence by fiberwise duality and base change. Use the
projection formula for pulled-back coefficients.
Comparison on overlaps and descent of the relative images use
\cite[Lemma~3.16, Propositions~3.17 and~5.8, Definition~9.1
and Corollary~9.2]{LM}. For parameter pullbacks use
\cite[Lemma~5.9(ii)]{LM} on the compact-support side.

\emph{Step 3. Finiteness and the collision maps.}
Use the closed filtration
in Proposition~\ref{prop:finite-charts}. On a difference use
a finite Zariski cover by product presentations. On its
intersections the open conditions are retained by finitely
many more coordinates. Finite triangulation on the resulting
factors, the finite cover diagram and then \eqref{eq:loc}
give perfectness. This does not require a bound on the
length of the \'etale nerve.

On the separation locus apply the K\"unneth isomorphism to
the product presentations. On a diagonal use base change for
$Rf_!$ and the identification with the family having summed pole
bounds. For a sequence of refinements of partitions the underlying
identifications compose by the Chinese remainder theorem and
cofinality of the completion ideals. For compatibility with proper
traces and affine changes of source coordinate see
\cite[Definition~9.3 and Lemmas~9.4--9.5]{LM}.
\end{proof}

\subsection{Convention on diagrams}\label{ss:diagram}
We work in the symmetric monoidal derived category of complexes
with mapping spaces \cite[Appendix~A.1--A.5]{LM}. All limits,
fibers and tensors are derived. We compute a finite open cover
by its \v Cech totalization and
$U\times_W^h V$ by
$\operatorname{Cone}(U\oplus V\xrightarrow{f-g}W)[-1]$ for
$U\xrightarrow f W\xleftarrow gV$. For spaces of cocycles
the pullback includes a path between the two restrictions.
We use this convention, in particular, when specifying what a
cochain must equal on a separation locus. We first form the finite
diagrams at fixed numbers of marks. Only afterwards do we take
inverse limits over the number of marks.

\section{Numerical curve labels and the index}\label{sec:degree}

The family $\sZ_{I;J}$ records the loops that remain after collision.
We now keep the numerical class of the curves that account for a
drop in contact order. There are three points to check. We must
compute the class for a one-parameter specialization, topologize
the set of possible labels in a family, and choose an index in
\eqref{eq:BM} that is locally constant for this topology. The last
two questions involve all line bundles on $M$, even if the classes
of the $D_i$ do not span the N\'eron--Severi space.

\subsection{Ample degree and specialization of contact orders}
Recall the monoid $E$ and the functions $d(\beta)=A\cdot\beta$,
$c(\beta)=-K_M\cdot\beta$ of the Introduction. For a line bundle
$L$ put $\beta(L)=c_1(L)\cdot\beta$ and write
\[
 d_D(\beta)=(D_i\cdot\beta)_{i=1}^r,\qquad
 \Lambda_{\ge e}=\prod_{d(\beta)\ge e}\C Q^\beta,\qquad
 \Lplus=\Lambda_{\ge1}.
\]
A congruence through pole loss $e$ means equality modulo
$\Lambda_{\ge e+1}$, coefficientwise in any auxiliary variables.
We complete graded objects by taking inverse limits of graded
truncations.

\begin{lemma}[Bounded ample degree]\label{lem:bounded-degree}
The sets $E_{\le b}=\{\beta\in E:d(\beta)\le b\}$ are finite,
$E_{\le0}=\{0\}$, and ample degrees define cofinal filtrations.
In fact only finitely many integral homology classes of
effective cycles have bounded ample degree. In particular
convolution defines multiplication on $\Lambda$.
\end{lemma}
\begin{proof}
Choose line bundles $L_1,\ldots,L_s$ whose degrees detect
numerical classes, for example lifts of a basis of the
N\'eron--Severi group modulo torsion.
For $l\gg0$ the bundles
$lA\pm L_j$ are ample in additive notation. Thus
$|\beta(L_j)|\le l\,d(\beta)$, bounding each integral
coordinate. Applying this also with two ample classes in
both orders proves cofinality. Only classes in
$E_{\le d(\beta)}$ enter the coefficient at $\beta$.

For the homological assertion choose a K\"ahler form in
$c_1(\mathcal O_M(A))$. On compact $M$ the integral of
each fixed smooth real two-form over an effective curve is
bounded in absolute value by a constant times its area,
by restricting to complex tangent lines. Apply this to
representatives of a basis of $H^2(M;\R)$ and use the
integral homology lattice modulo finite torsion.
\end{proof}

We call the spectrum of a discrete valuation ring a \emph{trait}.
After a finite base change, if necessary, we can order all marks.
A \emph{cluster} over a point $y$ of the special source line consists
of the distinct marked points $x$ of the generic source line whose
sections specialize to $y$. It may consist of a single point.

\begin{lemma}[Specialization of orders]\label{lem:wedge}
Let a point of $\sZ_{I;J}$ be given over a complete discrete
valuation ring $R$. For each cluster there is an effective numerical
class $\alpha$, a sum of classes of rational curves with nonnegative
multiplicities, such that
\[
 \sum_x v_x^{\rm gen}-v^{\rm sp}=d_D(\alpha).
\]
More generally, complete the source at the special marked point
and remove the marked sections. For any frame $u$ of $\gamma^*L$
on this punctured surface,
\[
 \sum_x\ord_x^{\rm gen}u-\ord^{\rm sp}u=\alpha(L),
\]
where we compute orders in the line bundles on the extended arcs.
The latter identities determine $\alpha$ uniquely.
\end{lemma}
\begin{proof}
\emph{Step 1. Resolving the map from the source.}
Translate the special marked point to $w=0$ and let $s$ be a
uniformizer of $R$. The completion along the product of the
sections in the cluster is $R\llbracket w\rrbracket$. Indeed this product is monic
and reduces to a power of $w$ modulo $s$. Its successive power
quotients are finite free over the complete ring $R$, hence taking
the inverse limit gives the $(s,w)$-adic completion. Thus the
source is the regular surface $\Spec R\llbracket w\rrbracket$. The frame $u$
exists since localization at $W$ preserves factoriality.
For a trait on a finite factor we can apply this construction
after taking the zero section of the omitted coordinates.

The tuple \eqref{eq:F} defines a rational map to $M$. Cancel the
common divisorial factor. The remaining base ideal is supported
at the closed point. Principalize it by successive point blowups
\cite[Tag~0AHH]{Stacks}. For the resolved morphism $f$ write
\[
             (s)=C+\sum_B m_B B,\qquad
             \alpha=\sum_B m_B f_*[B].
\]
Here $C$ is the strict transform of the special formal disk,
and $B$ ranges over the geometric exceptional components. Each
nonconstant summand comes from a projective line.
Degrees obtained over extension
fields are realized over $\C$ by spreading the finitely many
maps over a variety of finite type and taking a closed point
where their degrees for the $L_j$ are unchanged.

\emph{Step 2. Intersecting with the special fiber.}
On the resolved surface view $u$ as a rational section of $f^*L$.
Its divisor has horizontal part supported on the strict transforms
of the marked sections. Each meets the total special fiber with
multiplicity one. The vertical part is supported on exceptional
curves and has intersection zero with the principal divisor $(s)$.
Computing the same intersection on its components gives
\[
 \sum_x\ord_x^{\rm gen}u
    =\ord^{\rm sp}u+\sum_B m_B\deg_B f^*L .
\]
The term on the nonproper disk is the signed local intersection
length. Apply the formula to the distinguished section of
$\mathcal O_M(D_i)$ and then to the detecting bundles $L_j$ of
Lemma~\ref{lem:bounded-degree}. This proves both assertions and
independence of the resolution.
\end{proof}

\subsection{The curve-labelled collision family}

At a geometric point the pole loss is an integer. It is insufficient
to know this integer, or even the change in every component of the
contact vector, to recover $\alpha$. We therefore keep all possible
numerical labels, including those not realized by the exceptional
curves of a particular specialization.

\begin{definition}[Numerical curve labels]\label{def:sheets}
Choose a finite factor $Y$ of $\sZ_{I;J}$ retaining the collision
strata and exact contact conditions. Over $y\in Y(\C)$ take one
label $\beta_x$ for each distinct marked point $x$ of the source
line at $y$. The fiber of $\widehat Y\to Y$ consists of the tuples
satisfying
\begin{equation}\label{eq:sheet}
 \beta_x\in E,\qquad m_x=k\cdot v_x+d(\beta_x).
\end{equation}
The \emph{weight} is $m=\#I=\sum_x m_x$. The total \emph{pole loss}
is $\ell=\sum_x d(\beta_x)$. Define the \emph{boundary degree vector}
by
\[
    \rho_x=v_x+d_D(\beta_x)\in\Z^r,\qquad
    \rho=\sum_x\rho_x,\qquad k\cdot\rho_x=m_x .
\]
Its entries can be negative. The specialization rule for a cluster is
\begin{equation}\label{eq:transport}
             \beta_{\rm sp}=\sum_x\beta_x^{\rm gen}+\alpha ,
\end{equation}
where $\alpha$ is as in Lemma~\ref{lem:wedge}.
\end{definition}

The rule is consistent with the bound. Indeed
$m_{\rm sp}=\sum_x m_x$ and Lemma~\ref{lem:wedge} gives
\[
 m_{\rm sp}-w_A(v^{\rm sp})
       =\sum_x d(\beta_x^{\rm gen})+d(\alpha),\qquad
 \rho_{\rm sp}=\sum_x\rho_x^{\rm gen}.
\]
Thus a collision can increase pole loss while preserving the total
boundary degree vector. At a point carrying only evaluation marks
both the contact vector and the label are zero.

\emph{Example.}
Let $D=A$ be the graph $x=y^2$ in
$\PP^1_x\times\PP^1_y$. In homogeneous coordinates with
$x=X_0/X_1$, $y=Y_0/Y_1$ its section is $X_0Y_1^2-X_1Y_0^2$.
For the two families
\[
  ([w^2:s^2],[0:1]),\qquad ([1:0],[s:w])
\]
this section is $w^2$. Both specialize to the same constant
loop $(\infty,0)$. The exceptional classes are twice the
$x$-ruling and once the $y$-ruling, respectively, by testing the
two projection bundles in Lemma~\ref{lem:wedge}. At bound two
the incoming labels are zero. The limiting loops have the same
boundary degree vector $(2)$ and distinct curve labels.

\subsubsection*{Topology of the curve labels}
We endow $\widehat Y$ with a topology for which \eqref{eq:transport}
describes specialization. On a fixed contact locus we can use the
integers $\beta_x(L_j)$ as coordinates. Across a collision we need
to correct their sums by the change of the lattices of the extended
arcs. We construct these corrections first on the normalization of
the reduced finite factor and then descend them locally in the
analytic topology.

\begin{lemma}[Local coordinates for a cluster]\label{lem:label-coordinates}
Fix a group of marks on its separation locus from the other marks.
Locally on the finite factor there are integral coordinates on the
sum of its labels of the form
\[
  \bigg(\sum_x\beta_x(L_j)-b_{L_j}\bigg)_{1\le j\le s}
\]
with constructible offsets $b_{L_j}$. Two choices differ by a locally
constant translation. When the group specializes to one marked point,
constancy of these coordinates along a trait is equivalent to
\eqref{eq:transport}. On subdivision into separated groups, the
coordinates add up to a locally constant translation.
\end{lemma}
\begin{proof}
\emph{Step 1. Norms on the punctured source.}
Work on a reduced affine chart with ring $R$, setting the
free omitted coordinates to zero. Use just the chosen group
in $W$ and write $q=W(w)$, $V=S[1/q]$. Define the norm line
over $R(\!(q)\!)$ by
\[
 \mathcal N_L=\det_{R(\!(q)\!)}(\gamma^*L)
                  \otimes\det_{R(\!(q)\!)}(V)^{-1}.
\]
At each field point the analogous determinant of the extended
arcs defines a lattice $\ell_L$. For a frame $h_L$ of
$\mathcal N_L$ put
\[
 b_L(h_L)=-\ord_q(h_L:\ell_L),\qquad
       u_L=\sum_x\beta_x(L)-b_L(h_L).
\]
The order is taken in a lattice basis, and $x$ runs over the chosen
group. We use the vector of $u_{L_j}$. The order of a Laurent
unit is locally constant. At a given point the first nonzero
coefficients of the unit and its inverse bound their respective
orders from above nearby, and the orders sum to zero.

\emph{Step 2. Existence of local frames.}
On the finite normalization of $Y$ such frames exist locally.
Indeed for a normal local domain $R'$,
$\operatorname{Pic}(R'(\!(q)\!))=0$ by
\cite[Corollary~3.1.9]{BC}. Represent the line by an idempotent
$P$. At the local ring choose a column $a$ and row $b$ with
$bPa=1$. Truncating $a,b$ at large positive order preserves this
identity through order zero. Spread the finitely many coefficients
to an open neighborhood, shrinking to preserve the finitely many
equalities through that order. Then $bPa$ is a unit and $Pa$
is a frame. This does not require localization to commute with
completion.

\emph{Step 3. Change of order.}
On a trait use the norm of a punctured frame from
Lemma~\ref{lem:wedge}, separately for each special marked point.
Its order equals the sum of the orders on the arcs. The
quotient by a local parameter of a disk has length one over
the $q$-adic base, even at a multiple root. The displayed
coordinate thus has jump
\[
 u_L^{\rm sp}-u_L^{\rm gen}
 =\Big(\sum_{\rm sp}\beta_x-\sum_{\rm gen}\beta_x
                   -\sum_{\rm clusters}\alpha\Big)(L).
\]
A different frame has the same jump. With all $L_j$ this proves
the assertion for one cluster.

\emph{Step 4. Comparing the coordinates.}
The functions $b_L$ are constructible. On each
reduced collision stratum with fixed exact contacts divide out
the common factors of \eqref{eq:F} as in
Proposition~\ref{prop:finite-charts}. The extended arcs then
give the norm lattice in families. Locally a frame modulo $q$
lifts to a frame by completeness, and the change of frame after
inverting $q$ has locally constant order. Thus differences of
two prescriptions, including a sum over separated subgroups
or a change of monic parameter for the same completion, are
constructible functions with zero jump on every trait. Each
level set is closed. A missing point of its closure would be
reached by normalizing and completing a curve through that
point generically in the level set. The finitely many level
sets are therefore also open. The argument applies to any
integral relation among the numerical pairings, so the
topology does not depend on the detecting list.

\emph{Step 5. Descent to the finite factor.}
On the reduced double fiber product of the normalization over
$Y$ the differences are consequently locally constant, and on
the triple product they add. To descend analytically, translate
the coordinates near each preimage of a given point to agree
over the fiber, comparing the origins $-b_L$ even for an empty
label set. The defect on the double product then vanishes near
that fiber. Properness permits shrinking downstairs to obtain
agreement everywhere over the neighborhood. These choices can
be made semialgebraically. Use disjoint small balls at the
finitely many preimages and shrink off the closed images of
their complement and the disagreement locus.

\emph{Step 6. Change of presentation.}
For a finite-type base change $Y'\to Y$ compare the same
section of the omitted coordinates on
\[
                 (Y'^\nu\times_Y Y^\nu)_{\mathrm{red}},
\]
where $\nu$ denotes normalization of the reductions. On this
proper surjective cover of $Y'$ the two origins have the same
jumps along every trait. Their difference is locally constant
by the curve test. Aligning the origins over a fiber and
shrinking as above gives the pullback coordinates. This argument
does not require normalization to commute with base change.

For two sections of the omitted coordinates interpolate linearly
in the affine fibers. All retained tests are fixed along such a
line, so there is no exceptional increment since
$A\cdot\alpha=0$ by Lemma~\ref{lem:wedge} and $A$ is ample. In local
coordinates the identification of actual labels is constant
along the line. The coordinate changes on the product with
the interpolation interval are locally constant. Subdividing
that interval in finitely many such neighborhoods proves that
the endpoint identification is continuous in families. Apply
this comparison on common refinements of charts.
\end{proof}

\begin{lemma}[Topology and properness]\label{lem:finite}
Give $\widehat Y$ the topology generated by projection to $Y$
and the discrete cluster coordinates of
Lemma~\ref{lem:label-coordinates} on their domains. Then
$\widehat Y\to Y$ is proper with finite fibers and
constructible direct image of $\C$. It commutes with smooth
refinements, separation and partial diagonals with summed
bounds. The locus of pole loss at least $e$ is closed, and the
total boundary degree vector is locally constant.
\end{lemma}
\begin{proof}
\emph{Step 1. Neighborhoods.}
At a point of $Y$ take pairwise disjoint small disks about its
distinct marked points in the source line. Shrink on $Y$ so that
the marks stay in their respective disks. On $\widehat Y$ prescribe
one coordinate vector of Lemma~\ref{lem:label-coordinates} for each
disk. This gives a neighborhood basis since every group separated
from the others at the point is a union of such groups. Two lifts
of the same point are separated by these coordinates. The fibers
are finite by Lemma~\ref{lem:bounded-degree}.

\emph{Step 2. Closedness under specialization.}

We verify that limits in these coordinates are admissible.
Work first on a normal chart with frames. For each group
the possible coordinate vectors form a finite set by
constructibility and the ample bound. For specified values,
the image of the allowed locus is constructible. Stratify
by coincidence, contacts and the orders of the frames, then
test the finite list of labels. The same holds with a lower
bound on pole loss. A specialization along a trait preserves
admissibility, since \eqref{eq:transport} gives effective
labels, satisfies \eqref{eq:sheet} by \eqref{eq:balance},
and adds $\sum d(\alpha)$ to the pole loss. Thus the images are
closed by the curve test in Lemma~\ref{lem:label-coordinates}.
The conclusion descends under the finite normalization using
the local coordinate translations. For any sequence converging
downstairs we may now extract a subsequence with fixed cluster
coordinates, hence converging upstairs. This proves properness since
the spaces are Hausdorff and second countable, using the
countably based coordinate neighborhoods for the finitely
many partitions. The same argument with a lower bound proves
closedness of the pole loss condition.

\emph{Step 3. Constructibility and functoriality.}
On each collision stratum of fixed contact the actual labels
are locally constant, so proper base change gives a constructible
direct image. Equivalently triangulate the finite factor
compatibly with the incidence and contact loci and the
constructible order tests on the normalization. On an open
simplex take one copy for each label tuple. At a boundary
point the cluster sums of each copy have unique limits. Indeed, in
a sufficiently small neighborhood of the point in the
triangulation the incident simplex is connected, and the
cluster coordinates on it are locally constant. The resulting
face maps compose by additivity and are locally constant on
each open face, where the groups and the contacts are fixed.
This realizes the topology by gluing the copies along faces.

Equation~\eqref{eq:balance} cancels the change of $d_D(\beta)$
at each collision. The same curve test therefore gives local
constancy of the total boundary degree vector. On a diagonal a
merged group carries only its total label. The coordinates split
over separated groups and pull back under smooth refinement by
Lemma~\ref{lem:label-coordinates}.
\end{proof}

We write $\sZ^{\rm num}_{I;J}$ for the \emph{curve-labelled
collision family}. This notation means the compatible spaces
$\widehat Y$ on the finite factors. For cohomology we can equivalently
use the constructible sheaves $(\widehat Y\to Y)_*\C$.
The map to $\sZ_{I;J}$ may have empty fibers. We do not require
an algebraic structure on the spaces of labels. For unordered pole
marks the construction descends under the permutation of the labels
in $I$. Indeed, ordering is a finite quotient, the tuple $(\beta_x)_x$
is indexed by distinct points, and the neighborhoods in Step~1
are invariant under the stabilizers.

\subsection{The integral grading}

In the loop complex of $X$ a volume form normalizes the relative
dimension of the omitted loop directions \cite[\S8]{LM}. Here we
have a canonical bundle on $M$ and a numerical label at each marked
point. The degree of this bundle on the label compensates for the
change of the lattice of the extended arc. This is why the grading
involves $c(\beta)$ even though the pole loss is $d(\beta)$.

\begin{definition}[Index of a curve-labelled loop]\label{def:index}
Fix the marked points. For $\mathbf v=(v_x)_x$ let $d_{\mathbf v}$
be the local complex dimension on the finite factor of the fiber
of the exact contact locus over this configuration. Put
\begin{equation}\label{eq:index}
          \delta=d_{\mathbf v}+\sum_x |v_x|
                         +c\Big(\sum_x\beta_x\Big).
\end{equation}
Use this index in \eqref{eq:BM} on $\widehat Y$. Equivalently,
for $p:\widehat Y\to Y$ use
$Rp_*(\C_{\widehat Y}[2\delta])$ on the compact-support side.
The shift precedes the direct image since two labels over the
same point can have different indices.
Denote by $B_m^{\rm num}$ the resulting normalized complex when
$m$ pole marks are fixed at $0$. At $m=0$ use one evaluation
mark there. The subscript $m$ denotes the weight.
\end{definition}

The one-point complex depends on the allowed numerical labels.
For example, take $M=\PP^1$, $D=\{\infty\}$ and $A=2D$.
With affine coordinate $y$ we can take $g_1=y$ and $g_2=y^2$.
At bound one the equations on an $R$-point read
\[
 w y\in R\llbracket w\rrbracket,\qquad w y^2\in R\llbracket w\rrbracket
 \quad\Longleftrightarrow\quad
 y=a_{-1}w^{-1}+a_0+a_1w+\cdots,\qquad a_{-1}^2=0.
\]
Thus the stage can see a nonzero nilpotent coefficient. Its
reduction is the arc space of $\A^1$, and the normalized
cohomology of this pole stage is one-dimensional \cite[Definition~3.18]{LM}.
To occur in the curve-labelled stage a point must in addition
satisfy $1=2v+2\deg\beta$. This has no solutions, so
$B_1^{\rm num}=0$.

\begin{lemma}[Compatibility of the index]\label{lem:index}
The index \eqref{eq:index} is locally constant on $\widehat Y$,
adds under separation, is unchanged under base change in
positions, and increases by $e$ on smooth refinement of
relative dimension $e$.
\end{lemma}
\begin{proof}
\emph{Step 1. A relative index in a frame.}
We compare the omitted directions with the unrestricted tangent
space to the arc space of $M$. First make the comparison over the
punctured source, where the loop is defined in families.
Use a local frame $h_K$ of $\mathcal N_{K_M}$ on the normalization.
At a point with residue field $F_0$, put
$K=F_0(\!(q)\!)$ and $T_q=K[w]/(W(w)-q)$.
For $p=\deg W$ let $L_\pi$ be the kernel of the coefficient map
\[
 (\gamma^*\Omega_X^1)\,dq\longrightarrow
              \Omega^1_{U/Y}|_{\rm point},\qquad
 b\,dg\,dq\longmapsto
   [q^{-1}w^{p-1}]\bigl(b\,d_{U/Y}(g(\gamma))\bigr).
\]
Differentiate before restricting to the point and use the basis
$1,\ldots,w^{p-1}$ over $K$. For a $T_q$-basis $e=(e_i)$ of
$\gamma^*\Omega_X^1$ let $L_e$ be the $F_0\llbracket q\rrbracket$-span of
$w^j e_i\,dq$, $0\le j<p$, and $h_e$ the norm of
$\bigwedge_i e_i$. With
$[L:L']=\dim(L/(L\cap L'))-\dim(L'/(L\cap L'))$ put
\[
           \delta(h_K)=[L_\pi:L_e]+\ord_q(h_K/h_e).
\]
Changing $e$ by a matrix $G$ changes the first term by
$\ord_q\operatorname{Nm}(\det G)$ and the second by its negative.
Indeed, with $V=\gamma^*\Omega_X^1$, the determinant identity is
\[
 \det_K\operatorname{Res}_{T_q/K}V
      \simeq\mathcal N_{K_M}\otimes(\det_K T_q)^{\otimes n}.
\]
Trivialize the last factor by the monomial basis of $T_q$ and
suppress the fixed symbol $dq$. Rescaling one vector of the
restricted basis by $h_K/h_e$ then computes the same relative
dimension in a basis of determinant $h_K$.

\emph{Step 2. Specialization of the relative index.}
By
\cite[Lemma~8.1, including the locally closed variant after
its proof]{LM}, in a free basis over $R(\!(q)\!)$ of rank
$a=np$ on a test ring $R$, for some $N$ one has
\[
 q^NR\llbracket q\rrbracket^a\subset L_\pi\subset q^{-N}R\llbracket q\rrbracket^a,\qquad
 L_\pi/q^NR\llbracket q\rrbracket^a\ \text{finite projective over }R
\]
with formation commuting with change of $R$. The extra
remainder cut of Proposition~\ref{prop:finite-charts} adds
only finitely many coefficient relations. On a trait,
$R\llbracket q\rrbracket[1/q]$ is a principal ideal domain since it is factorial of dimension one
after the unique height-two prime of the regular local ring
has been removed. Choose a free basis and adjust its determinant
as above. The rank of the displayed quotient minus $Na$
computes $\delta(h_K)$ at both points. This uses the kernel
calculation of \cite[proof of Proposition~8.2(i)]{LM}.

\emph{Step 3. Comparing with the arc lattice.}
To compute the index on a contact stratum take $e$ regular
on the extended arcs. The residue pairing identifies $L_e$
with the annihilator of the unrestricted arc tangent lattice. The coefficient of $w^{p-1}$ gives a perfect pairing on $S$
over $F_0\llbracket q\rrbracket$, with antidiagonal entries one and zeros
before the antidiagonal. The omitted variations lie in that
tangent lattice since the contact tests are retained. Within
it the contact equations have codimension $\sum_x|v_x|$.
Within their tangent kernel the omitted directions have
codimension $d_{\mathbf v}$ by Proposition~\ref{prop:finite-charts}.
Dualizing this finite quotient gives
$[L_\pi:L_e]=d_{\mathbf v}+\sum_x|v_x|$.

\emph{Step 4. Removing the choice of frame.}
Since $h_e$ generates the regular norm lattice, the previous
calculation gives
\[
 \delta=\delta(h_K)+b_{K_M}(h_K)-\sum_x\beta_x(K_M)
        =\delta(h_K)-u_{K_M}.
\]
In the last expression $u_{K_M}$ denotes the corrected sum in
Lemma~\ref{lem:label-coordinates} for the entire configuration.
Step~3 and constructibility of $b_{K_M}$ imply constructibility
of $\delta(h_K)$. Step~2 and the curve test then give its local
constancy. Lemma~\ref{lem:label-coordinates} gives the same for
$u_{K_M}$ on the labelled space. Their difference is independent
of the frame and descends along the normalization. Finally,
the dimensions of the fixed-position strata add under separation,
are unchanged by base change in the positions and increase by
$e$ under a smooth refinement of relative dimension $e$.
Apply \eqref{eq:index}.
\end{proof}

\subsubsection*{The one-point complexes and translation of labels}

Let $\sP_v$ denote the locus of arcs in $M$ with exact contact
vector $v$ along $D$ as in \cite[(9)--(10) and Proposition~3.7]{LM}.
Write $B_m^{\rm num}(v,\beta)$ for the normalized chains of the
locally closed piece of the one-point family with this contact
and label $\beta$. Its index is restricted from the whole family.

\begin{proposition}[One-point strata and curve monomials]\label{prop:site-actions}
For $m=w_A(v)+d(\beta)$ there is an equivalence
\[
 B_m^{\rm num}(v,\beta)\simeq
              C^*(\sP_v;\C)[-2(|v|+c(\beta))].
\]
In particular $B_0^{\rm num}\simeq C^*(X;\C)$. For $\lambda\in E$,
add $d(\lambda)$ pole marks at a specified marked point $y$ and
replace $\beta_y$ by $\beta_y+\lambda$. The resulting closed
embedding induces a proper trace of degree $2c(\lambda)$,
in particular
\[
 Q^\lambda:B_m^{\rm num}\longrightarrow
                     B_{m+d(\lambda)}^{\rm num}[2c(\lambda)] .
\]
These translations compose by addition. On a separation locus,
the summand of total boundary degree vector $\rho$ is the direct
sum of exterior products indexed by splittings of $\rho$.
\end{proposition}
\begin{proof}
On a smooth factor of the one-point stratum the dualizing
complex is $\C[2d_{\mathbf v}]$. Subtracting $2\delta$ gives
the displayed shift. The higher arc coefficients form affine
fibers over any sufficiently high jet, and at contact zero the
arc space retracts to $X$ by scaling the source parameter.

For translation, multiply $F$ by $(w-y)^{d(\lambda)}$.
Division with remainder identifies the closed pole condition
with the original family, using identical omitted variables.
On the labels the map is continuous since it translates the
cluster coordinate by the constant vector $(\lambda(L_j))_j$
for groups containing $y$ and fixes the others. It is injective
by cancellation and proper by Lemma~\ref{lem:finite}. The index
increases by $c(\lambda)$. Functoriality of proper traces gives
the composition law.

Finally, the proper direct image of the constant sheaf on
$\widehat Y$ has stalk the functions on the finite fiber. Its
generization maps are precomposition with the specialization maps
of the labels. Dually, one adds the coefficients of labels that
merge. On separated groups the labels are independent and the
boundary degree vectors add. Decompose the exterior product of
Lemma~\ref{lem:chains} accordingly.
\end{proof}

For the two families in the example following
Definition~\ref{def:sheets}, the remaining contact is zero.
Since $c_1(T(\PP^1\times\PP^1))$ has degree two on either ruling,
the two copies of the same contact locus contribute with degree
shifts $8$ and $4$, respectively.

\section{The collision equations}\label{sec:tower}

Suppose first that the only marks are pole marks. A configuration
with at least two distinct marked points on the source line can
be separated into smaller configurations. Given compatible cocycles on
the smaller configurations, their exterior products prescribe
a cocycle away from the small diagonal. We wish to extend it
across the diagonal for every number of marks, keeping track
of the comparisons between all ways of separating them. This
is the equation for a boundary system.

If we also fix an evaluation mark, one of the factors of every
separated product is distinguished. We may vary the class in
this factor while keeping the boundary system in all the others.
The resulting extension problem is linear. We describe both
problems on cochains, then identify their equations with those
of an $L_\infty$-algebra and a module over it.

\subsection{The boundary system}
For a finite set $I$ indexing pole marks and a semialgebraic
open $V\subset\C^I$ of their positions, put
\[
 \sB_I(V)=\sB\big(\sZ^{\rm num}_{I;\varnothing}|_V\big),
 \qquad \sB_I=\sB_I(\C^I).
\]
We use the normalization of Definition~\ref{def:index}. Let
$\Delta_I$ be the small diagonal, where all $w_i$ coincide.
For a partition $\pi$ of $I$, its separation locus is
\[
 U_\pi=\{w:w_i\ne w_j\text{ for }i,j
                    \text{ in distinct blocks of }\pi\},\qquad
 U_I^\circ=\bigcup_{|\pi|\ge2}U_\pi .
\]
Thus $U_I^\circ=\C^I\setminus\Delta_I$. The condition on $U_\pi$
leaves the positions \emph{within} each block unrestricted.
For example, on $U_{\{1,2\}\mid\{3\}}$ the first two pole
marks may collide. Lemmas~\ref{lem:chains} and~\ref{lem:finite} give
the product
\[
   \bigotimes_{B\in\pi}\sB_B\longrightarrow\sB_I(U_\pi)
\]
by restriction of the exterior product to this open.

Write $\mathfrak S_I$ for the group of permutations of $I$.
For $m=|I|>0$ put
\[
 V_m=\sB_I^{\mathfrak S_I},\qquad
 W_m=\sB_I(U_I^\circ)^{\mathfrak S_I},\qquad
 r_m:V_m\longrightarrow W_m
\]
with $r_m$ given by restriction. Taking invariants is exact
over $\C$. This allows us to use any set of $m$ labels, with
the identifications induced by relabelling. For a complex $V$
let $\mathbb V(V)=\operatorname{Map}(\C,V)$ be the space of its
degree-zero cocycles, including homotopies. In particular
$\pi_0\mathbb V(V)=H^0(V)$.

\begin{definition}[Boundary systems and gauge paths]\label{def:mc}
A \emph{boundary system} $b$ consists of invariant degree-zero
cocycles $b_I$ for finite sets of pole marks, with
$b_\varnothing=1$, and the following extension data.
Given the data $b_{<m}$ up to weight $m-1$, the prescription
$p_I(b_{<m})$ on $U_I^\circ$ is
\[
       p_I(b_{<m})|_{U_\pi}=
            \left.\boxtimes_{B\in\pi} b_B\right|_{U_\pi}
                   \qquad (|\pi|\ge2).
\]
Here $b_B$ denotes the previously chosen cocycle with labels
in $B$. On intersections we use the comparisons for the
smaller blocks as in Lemma~\ref{lem:prescriptions} below.
The spaces of truncations $\mathcal S_m$ and of systems
$\mathcal S$ are defined recursively by
\[
 \mathcal S_0=\pt,\qquad
 \mathcal S_m=\mathcal S_{m-1}
     \times^h_{\mathbb V(W_m)}\mathbb V(V_m),
 \qquad \mathcal S=\holim_m\mathcal S_m ,
\]
where the maps are $p_I$ and $\mathbb V(r_m)$. Thus a lift
includes a path from $r_m b_I$ to $p_I(b_{<m})$.
A gauge path is a path in $\mathcal S$.
\end{definition}

For $m=1$ the open $U_I^\circ$ is empty, so one simply chooses
$b_{\{1\}}$. For $m=2$ the restriction of $b_{\{1,2\}}$ to
$w_1\ne w_2$ comes with a homotopy to the exterior product
of the two copies of $b_{\{1\}}$. With three marks, the
decompositions $\{1,2\}\mid\{3\}$ and $\{1\}\mid\{2,3\}$
overlap where all positions are distinct. Both comparisons
with the threefold exterior product use the homotopy chosen
at weight two. This explains why an equality of cohomology
classes at each weight would give insufficient data.

\subsection{The pointed complex}
Fix an evaluation mark $*$ at $a_*=0$, with no contribution
to the pole bound. For $m=|I|\ge0$ denote by $V_{m,*}$ the $\mathfrak S_I$-invariants
of the normalized complex of $\sZ^{\rm num}_{I;\{*\}}$ on
this slice, and by $W_{m,*}$ the corresponding complex on
$\C^I\setminus\{\mathbf 0\}$. This open is the union of the
$U_\pi$ for partitions of $I\sqcup\{*\}$ with at least two
blocks, using the position $0$ for $*$. Let $B_*$ be the unique
block of $\pi$ containing $*$. For a pointed cochain already
constructed in smaller weights, $x_{B_*}$ denotes its value
for the pole marks $B_*\setminus\{*\}$ and the fixed mark $*$.

\begin{definition}[The pointed complex]\label{def:root}
Fix a boundary system $b$. Start with $R_0=V_{0,*}=B_0^{\rm num}$.
For $m>0$ define $p_m^*:R_{m-1}\to W_{m,*}$ by
\[
    p_m^*(x)|_{U_\pi}
      =\left.(x_{B_*}\boxtimes\!\!
          \mathop{\boxtimes}_{B\in\pi,\ B\ne B_*} b_B)
                \right|_{U_\pi},\qquad |\pi|\ge2 .
\]
Here the superscript $*$ refers to the evaluation mark.
Exactly one factor involves $x$, so this map is linear. Define
\begin{equation}\label{eq:ind}
 R_m=V_{m,*}\times^h_{W_{m,*}}R_{m-1},
 \qquad
 V_{m,*}\xrightarrow{\rm res}W_{m,*}
       \xleftarrow{p_m^*}R_{m-1}.
\end{equation}
The \emph{pointed complex} for $b$ is $\sR_b=\holim_m R_m$.
Equivalently, in a mapping cone model, a degree-$j$ cocycle
at step $m$ is a cocycle $x_{<m}$ in $R_{m-1}$, a cocycle
$x_I$ in $V_{m,*}$ and a cochain $h_I$ of degree $j-1$ in
$W_{m,*}$ with
\[
              \dd h_I=x_I|_{\C^I\setminus\{\mathbf 0\}}-
                                    p_m^*(x_{<m}).
\]
The decreasing weight filtration on $\sR_b$ has $m$-th term
$\fib(\sR_b\to R_{m-1})$, with $R_{-1}=0$.
\end{definition}

For instance, the first extension asks for a cochain on
the collision family with one moving pole mark and one
fixed evaluation mark. On $w_1\ne0$ it must agree, up to
the specified homotopy, with
$x_{\{*\}}\boxtimes b_{\{1\}}$. At weight two the three opens
for two-block partitions have the prescriptions
\[
\begin{array}{c|l}
 \text{open}&\text{value}\\ \hline
 w_2\ne0,\ w_2\ne w_1 & x_{\{*,1\}}\boxtimes b_{\{2\}}\\
 w_1\ne0,\ w_1\ne w_2 & x_{\{*,2\}}\boxtimes b_{\{1\}}\\
 w_1,w_2\ne0 & x_{\{*\}}\boxtimes b_{\{1,2\}} .
\end{array}
\]
On each intersection all three positions are distinct, and
the common refinement has value
$x_{\{*\}}\boxtimes b_{\{1\}}\boxtimes b_{\{2\}}$.
Only the origin of the plane remains to be filled in.
Notice that the third row already uses $b$ in weight two.
At every weight one constructs the boundary system first.

\begin{lemma}[Separation and the obstruction to extension]\label{lem:prescriptions}
The prescriptions in Definitions~\ref{def:mc} and~\ref{def:root}
define maps to the indicated spaces of cocycles and complexes,
respectively. They admit a simultaneous model by compatible
forms on flags of partitions, functorial for coherent maps
preserving restrictions and separated products. Objectwise
equivalences induce equivalences of towers, including the
pointed towers at corresponding systems. The restriction fibers are
\begin{equation}\label{eq:plane}
 \fib(r_m)\simeq B_m^{\rm num}[2],\qquad
 \fib(R_m\to R_{m-1})\simeq B_m^{\rm num}
                      \qquad (m>0).
\end{equation}
The second complex is the weight-$m$ graded piece.
The respective obstructions to lifting $b_{<m}$ and
$x\in H^j(R_{m-1})$ are
\[
  \partial[p_I(b_{<m})]\in H^3(B_m^{\rm num}),\qquad
  \partial p_m^*[x]\in H^{j+1}(B_m^{\rm num}).
\]
Each lift exists if and only if its obstruction vanishes.
\end{lemma}
\begin{proof}
\emph{Separated products.}
We first specify the compatibilities available on the complexes of
the collision families. The compatibilities to be chosen as part of
a system will enter in the next step.

Use a discrete colored operad. A color consists of a finite
set of pole marks, possibly a distinguished evaluation mark at
zero, and a semialgebraic open in the space of positions of the
pole marks. An operation identifies the disjoint union of the
input sets with the output set, respecting the kinds of marks.
In particular a pointed output has exactly one pointed input.
The output open must project into each input open and must
separate the positions of different inputs. Substituting
partitions in the blocks of a partition gives composition.
Unary operations include restrictions and relabellings.
We treat the empty configuration by the scalar unit.

By Lemmas~\ref{lem:chains} and~\ref{lem:finite}, the output
family identifies with an open in the product of the input
families. On compactly supported cochains use extension by
zero from this open and the K\"unneth identification. Duality
gives the desired product. Along a tree of substitutions each
composite is extension from the same final open. The adjunction
for extension by zero identifies the comparison with the
identity there. This construction is compatible with
substitution on every subtree. The indices add, and base
change on the finite presentations preserves these adjunctions.
We obtain an algebra over the operad in the symmetric monoidal
derived category of Section~\ref{ss:diagram}.

We use a strict cochain model simultaneously for this entire
algebra by \cite[Theorems~2.7.1 and~4.1.1]{Hinich}. The
operation spaces are discrete. Their linearizations are
admissible and cofibrant as symmetric collections over $\C$.
The rectification equivalence is taken after inverting
objectwise quasi-isomorphisms. In this way a single model
accounts for restriction and product in every order.

\emph{Forms on flags.}
A homotopy comparing a restriction and a product is represented by
forms on an interval. For a sequence of refinements we use forms
on a simplex, with one vertex for each partition in the sequence.
Use the cochain algebra of polynomial differential forms on
$\Delta^q$,
\[
 \Omega_q=\frac{\C[t_0,\ldots,t_q]\otimes
            \bigwedge(\dd t_0,\ldots,\dd t_q)}
          {(\sum t_i-1,\sum\dd t_i)},\qquad
 |t_i|=0,\quad |\dd t_i|=1,
\]
with the de Rham differential.
For a diagram $V$ on a finite poset $P$ let
$\operatorname{Tot}_P V$ consist of compatible families
\[
 u_{\pi_0<\cdots<\pi_q}\in V(\pi_q)\otimes\Omega_q .
\]
Use the total differential. On the face omitting $\pi_i$
with $i<q$ the restriction is the form on the shorter flag.
On the last face it is the form on the shorter flag followed
by $V(\pi_{q-1})\to V(\pi_q)$. Repetitions are obtained by
pullback along degeneracies.

Restriction of polynomial forms to the boundary is surjective.
First extend successively from the faces $t_i=0$, $i<q$.
For each of them pull back the residual form by setting $t_i=0$
and adding $t_i$ to $t_q$. This preserves vanishing on all
earlier faces.
For the residual form $\rho$ on $t_q=0$ put
$S=\sum_{i<q}t_i$ and $r_i=t_i/S$. Then $S^N r^*\rho$ extends
$\rho$ for $N$ large enough to clear denominators with a
factor $S$ to spare. It vanishes on each earlier face by
density of $S\ne0$ there for $q>1$, and by the factor $S$
for $q=1$. The case $q=0$ is empty.

Thus restriction to a subposet is degreewise surjective, by
adjoining the missing flags in order of dimension. We check
that integration identifies this model with the homotopy limit.
Filter by flag skeleta and compare with the normalized
cosimplicial replacement,
with differential $(-1)^q d_V$ plus the alternating sum of
cofaces in flag degree $q$. Send $v\otimes\omega$ on a
$q$-flag to $(-1)^{q|v|}v\int_{\Delta^q}\omega$, integrating
only the top form degree. Stokes' formula gives a cochain
map. On the kernels for each new $q$-flag it is
\[
 V(\pi_q)\otimes\Omega(\Delta^q,\partial\Delta^q)
       \longrightarrow V(\pi_q)[-q].
\]
Contraction to a vertex gives the absolute polynomial de Rham
calculation. The restriction sequence and induction over the
faces give the relative one, with integration carrying the
oriented top class to $1$. The displayed map is therefore a
quasi-isomorphism, proving the comparison by finite induction.
The normalized replacement computes the derived limit since
the simplicial resolution of the constant
diagram by representables evaluates at $\pi$ on the nerve of
$P_{\le\pi}$, which has terminal object $\pi$.

\emph{The extension data.}
Apply this construction to the poset $P$ of all partitions,
with coarser partitions first. Write $P^\circ$ for the poset
obtained by deleting the one-block partition and $V(\pi)$ for
the complex on $U_\pi$ before taking invariants. Include the
fixed mark when constructing the pointed complex. The
intersection of a collection of separation loci is the open
for the common refinement. The functor from nonempty subsets
of cover indices to $P^\circ$ given by common refinement is
initial. Indeed the subsets whose common refinement is coarser
than or equal to $\pi$ have a largest element, the set of all
indices coarser than or equal to $\pi$.

By the initial vertex of $P$ and open descent for $P^\circ$,
respectively, the map
\[
    \operatorname{Tot}_P V\longrightarrow
    \operatorname{Tot}_{P^\circ}V
\]
models restriction to the complement of the small diagonal.
It is degreewise surjective, also on invariants. Hence ordinary
pullback along this map computes the homotopy pullback.
On cocycle spaces the corresponding map is a fibration in the
model by polynomial forms. Indeed, in a horn lifting problem
first lift the underlying degree-zero form using surjectivity
of restriction to faces. The error in closedness lies in the
kernel complex tensored with forms vanishing on the horn.
The latter forms are acyclic by contraction to the common
vertex of the faces of the horn, so one can correct the lift.
Extending a prescribed family of forms amounts to giving
the value at the one-block vertex
and the forms on all flags beginning there, subject to their
face conditions.

To construct the prescribed family, let
$\pi_0<\cdots<\pi_q$ be a flag in $P^\circ$. Intersect its
blocks with each $B\in\pi_0$, discarding empty intersections.
This gives a flag on $B$ starting at its one-block partition,
possibly with repetitions. Use the extension data on $B$,
pulling back by degeneracies at repetitions. Multiply the
resulting forms on the same simplex and take the separated
product on $U_{\pi_q}$. For the boundary system each block
has smaller weight. In the pointed case $B_*$ has smaller
weight and the other blocks use the already constructed
boundary system, including $b_I$ for $\{*\}\mid I$.

Deleting the first vertex now gives the product prescribed
by the new first partition, by the face conditions within
each old block. All other faces and degeneracies act
blockwise. The construction commutes with permutations,
and for a family parametrized by a simplex one multiplies
also in its algebra of parameter forms. This defines the
two prescriptions. Precisely one pointed factor occurs
throughout the second construction.

\emph{Fibers and obstructions.}
By \eqref{eq:loc}, $\fib(r_m)$ is computed on $\Delta_I$.
There is a single point of the source carrying all $m$ pole
marks. Translation identifies the family there with the
product of the one-point family at zero and a free complex
line. Its oriented fundamental class gives the shift $[2]$
in \eqref{eq:plane}. In \eqref{eq:ind} the fiber of the
projection to $R_{m-1}$ is the fiber of $V_{m,*}\to W_{m,*}$.
The common position is now fixed, so the same argument
gives $B_m^{\rm num}$ without a shift. Permutations act
trivially on both diagonals, since there is only one pole
bound and one curve label at the common position. The
fiber sequence of $\sR_b\to R_m\to R_{m-1}$ identifies
the second fiber with the weight quotient. The connecting
homomorphisms for the two restrictions have targets
$H^1(B_m^{\rm num}[2])=H^3(B_m^{\rm num})$ and
$H^{j+1}(B_m^{\rm num})$, respectively. Exactness gives
the asserted tests for existence of a lift.

\emph{Functoriality.}
A simplex of systems gives the pointed pullbacks over
$\Omega_q$ with the same parameter in every block. On the
weight fibers just computed the face and degeneracy maps
are the identity tensored with the corresponding maps of forms,
hence equivalences by contraction of the simplex. Induction
gives equivalences on the pointed truncations. Thus the
pointed complexes vary coherently over the space of systems.

Strict morphisms of the diagrams preserve this construction.
Objectwise quasi-isomorphisms give equivalences by induction
using the homotopy pullbacks, first at each weight and then
on the limit. Thus the construction factors through the
localization at these morphisms. By the rectification equivalence
it applies to coherent morphisms, including diagrams of such
morphisms. For each additional geometric operation one must
still supply its comparisons with separation.
\end{proof}

\begin{proposition}[Curve monomials on the pointed complex]\label{prop:root-action}
The pointed complex $\sR_b$ has a continuous $\Lambda$-action.
For $\lambda\in E$ and $d=d(\lambda)$, its action on values
with ordered pole marks, from weight $m$ to weight $m+d$, is
\begin{equation}\label{eq:dummy}
       Q^\lambda=d!\sum_{|S|=d}(\iota_{S,\lambda})_* ,
\end{equation}
where the sum runs over subsets $S$ of the output pole marks.
The map $\iota_{S,\lambda}$ inserts the marks of $S$ at zero
and adds $\lambda$ to the curve label there. We identify the
remaining pole marks with the input marks, independently of
the bijection by invariance. We use the \emph{divided convention}
on the weight quotients, dividing the value at one point with
$m$ ordered pole marks by $m!$. In this convention the induced
map on the quotients is the single translation of
Proposition~\ref{prop:site-actions}. A gauge path induces an
equivalence of filtered $\Lambda$-complexes.
\end{proposition}
\begin{proof}
We explain how the formula acts on extension data. It gives
zero in output weights below $d$. For an output open $V$ and
a choice of $S$, impose $w_i=0$ for $i\in S$ and pull $V$ back
to the remaining position space. On this open take the
pointed complex for the remaining marks shifted by
$[-2c(\lambda)]$. Sum over $S$ and keep the complexes with
no evaluation mark unchanged.

For a flag with nonempty inverse image on its last open, all
of $S$ belong to the last distinguished block. Delete them
from the partitions throughout the flag, using degeneracies
for repetitions. This supplies the input forms on that
summand. By proper base change, restriction of the trace of
Proposition~\ref{prop:site-actions} to a separated product
is the trace on its distinguished block times the identity
on every other block. The traces multiplied by $d!$ thus give
a map of the diagrams of Lemma~\ref{lem:prescriptions}, of
degree $2c(\lambda)$ before shifting the input.

For two successive translations, fix the union of the two
subsets in the final set of marks. The number of ordered
splittings gives
\[
 d!d'!\binom{d+d'}{d}=(d+d')!.
\]
For any number of translations the choices are ordered
disjoint subsets of the final set, independently of the
parenthesization. The corresponding proper maps compose by
addition of labels, already on the pullbacks of functions
dual to the traces. This proves the action law. On a weight
quotient every choice of $S$ gives the same translation,
with combined scalar
\[
 d!\binom{m+d}{d}\frac{m!}{(m+d)!}=1 .
\]
Lemma~\ref{lem:bounded-degree} gives only finitely many
contributions to any fixed output weight. This proves
continuity and extends the action to $\Lambda$.
For a path, form \eqref{eq:ind} over polynomial interval forms.
Endpoint evaluations commute with the traces and are equivalences
on \eqref{eq:plane}, since the interval contracts. Induction
on $m$ and passage to the limit give the equivalence.
\end{proof}

\subsection{A cochain presentation of the higher operations}

We pass from the extension data to equations on the one-point
complexes. The extra variables in these equations record the
homotopies on separation loci. Their differentials are the
differences between restricted and prescribed values.

\begin{lemma}[The Maurer--Cartan description]\label{lem:CE}
The tower of boundary systems and the pointed tower have a
model by a complete $L_\infty$-algebra and a module over it.
The shifted linear input in weight $m>0$ is quasi-isomorphic
to $B_m^{\rm num}[2]$, and the module input in weight $m\ge0$
to $B_m^{\rm num}$. All Taylor maps preserve total weight.
The Maurer--Cartan space is equivalent to $\mathcal S$, and
the module twisted by $b$ is equivalent to $\sR_b$.
\end{lemma}
\begin{proof}
\emph{Coordinates on the space of systems.}
For a perfect complex $V$ and a commutative differential graded
$\C$-algebra $R$, use
\[
 \mathbb V(V)(R)=\operatorname{Map}(\C,V\otimes R)
    \simeq\operatorname{Map}_{\rm cdga}(\Sym(V^\vee),R).
\]
This is duality followed by the free algebra adjunction.
For unbounded cochain gradings and a cofibrant source the
mapping space on the right uses maps into $R\otimes\Omega_\bullet$
\cite[Theorem~2.7.1]{Hinich}. On the left use degree-zero
cycles with the same forms. Tensoring the finite flag diagrams
of Lemma~\ref{lem:prescriptions} with $R$ commutes with their
finite limits. Multiplying the $R$-coefficients in each
separated product defines the two towers over $R$.

Inductively suppose the boundary systems of weights below $m$
are represented by a free graded commutative algebra $F_{<m}$
with differential, starting at $F_{<1}=\C$. Evaluate $p_I$
in the flag model on the universal system over $F_{<m}$
corresponding to its identity map. We can now replace the
single arrow $r_m$ by an equivalent arrow of bounded
finite-dimensional complexes, since both terms are perfect.
Transport the universal value to this model, keeping the names
$V_m,W_m$ for the two terms. By duality we obtain a cochain map
\[
       p_I^\vee:W_m^\vee\longrightarrow F_{<m}.
\]
Its composite with a map $F_{<m}\to R$ represents the
prescription on the corresponding lower-weight system.
Give the coordinates adjoined in step $j$ weight $j$ and
the forms weight zero. The separated products add weights,
so the universal value has weight $m$. Representatives
preserving weight exist by splitting the complexes in
each weight over $\C$.

The extension problem is represented by the derived pushout
of $F_{<m}\leftarrow\Sym(W_m^\vee)\to\Sym(V_m^\vee)$.
Explicitly, take
\[
 \begin{split}
 F_{\le m}&=F_{<m}\otimes\Sym(V_m^\vee\oplus W_m^\vee[1]),\\
 d\bar u&=r_m^\vee u-p_I^\vee u-\overline{du},
                \qquad u\in W_m^\vee .
 \end{split}
\]
Here $|\bar u|=|u|-1$ and $V_m^\vee$ has its internal
differential. Both maps on $W_m^\vee$ are chain maps, so
$d^2=0$. To verify the pushout assertion, factor
$\Sym(W_m^\vee)\to\Sym(V_m^\vee)$ through
\[
 \Sym\big(W_m^\vee\oplus V_m^\vee\oplus W_m^\vee[1]\big),
 \qquad d\bar u=r_m^\vee u-u-\overline{du}.
\]
Adjoin $V_m^\vee$ first and then the shifted generators,
ordering each complex by a basis of cycles followed by
complementary vectors. This gives a relative cofibrant
extension. Sending $u$ to $r_m^\vee u$ and $\bar u$ to zero
is a quasi-isomorphism since the difference generators and
their shifts form a contractible complex and symmetric
powers are exact over $\C$. Pushout of this extension
preserves quasi-isomorphisms of the other input, by the
increasing filtration by number of shifted generators. Its
graded pieces tensor with free complexes. Hence substituting
$p_I^\vee$ computes the derived pushout, whose mapping space
into $R$ is the required homotopy pullback. Since all generators
of $F_{<m}$ have positive weights smaller than $m$, every
value of $p_I^\vee$ is decomposable. The linear differential
in the new coordinates is therefore dual to that of
$\fib(r_m)$.

\emph{Pointed coordinates.}
Over the algebra of boundary systems start with the free
module generated by $R_0^\vee$. At step $m$ adjoin
$V_{m,*}^\vee\oplus(W_{m,*})^\vee[1]$ as module generators.
Use the same differential as above with the pointed restriction
and the transpose of $p_m^*$, evaluated on the universal
lower-weight pointed input and boundary system through
weight $m$. This construction can also be carried out in
the free algebra with an auxiliary grading counting the
pointed coordinates. Even on comparison simplices the
prescription is linear in these coordinates. The differential
therefore preserves this grading and the part of auxiliary
degree one is the indicated module.

At each finite stage base change along the algebra map
representing $b$ and dualize over $\C$. The shifted difference
generators give the fiber cones of \eqref{eq:ind}. At the
augmentation the prescription vanishes since each separated
pointed term has a factor of positive weight without an
evaluation mark. Thus the module inputs are the weight
fibers in \eqref{eq:plane}, together with $R_0$.

\emph{The operations.}
Transpose the homogeneous coefficients with the Koszul signs
on the symmetric coalgebra with unshuffle coproduct, taking
the product of input complexes over weights. This gives a
degree-one coderivation and its module coderivation. Their
squares vanish by the two identities $d^2=0$. In unshifted
coordinates the symmetric Taylor derivatives $\ell_j$ have
degree $3-2j$, and $\ell^*_{j+1}$ with one module input has
degree $1-2j$. The equations for $|b|=2$ and a pointed input
$x$ are
\begin{equation}\label{eq:MC}
 \sum_{j\ge1}\frac{\ell_j(b,\ldots,b)}{j!}=0,\qquad
 d^b x=\sum_{j\ge0}\frac{\ell^*_{j+1}(b,\ldots,b;x)}{j!}.
\end{equation}
In these coordinates the cocycle of degree zero in the
shifted complex has degree two before shifting. The first
equation says that evaluation at $b$ is a map of cochain
algebras. The second is the dual differential after base
change along that map, so $(d^b)^2=0$. Each algebra input
has positive weight. Thus only finitely many terms occur
in any one output weight. Applying the same equations with
$\Omega_\bullet$ at every finite weight and taking the limit
recovers the Maurer--Cartan \emph{space}, with its comparison
paths. The transition maps of mapping spaces are fibrations
by the successive cofibrant extensions above.
\end{proof}

\section{The principal family}\label{sec:principal}
We now construct a boundary system and, for each class on $M$,
a cocycle of the corresponding pointed complex. The common
geometric input is the locus where the pole bound is attained
at every marked point. On this locus we can evaluate the
extended arcs in families. We first explain which information
must be retained when we take its closure.

\subsection{Closure with evaluations}
For the family $f_{s,r}(w)=r/(w-s)$ of the Introduction, the
evaluation at zero is $[-s:r]$ on the locus $r\ne0$. In the
parameter plane times $\PP^1$, with $[U:V]$ the evaluation,
the closure is
\[
                       rU+sV=0 .
\]
This is the blowup of the origin. Along $r=-bs$, for
$b\ne0$, the specialization records $[1:b]$ although the
limiting loop is zero and its extended arc has center $[1:0]$.
The curve label at this point is $[\PP^1]$ for every $b$.
Thus recording the label alone would lose the parameter $b$.

\begin{definition}[The principal graph]\label{def:principal-graph}
For the empty configuration put $\Gamma_{\varnothing;\varnothing}=\pt$.
Otherwise, for sets $I,J$ of pole marks and evaluation marks let
$U_{I;J}\subset\sZ^{\rm num}_{I;J}$ be the open locus of
pole loss zero. By \eqref{eq:sheet} and
Lemma~\ref{lem:separate-marks}, the entries of $F$ in
\eqref{eq:F} have no common zero there. Hence $[F]$ defines
a map $f$ from the completed source to $M$. Write $\gamma$
for a point of the family, including its positions and labels.
The \emph{principal graph} is
\[
 \Gamma_{I;J}
   =\overline{\{(\gamma,(f(a_j))_{j\in J}):\gamma\in U_{I;J}\}}
       \ \subset\ \sZ^{\rm num}_{I;J}\times M^J .
\]
Denote the restriction
of the graph to $U_{I;J}$ by $\Gamma^0_{I;J}$.
The map $\ev_j:\Gamma_{I;J}\to M$ is projection to the $j$-th
recorded value. For $J=\varnothing$ the construction just
takes the closure of $U_{I;\varnothing}$.

The closure is taken on underlying point sets, in the topology
of $\widehat Y\times M^J$ for finite factors retaining the
center tests. This is independent of smooth refinement, since
inverse image under an open map commutes with closure. We use
normalized chains on the graph with the index pulled back
from the collision family.
\end{definition}

\begin{lemma}[Principal class]\label{lem:principal}
On each finite factor with fixed index $\delta$, the nonempty
graph $\Gamma_{I;J}$ has real dimension $2(\delta+|J|)$. A dense
open consists of transverse contacts at distinct points of the
source, with the evaluation marks separate from these points
and from one another. A transverse contact with $D_i$ uses
$k_i$ coincident pole marks. On the original
family $\sZ_{I;J}$, before reduction or adjoining curve labels,
the infinitesimal deformations at a point of pole loss zero
have the local form
\eqref{eq:principal-local} in \'etale coordinates.

Giving each transverse contact with $D_i$ multiplicity $k_i!$
and multiplying the multiplicities over the distinct contact
points defines a class
\[
          [\Gamma_{I;J}]\in H^{-2|J|}\sB(\Gamma_{I;J}).
\]
The classes factor on separation loci and are compatible,
with all higher homotopies, with relabelling, smooth refinements
and affine changes of source coordinate, also in families.
One evaluation position may be fixed. In that case replace
$|J|$ throughout by the number of free evaluation marks.
\end{lemma}
\begin{proof}
\emph{Dimension.}
Let $l$ be the number of distinct positions $x$ of pole marks
on a stratum of the open graph. At these points $|v_x|\ge1$
since $m_x=k\cdot v_x>0$. By \eqref{eq:index} the complex
dimension of the stratum is at most
\[
      d_{\mathbf v}+l+|J|
        =\delta-\sum_x |v_x|+l+|J|\le\delta+|J|.
\]
Equality requires $|v_x|=1$ at every such point and freedom
of all evaluation positions. The contacts are therefore simple
and each is with just one boundary component.

\emph{Local equations and density.}
Consider a single marked point translated to $w=0$, in
\'etale coordinates $x_1,\ldots,x_n$ on $M$ at the center
of the extended arc. Reindex so that $x_i=0$, $1\le i\le l'$,
are the branches of $D$ there. In this calculation write $h$
for the local pole polynomial after removing the factors
at other points and $v_i$ for the local contact orders. Then
\begin{equation}\label{eq:principal-local}
 x_i(f)=P_i(w)u_i(w),\qquad
 \deg P_i=v_i,\qquad h=\prod_{i=1}^{l'}P_i^{k_i}
               \quad(1\le i\le l'),
\end{equation}
with $P_i$ monic, $u_i$ units and the other coordinates free.
Indeed, in a deformation over a local Artin ring, prepare
$x_i(f)$ one square-zero layer at a time, with each layer
annihilated by the maximal ideal. After lifting the factor and
unit from the previous layer, divide the error by the lifted
unit. Write the result uniquely as $r+w^{v_i}q$ with
$\deg r<v_i$. Add $r$ to the factor and multiply the unit
by $1+q$. This proves existence and uniqueness. Since the
first homogeneous coordinate cuts out $A=\sum_i k_iD_i$,
uniqueness applied to its pullback gives the equality for $h$.
Conversely the coordinates lift by formal \'etaleness, and
the homogeneous tuple is normalized by prescribing its first
entry to be $h$.

This is an equality of monic polynomials. Its scheme structure
matters for ordered pole marks. For instance, over
$\C[\epsilon]/(\epsilon^2)$ the positions $\epsilon,-\epsilon$
satisfy $(w-\epsilon)(w+\epsilon)=w^2$ although they do not
agree as sections. Passing to the reduced diagonal would
remove this deformation.

To see density, deform each closed point over $\C\llbracket s\rrbracket$.
In $\C\llbracket s,w\rrbracket$ replace each $w^{v_i}$ by a product of $v_i$
factors $w-bs$ with distinct slopes across all branches,
and move the evaluation marks with other slopes. Assign
$k_i$ of the ordered pole marks to each factor of $P_i$.
Formal \'etaleness lifts these coordinates. We may make
these deformations independently at the distinct marked
points by separation. This gives a specialization from the
stated open. Fixing one evaluation position removes a free
complex line by translation.

\emph{Extension of the class.}
Fix the index $\delta$. The open graph on this component
is a constructible union of contact strata. After forgetting
curve labels, take its reduced algebraic closure on the
finite factor with the recorded evaluations. The complement
of the dense open there has smaller complex dimension. By
the finite stratification in Lemma~\ref{lem:finite}, the
corresponding complement in the curve-labelled closure has
real codimension at least two. Thus the top-dimensional
class with the stated multiplicities extends uniquely by
\eqref{eq:loc}. For an empty graph use zero.

On a separation locus the graph before closure is a product
of the block graphs restricted to that open, by Chinese
remainders. Restriction to an open commutes with closure,
as does a finite product of the underlying sets. Hence the
same assertion holds for the closed graphs. The multiplicities
multiply and all permutations of marks, smooth refinements and
affine changes of coordinate preserve the complex orientations
on the dense open.

\emph{Coherent comparisons.}
We give the reason that these equalities of classes suffice
for the cochain prescriptions of Section~\ref{sec:tower}.
Let $B$ parametrize coordinate changes or strings of them,
and let $p:P\to B$ be the corresponding family of graphs
with $j$ free evaluation marks. In a coordinate frame the
family is a product, translating any prescribed mark to zero
first. On compact supports its fundamental class is a trace
\[
 E_B=Rp_!\C_P[2\delta]\longrightarrow\C_B[-2j].
\]
On separated products take the exterior traces and precompose
with extension by zero from the separation locus. With $j$
now the sum of the numbers of free marks, base change on fibers
and the dimension bound give $E_B\in D^{\le 2j}(B)$. Thus
a trace is determined by the sheaf map
$\mathcal H^{2j}E_B\to\C_B$, and for $i>0$
\[
                  \operatorname{Hom}(E_B,\C_B[-2j-i])=0 .
\]
The local traces agree on stalks by the orientation calculation,
hence glue. The component of each specified trace in the
mapping space is contractible. Applied on all overlaps and
strings of coordinate changes, this extends the comparisons
over all flags, with contractible choices. For real parameter
spaces pull back these traces by base change for $Rp_!$ before
pairing with the parameter chains. With several prescribed
marks we use this argument only on separated products with
at most one prescribed mark per factor. It gives no dimension
bound for an arbitrary fiber of the graph with positive pole loss over
coincident positions.
\end{proof}

\begin{remark}[Ordering the pole marks]\label{rem:principal-transfer}
The multiplicity in Lemma~\ref{lem:principal} comes from
ordering the pole marks. For the finite quotient $\rho$
taking $(w_i)_{i\in I}$ to the monic polynomial $h$, the
trace $\rho_!\C\to\C$ is
\[
       \varphi\longmapsto
       \sum_{\mathbf w\in\rho^{-1}(h)}
                     \Big(\prod_x m_x!\Big)\varphi(\mathbf w).
\]
Indeed this is the sum over all permutations of any one
ordering. The result descends to the quotient since every
fiber is an orbit. Finite proper base change pulls this
trace back to every family of polynomials. Its dual transfers
the unordered fundamental class to the class of
Lemma~\ref{lem:principal}, as one checks on the dense open.
For a transverse contact with $D_i$ the stabilizer has
order $k_i!$, explaining the multiplicity even on the
reduced graph.
\end{remark}

We shall need one further comparison on the open graph.
When an evaluation mark moves onto another, the source
completion at their common position is unchanged. On the
open graph the two recorded evaluations must then agree.
The restriction to this open is essential, as the example
of $\PP^1$ illustrates.

\begin{lemma}[A free evaluation mark]\label{lem:free-mark}
Fix an evaluation mark $*$ at $0$ on $\Gamma^0_{I;J}$. Add
an evaluation mark with variable position $y$, and consider
the new graph also on the locus of pole loss zero. Capping
its principal class with the Thom class supported on $y=0$
gives the old class with the repeated evaluation
$\ev_y=\ev_*$. Specialization along a ray oriented toward
zero gives the same result. Both comparisons respect
separation, and the Thom comparison holds also for
simultaneous rotation.
\end{lemma}
\begin{proof}
Fixing $*$ removes the translation line. The new mark makes
no contribution to $h$ in \eqref{eq:principal-local}. For a
fixed assignment of the pole marks to the contact branches,
compute the jets of the units and free coordinates modulo a
monic polynomial $g$ including the old marked points with
sufficient multiplicities. Enlarging the modulus by $(w-y)^b$
gives the exact sequence over the position ring $R$
\[
 0\to R[w]/(w-y)^b\xrightarrow{\ \cdot g\ }
 R[w]/\big(g(w)(w-y)^b\big)\to R[w]/g\to0 .
\]
It splits as $R$-modules by monic remainders, also at $y=0$.
Thus $y$ is a free direction near the collision, the unit
conditions being open, and the extra jet directions cancel
by smooth purity. It suffices to compute the multiplicity on the
dense open of the output where the evaluation mark is disjoint
from all contacts. Both the supported cap and the inward
endpoint have multiplicity one. For the latter write $y=r e^{i\theta}$
away from zero. With the complex orientation
$\dd r\wedge\dd\theta$, capping by $\dd\theta/(2\pi)$
with the cap factor first gives the inward radial class.
Its boundary at zero is $+[0]$. At $y=0$ the repeated mark changes
neither the completion nor the center. The central graph is
the old graph with the repeated evaluation, so the dimension
bound of Lemma~\ref{lem:principal} again gives coherent
comparisons. Over a rotating line the local calculation
glues by the relative trace since the changes of frame
preserve the complex orientation.
\end{proof}

\subsection{Insertions at evaluation marks}
A class $\lambda\ne0$ prescribes $d(\lambda)$ units of pole
loss. To insert the coefficient $t_\lambda$ we reserve that
many of the output pole marks, evaluate at one additional
moving point, and place all the reserved marks there with
label $\lambda$. This is the moving-point version of
\eqref{eq:dummy}. We first retain the evaluation in the
principal graph, then cap with $t_\lambda$, and only then
forget the evaluation.

\begin{definition}[Insertions and their multiplicities]\label{def:insertions}
Fix $t=\sum_{\lambda\ne0}Q^\lambda t_\lambda\in\mathcal T$
as in \eqref{eq:bulkspace}. To construct the boundary system
take $J_0=\varnothing$. For its pointed cochains take
$J_0=\{*\}$ with $a_*=0$. In this case we restrict all graphs
and families below to this slice. For an output set $I$ of pole
marks consider all ordered lists of pairs $(\lambda_j,S_j)$,
including the empty list, with
\[
\begin{gathered}
 \lambda_j\in E\setminus\{0\},\quad S_j\subset I,\quad
 |S_j|=d_j=d(\lambda_j),\qquad 1\le j\le s,\\
 S_j\cap S_{j'}=\varnothing\quad(j\ne j').
\end{gathered}
\]
Use new evaluation marks $1,\ldots,s$, disjoint from the
original labels, and put
\[
 I'=I\setminus\bigcup_{j=1}^s S_j,\qquad
 J=J_0\sqcup\{1,\ldots,s\}.
\]
Write $y_j=a_j$ for their positions. Define
$\iota:\Gamma_{I';J}\to\sZ^{\rm num}_{I;J_0}$ by the following
rule, keeping all other positions fixed and forgetting the
recorded values in $M^J$,
\[
 \begin{gathered}
 w_i=y_j\quad(i\in S_j),\\
 F\longmapsto \prod_j(w-y_j)^{d_j}F,\qquad
 \beta_x\longmapsto\beta_x+\sum_{j:y_j=x}\lambda_j .
 \end{gathered}
\]
Here $F$ is the homogeneous tuple \eqref{eq:F}. Several of
the $y_j$ may coincide. For $J_0=\varnothing$ put $v=1$.
In the pointed case put $v=\ev_*^*\alpha$ for $\alpha\in H$.
Define $b(t)_I$ and $F_t(\alpha)_I$, respectively, by
\begin{equation}\label{eq:insweight}
  \sum_{s,\lambda_\bullet,S_\bullet}
     \frac{\prod_j d_j!}{s!}\,
     \iota_*\left[
       \left(v\smile\prod_j\ev_j^*t_{\lambda_j}\right)
                        \cap[\Gamma_{I';J}]\right].
\end{equation}
Use a fixed linear choice of cocycle representatives of the
classes in $H$.
\end{definition}

For the empty list the summand is simply the proper image of
the principal class, capped in the pointed case with the
pullback of $\alpha$ at zero. At weight zero this is the only
summand. Thus $b(t)_\varnothing=1$, and $F_t(\alpha)$ in
weight zero is the restriction of $\alpha$ to $X$ under
Proposition~\ref{prop:site-actions}.

\begin{proposition}[The boundary system with insertions]\label{prop:systems}
Formula \eqref{eq:insweight} defines a system $b(t)$ of
Definition~\ref{def:mc} and a degree-zero map of complexes
$F_t:H\to\sR_{b(t)}$, with $H$ given the zero differential.
Changing representatives gives a gauge path carrying the
pointed map to the new one. The formulas have compatible
completed circle-equivariant lifts.
\end{proposition}
\begin{proof}
\emph{Finiteness, properness and degree.}
Since each $d_j>0$ and $\sum_jd_j\le |I|$, the sum is finite
by Lemma~\ref{lem:bounded-degree}. Each $S_j$ is nonempty, so
one recovers $y_j$ from the output positions. Before projection
from $M^J$ the map is a closed embedding. Impose equality of
the positions of the marks of each $S_j$, and divisibility of
the output tuple by $\prod_j(w-y_j)^{d_j}$. Monic division
recovers the input with the same omitted coefficients, as in
Proposition~\ref{prop:finite-charts}. The curve labels are
translated by the closed maps of
Proposition~\ref{prop:site-actions}. The added common factors
cancel before the exceptional class in \eqref{eq:transport}
is computed. Finally the graph is closed, and projection from
$M^J$ is proper. This proves properness of $\iota$.

The three degree changes for the $j$-th insertion are
\[
 \underbrace{(2-2c(\lambda_j))}_{\text{evaluation class}}
 -\underbrace{2}_{\text{moving point}}
 \ +\underbrace{2c(\lambda_j)}_{\text{label translation}}=0
\]
by Lemma~\ref{lem:principal} and \eqref{eq:index}. The fixed
mark contributes just $|\alpha|$.

\emph{Compatibility with separation.}
First keep all evaluation records. At each output of the
diagram of Lemma~\ref{lem:prescriptions} take the direct sum
over \emph{unordered} collections of pairs $(\lambda_j,S_j)$
of the complexes $\sB(\Gamma_{I';J})[-2s]$, restricted to the
inverse image of the given open. In the pointed case fix $*$
and tensor with $H$. The shift puts the principal class in
degree zero. If $S_j$ meets two separated blocks, the inverse
image is empty. Otherwise each $S_j$ belongs to a unique block
and its evaluation mark follows it. Thus the collections
are exactly the independent choices on the blocks. The graph
over the separation locus is the corresponding product by
Lemma~\ref{lem:principal}.

Along a flag this rule assigns each pair to its final block
regardless of intermediate groupings. Hence the graph
complexes with their separated products form a diagram, and
their principal classes supply compatible forms on its flags
by the trace argument of Lemma~\ref{lem:principal}. For a
pointed factor tensor these maps with $\id_H$.

On each summand cap by the exterior product of the evaluation
cochains, using $\alpha$ in the pointed factor, and take the
proper trace by $\iota$ multiplied by $\prod_j d_j!$. These
maps give a coherent morphism to the diagram of loop complexes.
Indeed restriction pulls back both the proper map and the
evaluation cochains. On a separation locus the map is the
product of the maps on its blocks. For iterated restrictions
and products the comparisons are the composites of the same
base-change and projection-formula maps. Permutations of the
moving marks act by the symmetric exterior product since the
insertion degrees are even. Lemma~\ref{lem:prescriptions}
now transports the compatible forms. Counting each unordered
collection by its $s!$ orderings gives \eqref{eq:insweight}.

\emph{Change of representatives and rotation.}
Choose a linear lift $H\to C^*(M;\C)$ to cycles. Two such
lifts differ by $\dd\eta$ for a linear $\eta$ of degree
$-1$, by splitting over $\C$. For each input $\xi$ with
first lift $\widetilde\xi$ use
$\widetilde\xi+\dd(u\eta(\xi))$ with $u$ the coordinate of
the interval and $\dd$ the total differential. Use the same
$u$ at all marks. Restriction to blocks preserves this formula,
giving a path of systems with its pointed map by \eqref{eq:ind}.

At finite Borel level $L$ for the rotation action, the source
line is the line associated to the weight-one representation
over $\PP^L$. Lemma~\ref{lem:principal} and the coordinate
formula for $\iota$ glue the preceding diagrams under changes
of frame. Use $\delta+L$ in \eqref{eq:BM} and exterior
products relative to the base. Restriction to $\PP^{L-1}$
is oriented pullback in the base, since in each frame the
families and proper maps are products with the base and
the caps are pulled back from $M^J$. The graph comparisons
hold on all intersections of frames. Take the homotopy limit
over $L$ and write $z$ for the Euler class of the position line.
\end{proof}

\begin{definition}[Evaluation on the pointed complex]\label{def:evaluation-lift}
The pointed complex for $t$ and its evaluation map are
\[
 \sC_t=\sR_{b(t)},\qquad
 \Phi_t:H\widehat\otimes\Lambda\longrightarrow H^*(\sC_t),
 \quad \alpha Q^\lambda\longmapsto Q^\lambda[F_t(\alpha)].
\]
Use \eqref{eq:dummy} for the action. Denote the equivariant
complex by $\sC_t^z$ and its evaluation map by
$\Phi_t^z:(H\widehat\otimes\Lambda)\llbracket z\rrbracket\to H^*(\sC_t^z)$.
Translation by $\lambda$ adds $d(\lambda)$ both to weight
and to pole loss. The formulas thus extend from finite sums
to the completed total cohomology of
Definition~\ref{def:rootfil}.
\end{definition}

\section{Multiplication by collision}\label{sec:product}
We now use collision in the sense of \cite{LM} to multiply
two pointed cochains. Place the evaluation marks at $0$ and
$s\ne0$, form the separated product and specialize to $s=0$.
For a pole mark away from both points there are two choices
of the group to which it belongs. The boundary system is
precisely what identifies the results. To prove associativity
we shall use the same construction for three evaluation marks.

\subsection{Several evaluation marks}
\begin{definition}[Several evaluation marks]\label{def:multi-root}
Let $J$ be a nonempty finite set of evaluation marks and
$T\subset\C^J$ a locally closed semialgebraic set of their
positions. In the construction of the pointed complex replace
the fixed mark $*$ by the group $J$, kept in a single block
of every partition. Use $b=b(t)$ on the remaining blocks.
In weight zero take $\sB(\sZ^{\rm num}_{\varnothing;J}|_T)$.
Put $\Sigma_{\varnothing;J}(T)=T$.
For $|I|=m>0$ use \eqref{eq:ind} with $V_{m,*}$ the normalized
complex of $\sZ^{\rm num}_{I;J}$ over $\C^I\times T$ with
$\mathfrak S_I$-invariants, and $W_{m,*}$ its counterpart
on the complement of the closed subset
\[
 \Sigma_{I;J}(T)=
 \{(w,a)\in\C^I\times T:\ w_i\in\{a_j:j\in J\}
                                    \text{ for all }i\in I\}.
\]
Indeed, to separate off a block disjoint from $J$, at least
one pole mark must be away from all evaluation marks.
Conversely, at such a point of the line one can separate
off all pole marks there.

Denote the resulting truncations by $\sR_{J,\le m}(T)$
and put $\sR_J(T)=\holim_m\sR_{J,\le m}(T)$. There is no
normalizing shift for $T$. In particular
$\sR_J(\{\mathbf 0\})=\sC_t$, since repeating an evaluation
mark at zero leaves the completion and the pole bound unchanged.
\end{definition}

\begin{lemma}[Localization and separation]\label{lem:pack}
For relatively closed semialgebraic $T_0\subset T$ there is a triangle
\begin{equation}\label{eq:packtriangle}
 \sR_J(T_0)\longrightarrow \sR_J(T)\longrightarrow
 \sR_J(T\setminus T_0)\xrightarrow{\partial}\sR_J(T_0)[1].
\end{equation}
For a finite family $(J_a,T_a)_{a\in P}$ with disjoint
evaluation labels, let $U\subset\prod_a T_a$
be the open where evaluation marks of different groups
have distinct positions. There is a symmetric associative
exterior product
\[
              \bigotimes_a\sR_{J_a}(T_a)
                       \longrightarrow \sR_{\sqcup_aJ_a}(U)
\]
compatible with localization in the parameters, including
on open restrictions of the product.
\end{lemma}
\begin{proof}
\emph{Localization.}
Use the flag model of Lemma~\ref{lem:prescriptions}, allowing
sets of evaluation marks with positions in $T$. On each
separation locus the output parameter set is relatively open
in the product of the corresponding input parameter sets.
Apply \eqref{eq:loc} over $T_0\subset T$ to the whole family
and to all intersections of separation loci. These triangles
commute with the prescriptions since the factors without
evaluation marks are independent of $T$ and the separated
product is dual to extension by zero. Finite pullbacks of
complexes and the limit over $m$ preserve the triangles.

\emph{A cover respecting the groups of evaluation marks.}
Write $J=\bigsqcup_{a\in P}J_a$ and $\mathcal A=(J_a)_{a\in P}$.
For an assignment $\sigma:I\to P$, let $U_\sigma$ be the open
in $\C^I\times U$ where the groups $J_a\sqcup\sigma^{-1}(a)$
have pairwise disjoint positions. These opens cover. At any
point of the source carrying an evaluation mark, assign all
pole marks there to its group. At any remaining point assign
all pole marks there to one arbitrary group.

On $U_\sigma$ the product is prescribed by the exterior product
of the pointed inputs with these assigned pole marks. There is
a compatibility to check. A block $B$ disjoint from all evaluation
marks may stay together under one assignment and split into
$B_1,B_2$ under another. One then has to compare $b_B$ with
$b_{B_1}\boxtimes b_{B_2}$, using the homotopy of the boundary
system. For associativity we need this comparison on every flag
of refinements.

\emph{A model for the restriction map.}
Order partitions by refinement, coarser first. Let
$P_{\mathcal A}(I)$ be the poset of partitions of $I\sqcup J$
in which each $J_a$ lies in one block and distinct $J_a$ lie
in distinct blocks. Call a block disjoint from $J$ a
\emph{detached block}. Let $P_{\mathcal A}^\circ(I)$ be the
subposet with at least one detached block. For a partition
$\pi$ take the complex $V(\pi)$ on its separation locus over
$U$, before invariants. The two posets index covers of
\[
 \C^I\times U,\qquad
  (\C^I\times U)\setminus\Sigma_{I;J}(U),
\]
respectively. Indeed, the first includes all the assignment
opens. For the second one can detach all pole marks at any point
away from the evaluation marks. Both covers are closed under
intersection, which corresponds to common refinement. By the
descent argument of Lemma~\ref{lem:prescriptions} the map
\[
 \operatorname{Tot}_{P_{\mathcal A}(I)}V\longrightarrow
 \operatorname{Tot}_{P_{\mathcal A}^\circ(I)}V
\]
models the restriction in Definition~\ref{def:multi-root}.
It is degreewise surjective, also after taking invariants.

Use this map in the recursion on weight. On a flag beginning
with detached blocks, take $b$ on those blocks and the already
constructed, lower-weight pointed cochain on their complement.
In each case restrict the flag to the relevant set of labels,
allowing repetitions. The product of these forms is the prescribed
value on the flag. The face rules are those of
Lemma~\ref{lem:prescriptions}. In particular dropping the first
vertex uses the lower-weight prescription whenever a further
block detaches.

For comparison with the original model, merge all blocks
meeting $J$ and leave the detached blocks unchanged. This is
an order-preserving map to the partitions of
Definition~\ref{def:multi-root}. The separation locus for $\pi$
is contained in that for the merged partition. Pulling back
flags and restricting to these smaller opens therefore gives
a map from the original model to this one. It is an equivalence
on both totalizations by descent, since on the covered spaces
it induces the identity. It respects the prescription on the
second totalization since the initial detached blocks are
unchanged. Starting in weight zero, induction on weight in the
pullback \eqref{eq:ind} proves equivalence of the pointed
towers.

\emph{Product and regrouping.}
For a flag $\pi_0<\cdots<\pi_q$ in $P_{\mathcal A}(I)$,
restrict the flag to each block of $\pi_0$. On a block containing
$J_a$ use the form of the $a$-th pointed input on this restricted
flag. On a detached block use the form of $b$. Take their
exterior product on the final separation locus, multiplying the
parameter forms on the same simplex. On dropping the first
vertex a block containing $J_a$ breaks up into the block still
containing $J_a$ and newly detached blocks. Its face identity
is precisely the pointed prescription. For a detached block it
is the boundary system identity. All other faces act on the
restricted flags separately. Thus the forms agree with the
prescription on $P_{\mathcal A}^\circ(I)$ and define the required
product. For a flag of length zero with no detached blocks this
is the original formula on $U_\sigma$.

For an intermediate grouping of the inputs use the same
comparison of models, merging only the blocks whose evaluation
marks belong to one intermediate group. These mergers compose
and commute with restricting the flag to the union of the
initial blocks of that group. In the finest model each initial
detached block therefore occurs once, with its form of $b$,
and each initial evaluation block occurs once with its original
input form. The iterated and direct products agree there.
This proves associativity through the comparison equivalences.
Permuting the inputs gives the graded permutation sign.

Finally, on each open of these two covers the maps commute
with closed trace and open restriction by the exterior product
of \eqref{eq:loc}. This remains true on restrictions of flags
and on the comparison maps. Descent and passage to the inverse
limit give compatibility with \eqref{eq:packtriangle}.
\end{proof}

\subsection{The product and its identities}
\begin{definition}[The product by specialization]\label{def:radial}
Let $J=\{1,2\}$, $T=\{(0,s):s\in[0,\infty)\}$,
$T_0=\{(0,0)\}$ and identify $T\setminus T_0$ with the
ray $R=(0,\infty)$ oriented toward zero. Its fundamental
class $[R]$ has degree $-1$ and boundary $+[0]$.
For $x,y\in\sC_t$ place the first input at zero and translate
the second input to $s$. Denote their exterior product with
the parameter class, in the order $[R],x,y$, by
$[R]\boxtimes x\boxtimes y\in\sR_J(T\setminus T_0)$.
Define the product by specialization
\begin{equation}\label{eq:radial}
 \mu:\sC_t\otimes\sC_t\longrightarrow\sC_t,\qquad
 \mu(x,y)=\partial\big([R]\boxtimes x\boxtimes y\big).
\end{equation}
Explicitly, the map to $\sR_J(T\setminus T_0)$ has degree
$-1$. Follow it by the degree-one connecting map in
\eqref{eq:packtriangle} and identify $\sR_J(T_0)$ with
$\sC_t$. The resulting product has degree zero.

Here the translation is the family of source changes
$w\mapsto w+s$ in Lemma~\ref{lem:chains}, pulled back over
$R$. The relative comparisons of Lemma~\ref{lem:principal}
and Proposition~\ref{prop:systems} identify the translated
boundary system with $b(t)$, so Lemma~\ref{lem:pack} applies.
For classes constructed by evaluation, the endpoint is taken
in the family of loops after the trace forgetting the recorded
evaluations. This matters at
positive pole loss, where a recorded value may differ from
the center of the limiting extended arc.
\end{definition}

\begin{lemma}[The product on cohomology]\label{lem:assoc}
The multiplication induced by \eqref{eq:radial} on $H^*(\sC_t)$
is associative, graded-commutative and $\Lambda$-bilinear.
In weight zero it is the cup product on $H^*(X;\C)$.
\end{lemma}
\begin{proof}
\emph{Associativity.}
For a closed filtration $V_0\subset V_1\subset V_2$ the two
successive boundaries from $V_2\setminus V_1$ through
$V_1\setminus V_0$ to $V_0$ compose to zero. Indeed the first
factors through restriction from $V_1$ by
\eqref{eq:packtriangle}. Apply this to the vertex, the two
axes and the quadrant $s,u\ge0$ with evaluation positions
$(-s,0,u)$. On the interior use the exterior product of three
classes $x,y,z'$, with the two inward parameter classes
placed first in the order $s,u$.

Near the open face $s=0$ take $s<u/2$ and separate the last
mark from the first two. By Lemma~\ref{lem:pack} the boundary
there is the collision of the first pair times the last input.
Translating $(-s,0)$ to $(0,s)$ gives the identity at $s=0$.
Near $u=0$ instead separate the first mark from the last
two. Taking the $u$-boundary first gives a minus sign since
the $s$-parameter is odd. Signs from moving a parameter past
an input and its boundary back cancel. All these translations
extend over the corresponding face, by pullback of the
coordinate isomorphism and the relative traces of
Lemma~\ref{lem:principal}. Taking the second boundary gives
\[
             \mu(\mu(x,y),z')-\mu(x,\mu(y,z'))=0 .
\]

\emph{Graded commutativity.}
For evaluation positions $(0,s)$ filter the closed upper
half-plane of $s$ by the origin and the real axis. The two
rays have opposite boundary signs relative to their inward
orientations. The same vanishing of consecutive boundaries
therefore identifies the two specializations. For $s<0$,
translation by $-s$ gives the positive ray with inputs
reversed. The symmetry of Lemma~\ref{lem:pack} contributes
$(-1)^{|x||y|}$.

\emph{Bilinearity.}
For $Q^\lambda$ acting on either input, the pole marks in
each subset $S$ of \eqref{eq:dummy} are placed at the
corresponding evaluation mark. Every assignment with
nonempty inverse image must put $S$ in that group. Removing
$S$ identifies the remaining assignments with those for
the original product. The proper maps inserting $S$ extend
to the endpoint, where they are exactly the maps inserting
$S$ at zero in the output. Trace commutes with the endpoint
boundary and the factorial is unchanged. Thus
\[
       \mu(Q^\lambda x,y)=Q^\lambda\mu(x,y)=\mu(x,Q^\lambda y).
\]
The formula for series follows weight by weight.

\emph{Weight zero.}
In this weight there are no poles. On the family of arcs for
two evaluation marks, both evaluations extend across collision
and together restrict to the common evaluation followed by
the diagonal $X\to X\times X$. Cap the family class with
the pullbacks of the two cohomology classes on $X$ and take
the inward boundary. Lemma~\ref{lem:free-mark} identifies
the result with pullback along the diagonal, namely cup
product under $B_0^{\rm num}\simeq C^*(X;\C)$.
\end{proof}

\subsection{Filtrations and supports}\label{ss:filtered}
We keep track of two integers. Weight counts the pole marks
and remains unchanged during specialization. Pole loss counts
the unused part of their bound and may increase as the marks
come together.

\begin{definition}[Filtrations and completed cohomology]\label{def:rootfil}
For $e\ge0$ let $G^e\sC_t$ be the pointed complex constructed
by imposing total pole loss at least $e$ on both the whole
family and the open in \eqref{eq:ind}. On a separation locus
with distinguished block $B_0$, first take the product of
the supported pointed input with the boundary factors.
Write $\ell(B)$ for the pole loss on the factor for $B$.
Then use the closed trace for the inclusion
\[
 \{\ell(B_0)\ge e\}
   \lhook\joinrel\longrightarrow
 \Big\{\sum_B\ell(B)\ge e\Big\}.
\]
The same construction applies to $\sR_J(T)$ with the block
containing $J$ distinguished. These are decreasing filtrations
by Lemma~\ref{lem:finite} and additivity on separated groups.
For the weight filtration write $\wt^p$ for the fiber of
projection to weights $\le p-1$, with negative truncations
zero. By a quotient of a filtration we mean the cofiber of
the corresponding map.

Write $\sC_t^{(L)}$ for the pointed complex over $\PP^L$.
A single $H^j$ always denotes ordinary homogeneous cohomology.
For the \emph{completed total} cohomology in the theorems we use
\[
 \begin{aligned}
 H^*(\sC_t)&=\varprojlim_e\bigoplus_j H^j(\sC_t/G^e),\\
 H^*(\sC_t^z)&=\varprojlim_{e,L}\bigoplus_j
                         H^j(\sC_t^{(L)}/G^e).
 \end{aligned}
\]
In particular both truncations precede the direct sum in
the equivariant case. We verify the homogeneous identifications
in Section~\ref{sec:classical}.
\end{definition}

\begin{proposition}[Compatibility of multiplication with supports]\label{prop:filtered-radial}
In $G^e\sR_J(T)$ the fiber from weight $m$ to weight $m-1$
is the normalized complex on the inverse image of
$\Sigma_{I;J}(T)$ with pole loss at least $e$, taken with
$\mathfrak S_I$-invariants. It vanishes for $m<e$.
The operations satisfy
\[
 \mu(G^e,G^f)\subset G^{e+f},\qquad
 \mu(\wt^p,\wt^q)\subset\wt^{p+q},\qquad
 Q^\lambda G^e\subset G^{e+d(\lambda)},
\]
where inclusions denote factorizations of maps. On weight
quotients the product is specialization from two points to
one in the divided convention.
\end{proposition}
\begin{proof}
Take the fiber of restriction in \eqref{eq:ind} and apply
\eqref{eq:loc} on the closed support. The bound on pole
loss follows from \eqref{eq:sheet}. On separated groups
the losses add. They cannot decrease on specialization by
\eqref{eq:transport}, so the exterior product and endpoint
boundary apply with the indicated supports. Enlarging these
supports commutes with the construction since the composites
are traces for the same inclusions. By exactness of finite
limits of complexes we can compute the cofibers of two
towers termwise before the pullbacks. Thus the product
descends to each quotient by $G^e$ by taking cofibers in
both variables, and hence to completed total cohomology.
Formula \eqref{eq:dummy} adds exactly $d(\lambda)$ to pole loss.

For the weight filtration, truncate the output at $N$.
The assignment maps of Lemma~\ref{lem:pack} then factor through the finite limit of tensor products of the
two input truncations at $(i,j)$ with $i+j\le N$. Each
assignment uses such a pair, and passing to intersections
can only decrease the required weights by separating off
blocks. On $\wt^p,\wt^q$ use the corresponding fibers
of the truncations. Each tensor product vanishes if
$N<p+q$. At $N=p+q$ only $(p,q)$ contributes.

More explicitly, over $(0,s)$ with $s>0$ the fiber formula
places $p$ pole marks at zero and $q$ at $s$. Take the
exterior product of the two one-point classes with $[R]$
and its endpoint boundary on this support. At the endpoint
the common pole bound is $p+q$ and the label specializes
by \eqref{eq:transport}. This is precisely the specialization
of the two one-point classes. Each of the $\binom{p+q}{p}$
assignments gives this same map on the diagonal. Dividing
the ordered values gives the scalar
\[
                 \binom{p+q}{p}\frac{p!\,q!}{(p+q)!}=1 .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mc}]
Lemma~\ref{lem:CE} identifies the two towers with the
Maurer--Cartan space and the twists of its module.
Proposition~\ref{prop:systems} constructs $b(t)$. Every
nonempty list of insertions has positive pole loss. Thus
at a transverse contact with $D_i$ on the open of pole loss
zero we have the principal class with coefficient $k_i!$
for ordered marks. Removing the free position line and
dividing by $k_i!$ gives coefficient one.

Lemma~\ref{lem:assoc} and Proposition~\ref{prop:filtered-radial}
give the continuous product. The paths constructed in
Proposition~\ref{prop:systems} commute with translation and
with all the assignment maps. Evaluation at either endpoint
is an equivalence on the weight fibers, which are independent
of the prescription, hence on every truncation and on the
limit. The maps of localization triangles over the path
intertwine the products \eqref{eq:radial}.
\end{proof}

\section{The pole loss filtration}\label{sec:classical}
The pointed complex $\sC_t$ is constructed by increasing the
number of pole marks. The filtration $G$ of
Theorem~\ref{thm:fil} measures a different quantity. At weight $m$
the pole bound is distributed between the contacts of the
extended arcs and the pole loss,
\[
        m=\sum_x w_A(v_x)+\sum_x d(\beta_x).
\]
We first remove the second summand, one curve class at a time.
We then compute the complex left at pole loss zero by varying the
center of the arc at the distinguished evaluation mark. The
local calculation will also give the equivariant evaluation
isomorphism in Theorem~\ref{thm:cal}.

\subsection{Reduction to pole loss zero}
Write $(\sC_t)_{\le N}$ for the truncation of the pointed
complex through weight $N$ in \eqref{eq:ind}. We use the same
subscript for the truncations of the towers with supports in
Definition~\ref{def:rootfil}. Thus
\[
 (\gr_G^e\sC_t)_{\le N}
   =\operatorname{cofib}\bigl((G^{e+1}\sC_t)_{\le N}
                           \longrightarrow(G^e\sC_t)_{\le N}\bigr).
\]
By localization and Proposition~\ref{prop:filtered-radial}
we can form this quotient on each term of the diagram by
taking the locus of pole loss exactly $e$.

Let $K_{\le N}$ be the pointed complex through weight $N$ on
the open locus of pole loss zero, with boundary system $b(0)$.
Set $K_{\le N}=0$ for $N<0$ and $K=\holim_N K_{\le N}$.
Every insertion in \eqref{eq:insweight} has positive pole loss.
Consequently $(\gr_G^0\sC_t)_{\le N}\simeq K_{\le N}$ for all $t$.

\begin{lemma}[Translation]\label{lem:translate}
For $e\ge0$, translation by curve classes induces an equivalence
\[
 \bigoplus_{d(\beta)=e} Q^\beta K_{\le N-e}
       \xrightarrow{\ \sim\ }(\gr_G^e\sC_t)_{\le N},
 \qquad |Q^\beta|=2c(\beta).
\]
These equivalences commute with truncation and, summed
over $e$, identify the graded product with multiplication
on $K$ and addition of labels.
\end{lemma}
\begin{proof}
For $d(\beta)=e$, multiplication by $Q^\beta$ carries $G^0$
into $G^e$ and $G^1$ into $G^{e+1}$ by
Proposition~\ref{prop:filtered-radial}. It adds $e$ pole marks,
so the resulting map on quotients has the asserted source.

Compare the fibers of truncation from weight $N$ to weight
$N-1$. On the right all $N$ pole marks lie at $0$. The arc
there has label $\beta$ and contact vector $v$ satisfying
\[
                 d(\beta)=e,\qquad w_A(v)=N-e .
\]
A specialization preserving the pole loss has $d(\alpha)=0$
in \eqref{eq:transport}, hence $\alpha=0$ by ampleness.
Thus $\beta$ is locally constant, and so is $v$ by
Lemma~\ref{lem:wedge}. On the locus indexed by $(\beta,v)$,
divide the cleared tuple $F$ of \eqref{eq:F} by $w^e$ and
erase $\beta$. This identifies the locus with the contact
locus $\sP_v$ at weight $N-e$ and pole loss zero
(Proposition~\ref{prop:site-actions}). The index drops by
$c(\beta)$. In the divided convention of \eqref{eq:dummy}
the scalar of the forward map is
$\binom{N}{e}e!(N-e)!/N!=1$ for $N\ge e$.
For $N<e$ both fibers vanish. Induction on $N$ proves the
equivalence.

For the product take two classes represented by translates
$Q^\beta x,Q^\gamma y$. Bilinearity with supports gives
$Q^{\beta+\gamma}\mu(x,y)$, whose image in grade
$d(\beta)+d(\gamma)$ depends only on $\mu(x,y)$ modulo $G^1$.
\end{proof}

\subsection{The classical complex on $M$}
At pole loss zero the tuple $F$ has no common zero. In particular the
center $\ev_*(f)=f(0)$ is defined even when a pole mark reaches
$0$. Taking sections over a small open set of centers will
allow us to compute the complex across the boundary $D$.

\begin{definition}[The complex of sheaves at pole loss zero]\label{def:classical-sheaf}
On each finite factor $Y$ of the loss-zero family with
distinguished mark $*$ at $0$, use the complex on $M$
\[
                   R(\ev_*)_*\bigl(\omega_Y[-2\delta]\bigr).
\]
Thus sections over $U\subset M$ give the normalized
Borel--Moore complex of the open set $\ev_*^{-1}(U)$.
On a separation locus the center is read off on the block
containing $*$, since the pole polynomial of every other
block is a unit at $0$. We may therefore form the pullbacks
\eqref{eq:ind} in sheaves on $M$, with the detached blocks
carrying their usual boundary classes. Denote the resulting
complexes by $\mathcal K_{\le N}$ and set
$\mathcal K=\holim_N\mathcal K_{\le N}$. Since $R\Gamma$
preserves limits, $K\simeq R\Gamma(M,\mathcal K)$.

The \emph{contact length} is $\sum_x|v_x|$. On $\mathcal K_{\le N}$
and $\mathcal K$ let $L^p$ denote the filtration by supports
of contact length at least $p$. Use the closed trace from the
support on the distinguished block to the support on all
blocks as in Definition~\ref{def:rootfil}. Indeed $\sum_xv_x$
is locally constant on the loss-zero locus by
\eqref{eq:transport} and Lemma~\ref{lem:wedge}.
\end{definition}

For instance, if $k_1=1$ and $k_2=2$, the contacts $2e_1$ and
$e_2$ both have weight two at pole loss zero, where $e_i$ denotes
the $i$-th coordinate vector. Their lengths are two and one, respectively.

With $I(v)$ and $D_{I(v)}^\circ$ as in
Proposition~\ref{prop:finite-charts}, put
\[
 J_v=\prod_{i\in I(v)}{}_{D_{I(v)}^\circ}
              (N_{D_i/M}|_{D_{I(v)}^\circ}\setminus 0).
\]
Here $D_\varnothing^\circ=X$ and $J_0=X$. A point of $J_v$
specifies a center in $D_{I(v)}^\circ$ and a nonzero vector in
each of the indicated normal lines, all at that center.
Write $h_v:J_v\to M$ for projection followed by inclusion.

\begin{lemma}[Weight and length]\label{lem:length}
The fiber of $\mathcal K_{\le m}\to\mathcal K_{\le m-1}$ is
\begin{equation}\label{eq:weightlayer}
        \bigoplus_{w_A(v)=m} R(h_v)_*\C_{J_v}[-2|v|].
\end{equation}
Moreover,
\[
 \gr_L^p\mathcal K_{\le N}\simeq
     \bigoplus_{\substack{|v|=p\\ w_A(v)\le N}}
           R(h_v)_*\C_{J_v}[-2p].
\]
The same formula without the weight bound holds for
$\gr_L^p\mathcal K$. Each $L^p\mathcal K$ has cohomology
only in degrees $\ge 2p$, and $\mathcal K$ is complete for $L$.
\end{lemma}
\begin{proof}
The fiber is supported where every pole mark is at $0$.
At pole loss zero the contact loci indexed by $v$ are open and
closed there. In a local equation $x_i$ for $D_i$ with
$v_i>0$, write
\[
              x_i(f(w))=w^{v_i}(b_i+O(w)),\qquad b_i\ne0 .
\]
Changing $x_i$ to $g_i x_i$ changes $b_i$ to $g_i(f(0))b_i$.
Thus the leading coefficients define a projection
$\sP_v\to J_v$ from the contact locus of
Proposition~\ref{prop:site-actions}. The remaining jet
coefficients are locally affine parameters over $J_v$. On this smooth contact locus
\eqref{eq:index} gives the normalized dualizing complex
$\C[-2|v|]$. Taking ordinary derived direct image to $M$ gives
\eqref{eq:weightlayer}.

Now pass to $L^p/L^{p+1}$ in \eqref{eq:ind}. Each nonempty
detached block contains a pole mark. At pole loss zero its contact
length is positive, so the prescription from $L^p$ factors
through the support of length at least $p+1$ on the
separation locus. The factorization holds on all intersections
of these loci. It gives a specified nullhomotopy of the
prescription on the quotient. The pullback along the zero
map is the direct sum of the previous quotient and the
fiber of restriction in length $p$. Applying
\eqref{eq:weightlayer} successively gives the asserted sum.

For $|v|=p$ we have $p\le w_A(v)\le(\max_i k_i)p$,
so this sum stabilizes with $N$. Each term has cohomology
in degrees $\ge 2p$. The filtration at finite weight is
finite, and extensions and derived limits preserve this
common lower bound, also on sections over any open of $M$.
Finally $L^p\mathcal K_{\le N}=0$ for $p>N$. Interchanging
the limits in $p$ and $N$ gives $\holim_p L^p\mathcal K=0$.
\end{proof}

\subsection{The first length differential}
Choose a small coordinate polydisk $U$ about a point of $M$
lying on precisely $D_1,\ldots,D_l$ after reindexing.
Take $x_i=0$ as their equations and let $U$ miss the other
components of $D$. For $I(v)\subset\{1,\ldots,l\}$ the space
$h_v^{-1}(U)$ retracts onto $(S^1)^l$. The $i$-th circle
records the argument of the leading coefficient of
$x_i(f(w))$. For $v_i=0$ this coefficient is the nonzero
center coordinate $x_i(f(0))$. Denote the corresponding
degree-one class by $\eta_i$.

Write $y^v$ for the class of $1$ in the summand indexed by $v$
in Lemma~\ref{lem:length}. The first page for the length
filtration on $R\Gamma(U,\mathcal K)$ is the bigraded vector space
\begin{equation}\label{eq:koszul}
 \C[y_1,\ldots,y_l]\otimes\bigwedge(\eta_1,\ldots,\eta_l),
 \qquad \deg(y_i)=(1,2),\quad \deg(\eta_i)=(0,1)
\end{equation}
in contact length and total degree. Already for one component
the essential calculation is that the angular class in contact
order $j$ maps to the constant class in order $j+1$.

\begin{lemma}[Meridian calculation]\label{lem:koszul}
On \eqref{eq:koszul} one has $d_1=\sum_i y_i\iota_i$,
where $\iota_i$ is exterior contraction with
$\iota_i(\eta_j)=\delta_{ij}$.
\end{lemma}
\begin{proof}
Fix a summand $v$ of length $p$ and weight $m=w_A(v)$.
The differential $d_1$ is the connecting map for
\[
 \gr_L^{p+1}\mathcal K\longrightarrow L^p\mathcal K/L^{p+2}\mathcal K
             \longrightarrow\gr_L^p\mathcal K
             \xrightarrow{+1}.
\]
To compute it on $y^v$ times an exterior monomial, use the
splitting in Lemma~\ref{lem:length}. At each further weight
\eqref{eq:ind} pulls back the localization triangle along the
prescription $p_{m'}^*$ at the new weight $m'>m$. We first
form the prescribed class on the separation locus and take its
boundary at the closed locus of coincidence.

Only detached blocks of total length one can contribute.
Thus precisely one block detaches, with contact vector $e_i$,
the $i$-th coordinate vector. Its $k_i$ pole marks lie at
one point $a\ne0$. The other $m$ pole marks lie at $0$ with
$*$. There is a unique separating partition on this support,
so intersections of distinct separation loci contribute no
further term. The output weight is $m+k_i$. Summing over the
detached subsets, and including the transverse multiplicity
$k_i!$ of Lemma~\ref{lem:principal}, gives the scalar
\[
                     \binom{m+k_i}{k_i}
                          \frac{m!\,k_i!}{(m+k_i)!}=1 .
\]

By excision we may work near $a=0$. Both centers specialize
to the same point there, since the two evaluations on the
loss-zero family extend continuously. We can therefore take
both centers in $U$, and a component missing $U$ makes no
contribution. For the chosen distribution of contacts,
\eqref{eq:principal-local} gives
\[
 x_j(f(w))=w^{v_j}(w-a)^{\delta_{ij}}u_j(w)
                             \qquad(1\le j\le l).
\]
The units $u_j$ and the free coordinates give jet parameters
across the collision. Indeed, at any retained order we may
use remainders modulo $w^b(w-a)^b$ for $b$ sufficiently large.
The same monomial basis at $a=0$ describes a jet of order
less than $2b$, and the units stay nonzero near the central
contact locus. On this branch the moving parameter is thus
$a$ with its complex orientation. Repetition of the $k_i$
pole marks introduces no ramification in $a$.

The leading coefficient at $0$ for $a\ne0$ is
$(-a)^{\delta_{ij}}u_j(0)$. At the collision it is $u_j(0)$.
If $\widetilde\eta_j$ denotes the angular class of $u_j(0)$,
we obtain
\[
     \eta_j\longmapsto\widetilde\eta_j+\delta_{ij}\,
                                      \frac{\dd\arg a}{2\pi}.
\]
This holds also when $v_j=0$. Monic division defines
$\widetilde\eta_j$ near the entire central locus over $U$
on this branch. Its restriction there is the outgoing
angular class. The fundamental class of the branch extends
across the origin in the unit coordinates above. Hence a term
involving only the $\widetilde\eta_j$ caps with an extending
class and has zero boundary. Capping the oriented punctured
$a$-plane with $\dd\arg a/(2\pi)$ gives the inward ray, whose
boundary is the origin with multiplicity one. Moving this
one-form to the first position in the exterior monomial gives
the sign of $\iota_i$. As the outgoing contact is $v+e_i$,
the contribution is $y_i\iota_i$.
\end{proof}

\begin{proposition}[Classical evaluation]\label{prop:class-eval}
The principal class with one evaluation mark at $0$ induces
a quasi-isomorphism $\C_M\to\mathcal K$. On global cohomology
the induced map $H\to H^*(K)$ is evaluation by $F_t$ modulo
$G^1$. It carries cup product to collision.
\end{proposition}
\begin{proof}
For each polydisk $U$ as above, Lemma~\ref{lem:length}
implies that the cohomology of sections modulo $L^p$
stabilizes in any prescribed degree and its two neighbors.
The length spectral sequence therefore converges on these
sections. This avoids commuting stalks with an infinite
product. On the first page, with differential as in
Lemma~\ref{lem:koszul}, take in polynomial degree $a$ and exterior degree $b$ with
$a+b>0$, the homotopy
\[
                \frac{1}{a+b}\sum_i\eta_i\partial_{y_i}.
\]
Its anticommutator with $d_1$ is the identity there. Thus
only the constants survive. The principal class with input
$\one$ is compatible with restriction in $U$, and projects
at length zero to $1$ in $R(h_0)_*\C_X$. It gives the
surviving generator on a basis of polydisks, proving the
sheaf assertion. The action of a class on $M$ on this
generator is cap product with its pullback by $\ev_*$.
This is the formula for $F_t$ in \eqref{eq:insweight}
after restriction to pole loss zero.

For $\alpha,\alpha'\in H$, first keep the two evaluation
marks apart. On the cover by assignments of pole marks,
Lemma~\ref{lem:principal} identifies the separated product
with the principal class with two evaluation marks, capped
with the pullbacks of $\alpha,\alpha'$. Keep the two recorded
values while taking the boundary in \eqref{eq:radial}.
Lemma~\ref{lem:free-mark} gives the class with one evaluation mark
and its value recorded twice, compatibly on every overlap.
The projection formula, with the ray first, commutes the caps
and proper trace with the boundary. On the diagonal of $M^2$
the two inputs give $\Delta_M^*(\alpha\boxtimes\alpha')
=\alpha\smile\alpha'$.
\end{proof}

\subsection{Completion and degeneration}
\begin{proof}[Proof of Theorem~\ref{thm:fil}]
We return to the pole loss filtration $G$. Since the pole
loss is bounded by the weight, $(G^e\sC_t)_{\le N}=0$ for
$e>N$. Interchanging the limits in $N$ and $e$, and then
taking the limit of the cofiber sequences, gives
\[
   \holim_e G^e\sC_t=0,\qquad
   \sC_t\simeq\holim_e \sC_t/G^e .
\]
Give $H\widehat\otimes\Lambda$ the zero differential and
filter it by $d(\beta)\ge e$. Consider the map of complexes
\[
 H\widehat\otimes\Lambda\longrightarrow\sC_t,\qquad
 \sum_\beta Q^\beta\alpha_\beta\longmapsto
                     \sum_\beta Q^\beta F_t(\alpha_\beta).
\]
Through weight $N$ it uses only the finitely many labels
with $d(\beta)\le N$. The map is filtered by
Proposition~\ref{prop:filtered-radial}. Taking the limit
in Lemma~\ref{lem:translate} gives
\[
       \gr_G^e\sC_t\simeq\bigoplus_{d(\beta)=e} Q^\beta K,
\]
a finite sum. In these coordinates the map on grade $e$
is the direct sum of the classical evaluation maps,
shifted by the degrees of $Q^\beta$. By
Proposition~\ref{prop:class-eval} it is a quasi-isomorphism,
and on this page the product is cup product with addition
of curve classes.

Successive extensions now give a quasi-isomorphism on each
bounded interval of pole losses. For the zero-differential
complex the quotients by $G^e$ are finite direct sums and the
transition maps are split projections. Hence the cohomology
transition maps for $\sC_t/G^e$ are surjective in each degree.
The $\varprojlim^1$ term in the Milnor sequence vanishes, so
\[
          H^j(\sC_t)=\varprojlim_e H^j(\sC_t/G^e).
\]
Taking the direct sum over $j$ at each finite step and then
the limit gives the asserted map $\Phi_t$ on $\prod_\beta H Q^\beta$.
Comparison with the split filtration on each interval and on
the limit proves strong convergence and degeneration at $E_1$.

It remains to construct a unit. Put $u=\Phi_t(\one)$ and
write $M_u$ for multiplication by $u$ on cohomology. Its
associated graded map is the identity. Thus $1-M_u$ raises
the filtration by one, and
$M_u^{-1}=\sum_{j\ge0}(1-M_u)^j$ converges by completeness.
For $\epsilon=M_u^{-1}u$ associativity gives
$M_uM_\epsilon=M_{u\epsilon}=M_u$. Cancelling $M_u$ and using
graded commutativity gives a two-sided unit $\epsilon$. This
argument does not require $u=\epsilon$ at positive pole loss.
\end{proof}

\subsection{Equivariant evaluation}
\begin{corollary}[Equivariant evaluation]\label{cor:equivariant-frame}
The completed equivariant evaluation map is an isomorphism
\begin{equation}\label{eq:eqframe}
 \Phi_t^z:(H\widehat\otimes\Lambda)\llbracket z\rrbracket
             \xrightarrow{\ \sim\ }H^*(\sC_t^z)
\end{equation}
of filtered graded $\Lambda\llbracket z\rrbracket$-modules and reduces to
$\Phi_t$ at $z=0$.
\end{corollary}
\begin{proof}
First work over a finite Borel base $\PP^L$ as in
Proposition~\ref{prop:systems}. At pole loss zero, relative
evaluation from the constant complex with fiber $H$ is an
equivalence. On a trivializing ball this follows from
Proposition~\ref{prop:class-eval}, since the bound in
Lemma~\ref{lem:length} is uniform in the weight. These local
maps glue because rotation fixes the marked origin and
preserves its evaluation. Translation and successive
extensions give the same comparison on every bounded
interval of pole losses.

Taking sections over $\PP^L$ gives the evaluation isomorphism
with coefficients in $H^*(\PP^L;\C)=\C[z]/(z^{L+1})$ at
those losses. The transition maps in the two directions
truncate powers of $z$ and curve classes, respectively.
They are surjective, so on the cofinal diagonal of quotients
by $G^{L+1}$ over $\PP^L$ the $\varprojlim^1$ term vanishes in
each degree. The limit of the finite graded sums is
$\prod_{\beta\in E,\,j\ge0}H Q^\beta z^j$. This proves
\eqref{eq:eqframe}, and restriction to $\PP^0$ sets $z=0$.
\end{proof}

\section{Incidence of pole marks and the inverse mirror map}\label{sec:cal}

Theorem~\ref{thm:fil} gives the same classical limit for every
choice of the insertions $t$. How can one distinguish the
deformations? At the distinguished evaluation mark we compare
two operations of degree two. One imposes the divisor $A$ on
the recorded value of the arc. The other imposes coincidence
with a pole mark, summed over all the marks. The discrepancy
is supported where the cleared tuple has a common zero at
the origin.

A single insertion of class $\beta$ places $d(\beta)$ pole
marks at a moving point. When that point reaches the origin,
each of these marks contributes the same cup product. We use
this calculation to invert the mirror map after normalizing
the lifts of ordinary cohomology.

\subsection{Incidence with supports}

We use the circle action rotating the source about $0$. Over
a finite Borel base let $L$ denote the associated position
line, so that $c_1(L)=z$. Each pole mark position $w_j$ is a section of the
pullback of $L$.

\begin{definition}[Incidence with the fixed evaluation mark]\label{def:inc}
Let $u\in H^2_{S^1}(\C,\C^\times;\C)$ be the Thom class of
the weight-one line. Thus $0^*u=z$. On the curve-labelled
collision family $\sZ^{\rm num}_{I;\{*\}}$ with evaluation
mark $a_*=0$ define \emph{incidence} by
\begin{equation}\label{eq:incidence}
    \mathcal J_I x=\sum_{j\in I}(\iota_j)_*
                       \big(w_j^*u\cap x\big),
 \qquad \iota_j:\{w_j=0\}\hookrightarrow
                                  \sZ^{\rm num}_{I;\{*\}}|_{a_*=0}.
\end{equation}
The cap has values on the indicated closed subspace and
$(\iota_j)_*$ is its proper trace. We use this construction
on every finite Borel base.

More explicitly, let $i:Z\hookrightarrow Y$ be a closed
inclusion on a finite factor, with complementary open $j$.
A degree-$r$ cocycle supported in $Z$ gives a map
\[
 i_*\C_Z\simeq
 \operatorname{cofib}(j_!\C_{Y\setminus Z}\longrightarrow\C_Y)
                    \longrightarrow \C_Y[r].
\]
In particular it specifies a nullhomotopy on $Y\setminus Z$.
Applying $R\Gamma_c$, dualizing and using the same index on
$Y$ and $Z$ as in \eqref{eq:BM} gives the supported cap
$\sB(Y)\to\sB(Z)[r]$. For a complex line bundle $L'$ with
section $s$ and zero set $Z$ write $c_1^Z(L',s)$ for the
pullback of its Thom class by $s$.
\end{definition}

\begin{proposition}[Incidence and the ample-degree derivation]\label{prop:inc-op}
The maps \eqref{eq:incidence} induce a continuous filtered
operator $\mathcal J$ of degree two on $\sC_t^z$, up to homotopy.
On cohomology it is $\C\llbracket z\rrbracket$-linear with
\begin{equation}\label{eq:incidence-rule}
 \mathcal J(Q^\lambda x)
  =Q^\lambda\mathcal J(x)+z\,d(\lambda)Q^\lambda x
                    \qquad(\lambda\in E).
\end{equation}
In the evaluation frame of Corollary~\ref{cor:equivariant-frame},
\[
  (\Phi_t^z)^{-1}\mathcal J\Phi_t^z=zE_A+C_t,\qquad
  C_t\in\big(\End_\C(H)\llbracket z\rrbracket\widehat\otimes\Lambda\big)^2 .
\]
The derivation $E_A$ acts on coefficients by
$E_A Q^\lambda=d(\lambda)Q^\lambda$ and $E_A z=0$.
It acts entrywise on series with values in $H$ or $\End_\C(H)$.
\end{proposition}
\begin{proof}
On a separation locus let $I_0$ be the set of pole marks in
the block containing $*$. For a pointed input $x_0$ and the
prescribed boundary classes $b_1,\ldots,b_s$ we have
\[
 \mathcal J_I(x_0\boxtimes b_1\boxtimes\cdots\boxtimes b_s)
   =(\mathcal J_{I_0}x_0)\boxtimes b_1\boxtimes\cdots\boxtimes b_s.
\]
Indeed $w_j$ is nowhere zero for $j\notin I_0$, and the
positions for $j\in I_0$ are pulled back from the first
factor. Choose one relative Thom cocycle on the universal
Borel pair vanishing on its open member. On any flag of
separations only the pole marks in the final distinguished
block contribute. The same rule therefore acts on the
comparison cochains of Section~\ref{ss:diagram}. A relative
primitive for a change of cocycle gives the homotopy.

We record how the supported cap interacts with trace, since
we will take such caps before forgetting evaluations. For
a proper $f:Y'\to Y$, let $Z'=f^{-1}Z$ and
$i':Z'\hookrightarrow Y'$. The adjunction maps
\[
   \C_Y\longrightarrow Rf_*\C_{Y'},\qquad
   i_*\C_Z\longrightarrow Rf_*i'_*\C_{Z'}
\]
give a map of the cofiber sequences in Definition~\ref{def:inc}
by proper base change. Its square with the supported cocycle
and its pullback commutes by adjunction, including the
nullhomotopies on the complements. Dualizing gives compatibility
with trace. For open restriction and smooth refinement use
the pulled-back cofiber sequence and, in the smooth case,
the trace of Lemma~\ref{lem:chains}. These comparisons apply
to the localization diagrams on every flag. The sum in
\eqref{eq:incidence} is invariant under permutations and
preserves each closed support for $G$. It therefore acts on
the pullbacks \eqref{eq:ind} and on their limits, compatibly
with restriction of the Borel base.

In each summand of \eqref{eq:dummy} the original pole marks
contribute the corresponding term of $Q^\lambda\mathcal J(x)$.
Each of the $d(\lambda)$ new pole marks is fixed at $0$ and
pulls $u$ back to $z$. The factorial in the translation is
the same for every cap, giving \eqref{eq:incidence-rule}.
Incidence commutes with classes from the Borel base, hence is
$\C\llbracket z\rrbracket$-linear on \eqref{eq:eqframe}. Subtracting $zE_A$ in
this frame gives a continuous $\Lambda\llbracket z\rrbracket$-linear map.
Its columns on $H$ are regular in $z$ by \eqref{eq:eqframe}.
\end{proof}

\subsection{The classical term}

The divisor of the pole polynomial is a sum of divisors of
linear factors. We need this additivity on all separation
loci, including the comparisons made when several factors
are deleted successively.

\begin{lemma}[Additivity with supports]\label{lem:thom-product}
For complex lines with sections $(L_i,s_i)$, $1\le i\le q$,
put $T=\bigcup_i Z(s_i)$. In cohomology with support in $T$,
\[
 c_1^T\Bigl(\bigotimes_i L_i,\bigotimes_i s_i\Bigr)
              =\sum_i c_1^{Z(s_i)}(L_i,s_i),
\]
where we enlarge the supports on the right. The comparison
of cocycles can be made compatibly with pullback, permutations
and deletion of nowhere-zero factors by their sections, including
all flags of deletions. This applies on Borel spaces.
\end{lemma}
\begin{proof}
Use the universal pair
$(B,B^\times)=(\C/\!/\C^\times,\C^\times/\!/\C^\times)$,
where $/\!/$ denotes the homotopy quotient. Tensor product
is induced by multiplication of sections and scalars. On
$B^q$ both cocycles are relative to $(B^\times)^q$. We
construct their comparison by induction on $q$. The empty
product has its unit section and zero supported class. For
$q=1$ use the identity.

For $q\ge2$ let $T_q\subset B^q$ be the open where at least
one section is nonzero. On the open where the $i$-th section
is nonzero delete that factor using its trivialization and
apply induction. On each intersection use the comparisons
for successive deletions. These are compatible since the
isomorphism from the trivial pair with section $1$ to a
nonvanishing pair is unique, and tensoring these isomorphisms
commutes with further deletion. This gives the homotopy on
$T_q$ relative to $(B^\times)^q$.

The obstruction to extending it to $B^q$ lies in
$H^2(B^q,T_q;\C)$. The ambiguities and higher homotopies
lie in degrees $\le1$ of the same pair. All these groups
vanish since
\[
 H^j(B^q,T_q;\C)=
 \big(H^*(B,B^\times;\C)^{\otimes q}\big)^j=0
                                      \quad(j<2q)
\]
by relative K\"unneth and the Thom isomorphism. Thus the space
of extensions is contractible. Taking finite permutation
invariants is exact, and pulling back gives the assertion for
the given families.
\end{proof}

\begin{lemma}[Incidence and evaluation of the divisor class]\label{lem:inc-open}
On the principal graph $\Gamma_{I;\{*\}}$ with $a_*=0$ and no
insertions, put $m=|I|$. With $L$ the position line define
\[
 \mathcal L=\ev_*^*\mathcal O_M(-A)\otimes L^{\otimes m},
 \qquad \zeta=F(0),\qquad Z=\{F(0)=0\}.
\]
Then $\zeta$ is a section of $\mathcal L$. The difference
between incidence and cap by $\ev_*^*a$, with
$a=c_1(\mathcal O_M(A))$, is homotopic to cap by
$c_1^Z(\mathcal L,\zeta)$ followed by trace. This comparison
respects separation and allows additional free evaluation
marks. Write $L_A(\alpha)=a\smile\alpha$. Consequently
\begin{equation}\label{eq:cal-classical}
                        C_t|_{Q=0}=L_A
\end{equation}
over $\C\llbracket z\rrbracket$.
\end{lemma}
\begin{proof}
On the dense graph the cleared tuple $F(0)$ belongs to the
tautological line at the recorded value $\ev_*$. Membership
in that line is a closed condition, so it persists on the
graph closure, including where $F(0)$ vanishes. Rotation
gives $F(0)$ weight $m$, proving the assertion about
$\mathcal L$. Pairing with the section $s_A=s_0$ cutting
out $A$ gives in $L^{\otimes m}$
\begin{equation}\label{eq:cartier-roots}
        \zeta\cdot\ev_*^*s_A=h(0)=\prod_{j\in I}(-w_j).
\end{equation}
Let $T$ denote the zero set of $h(0)$. Applying
Lemma~\ref{lem:thom-product} to both products and enlarging
supports to $T$ gives
\[
  \sum_{j\in I}w_j^*u
    \simeq c_1^Z(\mathcal L,\zeta)
           +\ev_*^*c_1^D(\mathcal O_M(A),s_A).
\]
We can average the universal Thom cocycle under multiplication
by $-1$ to remove the signs of the factors. Forgetting
support in the second summand gives $\ev_*^*a$. We retain
the support $Z$ of the first summand until taking its trace.

On detaching a block $B$, the full section $\zeta$ is the
section for the distinguished block times
$\prod_{j\in B}(-w_j)$. This nonvanishing product identifies
the two lines with section, by precisely the trivialization
used to delete the factors on the right of
\eqref{eq:cartier-roots}. These identifications compose along
flags. Additional evaluation marks pull back the same identity.

At pole loss zero there are no insertions and $Z$ is empty.
The cap with $\ev_*^*a$ replaces $\alpha$ by $a\smile\alpha$
in the evaluation frame, proving \eqref{eq:cal-classical}.
\end{proof}

\subsection{Separating insertions from geometric pole loss}

There are two ways to acquire a positive label at a marked
point. A specialization of the underlying principal graph
can produce an exceptional curve, or an insertion can place
a prescribed class there. For instance, the coefficient of
$Q^\lambda$ alone does not distinguish the first event from
one insertion of $t_\lambda$. We keep track of them separately
until we have computed the effect of varying $t$.

\begin{definition}[Recording the insertions separately]\label{def:split-label}
Set
\[
  \widetilde E=E\oplus\N^{(E\setminus\{0\})},\qquad
  \sigma(\gamma,\nu)=\gamma+\sum_{\lambda\ne0}\nu_\lambda\lambda .
\]
The second summand consists of finitely supported functions
$\nu=(\nu_\lambda)_{\lambda\ne0}$ with basis
$\epsilon_\lambda$. At each distinct marked point $x$ replace
$\beta_x$ by a pair $(\gamma_x,\nu_x)$ with
$\sigma(\gamma_x,\nu_x)=\beta_x$. The first component records
the geometric curve class, the second the multiplicities of
the insertions. In \eqref{eq:sheet} and \eqref{eq:index} use
the class given by $\sigma$. If a cluster coalesces with
increment $\alpha$ in \eqref{eq:transport}, its new label is
\[
            \Big(\sum_x\gamma_x+\alpha,\sum_x\nu_x\Big).
\]
Write $Q^\gamma p^\nu$ for the monomial of a pair, where
$p_\lambda=p^{\epsilon_\lambda}$, and complete with respect
to $d\circ\sigma$. On the principal graph before insertions,
$\nu=0$. An insertion of $t_\lambda$ adds $(0,\epsilon_\lambda)$
at its moving evaluation mark, whereas scalar multiplication
by $p_\lambda$ adds the same pair at the fixed mark $0$.
\end{definition}

\begin{lemma}[Restriction of coefficients]\label{lem:label-restrict}
Let $\widetilde\Lambda$ be the completed monoid ring of
$\widetilde E$. The refined pointed complex has an equivariant
evaluation frame over $\widetilde\Lambda\llbracket z\rrbracket$.
If $\widetilde C_t$ is the matrix part of incidence in this
frame, then
\[
                \widetilde C_t\big|_{p_\lambda=Q^\lambda}=C_t .
\]
For either monoid let $\mathcal W$ be a finite nonempty set
closed under taking summands, i.e., $\mu+\eta\in\mathcal W$
implies $\mu,\eta\in\mathcal W$. Restricting to the locus of
total label in $\mathcal W$ computes the frame and the matrix
modulo the ideal of all monomials outside $\mathcal W$.
In particular $[Q^\gamma p^\nu]\widetilde C_t$ depends only
on $t_\lambda$ with $\nu_\lambda>0$.
\end{lemma}
\begin{proof}
At bounded pole loss only finitely many $\lambda$ can occur in
$\nu$ and their multiplicities are bounded. In the construction
of Lemma~\ref{lem:finite} use the determinant coordinates for
$\gamma$ and the locally constant cluster sums for $\nu$.
The merger rule commutes with $\sigma$, so the map forgetting
the refinement is continuous. It is proper with finite fibers
by the same finite-label argument over the underlying finite
factor. On separated groups it is the product of the block
maps, and the index is pulled back.

For an insertion of $t_\lambda$ at $y$ reserve $d(\lambda)$
pole marks as in \eqref{eq:insweight} and multiply the tuple
by $(w-y)^{d(\lambda)}$. This monic factor can still be divided
out after a collision. The exceptional increment thus belongs
to $\gamma$. The reserved marks are coincident, so belong to
one block on every separation locus. This proves compatibility
of the refined insertions with the flags in
Proposition~\ref{prop:systems}.

On a weight fiber at exact pole loss $e$ the pair is locally
constant, since any increment has degree zero there. For
each pair of degree $e$, deleting $e$ pole marks at $0$
and dividing by $w^e$ give the loss-zero arc with shift
$2c(\sigma(\gamma,\nu))$ and the same scalar as in
Lemma~\ref{lem:translate}. In the prescription on this quotient
only detached blocks of pole loss zero contribute. Inducting first
on weight and then on bounded intervals of pole loss gives the
evaluation equivalence as in \eqref{eq:eqframe}. The limits
are complete because pole loss is bounded by weight.

Proper trace along the forgetful map takes each translated
evaluation lift to the lift translated by its image under
$\sigma$. Indeed the ordered choices in \eqref{eq:insweight}
are unchanged, and each refined summand is traced once.
By \eqref{eq:incidence} incidence commutes with trace.
Applying trace to the columns of the matrix proves the
specialization formula.

For the last assertion, the locus of total label in
$\mathcal W$ is open because its complement is stable under
addition of exceptional increments. All blocks in each
separation lie in $\mathcal W$ if the total label does.
Thus we can restrict the whole diagram. This kills translations
by monomials outside $\mathcal W$, while the calculation of
the weight fibers retains exactly the summands in $\mathcal W$.
The restricted frame is therefore the quotient frame, without
any flatness hypothesis on the coefficient quotient. Taking
$\mathcal W$ to consist of all summands of $(\gamma,\nu)$
proves the stated dependence.
\end{proof}

We shall work with $\End_\C(H)$-valued series. For
$V=\End_\C(H)\llbracket z\rrbracket$ or $\End_\C(H)(\!(z)\!)$ put
\[
 \mathscr F^e\left(\prod_{\beta\in E} Q^\beta V\right)
          =\prod_{d(\beta)\ge e} Q^\beta V .
\]
This is the closure of the ideal generated by $\Lambda_{\ge e}$
in the pole loss topology. Indeed each bounded-loss truncation on
the right is a finite sum of terms $Q^\beta V_\beta$ with
$d(\beta)\ge e$. Example~\ref{ex:closure} explains why one
must take the closure.

\begin{proposition}[First variation]\label{prop:inc-variation}
For $t,t'\in\mathcal T$ and $e\in\Z_{>0}$ with $t'-t$ of pole loss at least $e$,
\begin{equation}\label{eq:cal-first}
 C_{t'}-C_t\equiv
   \sum_{d(\beta)=e}e Q^\beta L_{t'_\beta-t_\beta}
                 \pmod{\mathscr F^{e+1}},
\end{equation}
where $L_b$ denotes cup multiplication by $b$.
\end{proposition}
\begin{proof}
Suppose $t$ and $t'$ agree below pole loss $e$. A changed input
$t_\beta$ can affect only monomials divisible by $p_\beta$,
by Lemma~\ref{lem:label-restrict}. Through pole loss $e$ the only
possibility is $p_\beta$ itself, with $d(\beta)=e$. Restrict the
refined labels to $\mathcal W=\{(0,0),(0,\epsilon_\beta)\}$.
Before adjoining $z$ the coefficient quotient is then
$\C[p]/(p^2)$, with $p=p_\beta$. Write $\Psi$ for the resulting evaluation frame
and $b=t_\beta$. Its formula has two kinds of terms. There is
either no insertion, or a single insertion at a moving evaluation
mark $y$ with pole polynomial $(w-y)^e h_{\rm old}(w)$.

In both cases the tuple before inserting the extra factor has
geometric pole loss zero. For the pole marks of $h_{\rm old}$ the
supported term in Lemma~\ref{lem:inc-open} vanishes. Their
contribution to $\mathcal J\Psi(\alpha)$ is therefore
$\Psi(a\smile\alpha)$. This comparison holds with the additional
evaluation record, also where $y$ separates from $0$.

For each of the $e$ reserved pole marks, incidence caps by
$y^*u$. Lemma~\ref{lem:free-mark} gives the repeated evaluation
mark at $y=0$ with multiplicity one. The two evaluations agree
there, so the caps give $b\smile\alpha$. For each reserved
subset the remaining trace is translation by $p$, since the
factorial is $e!$ both for translation and for a single insertion.
In the quotient $p^2=0$ this gives
\[
              \mathcal J\Psi(\alpha)=
              \Psi(a\smile\alpha)+e p\,\Psi(b\smile\alpha).
\]
We made the comparisons before forgetting evaluations. To
change the representative of a cup product, pull back a
single primitive on $M$ to all the pointed factors. This
identity computes the matrix in the frame belonging to $t$.
Doing the same for $t'$ in its own frame, subtracting and
specializing $p_\beta=Q^\beta$ by Lemma~\ref{lem:label-restrict}
proves \eqref{eq:cal-first}.
\end{proof}

\subsection{Normalized lifts and inversion}\label{ss:normalized}

The previous calculation used the evaluation frame. To
pass to the normalized lifts of Theorem~\ref{thm:cal}, we
must remove the $z$-dependence of the matrix part of
incidence by a change of frame regular at $z=0$. First
allow Laurent series in $z$ and intertwine the connection
$zE_A+C$ with its classical part $zE_A+L_A$. We will then
separate the regular factor from the polar factor of the
intertwining matrix.

\begin{lemma}[The normalization equation and factorization]\label{lem:cal-factors}
Let $C\in\End_\C(H)\llbracket z\rrbracket\widehat\otimes\Lambda$ satisfy
$[Q^0]C=L_A$. In $\prod_{\beta\in E}Q^\beta\End_\C(H)(\!(z)\!)$
there is a unique solution
\[
        zE_A(P)+L_AP=PC,\qquad [Q^0]P=\id .
\]
It has a unique factorization $P=P_-P_+$ with
$[Q^0]P_-=[Q^0]P_+=\id$, where for every $\beta\ne0$,
\[
 [Q^\beta]P_-\in z^{-1}\End_\C(H)[z^{-1}],\qquad
 [Q^\beta]P_+\in\End_\C(H)\llbracket z\rrbracket .
\]
If $C$ has degree two, $P,P_-,P_+$ have degree zero.
Replacing $C$ by $R^{-1}CR+zR^{-1}E_A(R)$ for a matrix $R$
regular in $z$ with $[Q^0]R=\id$ leaves $P_-$ unchanged.
With $P_\beta=[Q^\beta]P$ and $C_\lambda=[Q^\lambda]C$, the recursion for
$\beta\ne0$ is
\begin{equation}\label{eq:cal-recurrence}
 (zd(\beta)+\operatorname{ad}L_A)P_\beta
 =\sum_{\gamma+\lambda=\beta,\ \lambda\ne0}P_\gamma C_\lambda .
\end{equation}
Here $\operatorname{ad}L_A(U)=L_AU-UL_A$.
\end{lemma}
\begin{proof}
Comparing coefficients of $Q^\beta$ gives
\eqref{eq:cal-recurrence}. The commuting operators of left
and right multiplication by $L_A$ have $(n+1)$-st power
zero since $a^{n+1}=0$. Their difference thus has
$(2n+1)$-st power zero. For $\beta\ne0$,
\[
 (zd(\beta)+\operatorname{ad}L_A)^{-1}
   =\sum_{j=0}^{2n}\frac{(-\operatorname{ad}L_A)^j}{(zd(\beta))^{j+1}} .
\]
All the $P_\gamma$ on the right of \eqref{eq:cal-recurrence}
have lower loss. Thus this inverse determines $P_\beta$
successively.

For the factorization form
\[
 B_\beta=P_\beta-
     \sum_{\substack{\gamma+\lambda=\beta\\\gamma,\lambda\ne0}}
                  ([Q^\gamma]P_-)([Q^\lambda]P_+).
\]
Again only lower losses enter the sum. The strictly negative
and the nonnegative parts of $B_\beta$ in $z$ determine
$[Q^\beta]P_-$ and $[Q^\beta]P_+$, respectively. Both
recursions need a pole bound only at each individual curve
class. When $C$ has degree two the inverse in the first
recursion lowers degree by two, and the two projections
preserve total degree. Finally the Leibniz rule gives
$PR=P_-(P_+R)$ as the solution and its factorization for
the transformed matrix.
\end{proof}

\begin{lemma}[Normalized lifts]\label{lem:normalized}
Take $C=C_t$ in Lemma~\ref{lem:cal-factors}. The unique
normalized lifts are the columns of $\Phi_t^z P_+^{-1}$.
In these coordinates incidence is $zE_A+N_t$, where
\begin{equation}\label{eq:normal-matrix}
 N_t=L_A+E_A\bigl([z^{-1}]P_-\bigr).
\end{equation}
In particular, the series obtained from incidence on the lift
of $\one$ by dividing the coefficient at each $\beta\ne0$ by
$d(\beta)$ is
\begin{equation}\label{eq:loop-residue}
 \sum_{\beta\ne0}\frac{Q^\beta}{d(\beta)}[Q^\beta]N_t(\one)
                         = [z^{-1}]P_-\one .
\end{equation}
\end{lemma}
\begin{proof}
Proposition~\ref{prop:inc-op} and Lemma~\ref{lem:inc-open}
give $[Q^0]C_t=L_A$. A choice of lifts has the form
$\Phi_t^z R$, where $R$ is regular in $z$, of degree zero,
and $[Q^0]R=\id$ over $\C\llbracket z\rrbracket$. Such a matrix is invertible
by completeness for the pole loss filtration. In the new frame
the matrix part of incidence becomes
\[
 C^R=R^{-1}C_tR+zR^{-1}E_A(R).
\]
For $R=P_+^{-1}$ the transformed intertwining matrix is
$PR=P_-$. Hence
\[
 C^R=P_-^{-1}\bigl(zE_A(P_-)+L_AP_-\bigr).
\]
In each curve class the right side has only nonpositive
powers of $z$, while $C^R$ is regular at $z=0$. Thus $C^R$
is independent of $z$. As $P_-=\id+O(z^{-1})$, its
contribution to the constant term from $zE_A(P_-)$ is
$E_A([z^{-1}]P_-)$. This proves \eqref{eq:normal-matrix}.
The derivation $E_A$ multiplies the coefficient of $Q^\beta$
by $d(\beta)$, giving \eqref{eq:loop-residue}.

Conversely suppose $C^R$ is independent of $z$. Applying
\eqref{eq:cal-recurrence} to $PR$ shows inductively that
every coefficient at $\beta\ne0$ is strictly negative in
$z$. Indeed the right side has only nonpositive powers by
induction, and the inverse of $zd(\beta)+\operatorname{ad}L_A$
has strictly negative powers. Thus $PR$ has regular factor
$\id$. Uniqueness of $PR=P_-(P_+R)$ forces $P_+R=\id$.
All the products and inverses are computed at fixed curve
class, using Lemma~\ref{lem:bounded-degree}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cal}]
Corollary~\ref{cor:equivariant-frame} gives the evaluation
lifts. Lemma~\ref{lem:normalized} gives normalized lifts
independent of this initial choice. Since $N_t$ has degree
two and $[Q^0]N_t(\one)=a$, the series \eqref{eq:loop-residue}
is precisely $\tau_A(t)\in\mathcal T$.

It remains to check that the change of lifts preserves the
first variation needed to solve $\tau_A(t)=s$. Let $t,t'$
agree below pole loss $e>0$. By Proposition~\ref{prop:inc-variation}
and the two recursions of Lemma~\ref{lem:cal-factors},
the intertwining matrices and their factors agree below $e$.
At $d(\beta)=e$, only the term with $\gamma=0$ changes on the
right of \eqref{eq:cal-recurrence}. The change in $P_\beta$ is
\[
 (ze+\operatorname{ad}L_A)^{-1}eL_{t'_\beta-t_\beta}
               =z^{-1}L_{t'_\beta-t_\beta},
\]
since cup multiplication commutes with $L_A$. This is also
the change in $[Q^\beta]P_-$, as the lower terms are fixed
and the change is strictly negative in $z$. Applying
\eqref{eq:loop-residue} to $\one$ gives
\[
       \tau_{A,\beta}(t')-\tau_{A,\beta}(t)=t'_\beta-t_\beta .
\]
For any prescribed $s\in\mathcal T$ write $t_{<e}$ for the
parameter already determined in lower losses, extended by
zero elsewhere. We must and can set
\[
      t_\beta=s_\beta-\tau_{A,\beta}(t_{<e})
                         \qquad(d(\beta)=e).
\]
Induction in $e$ gives the unique inverse in the complete
product \eqref{eq:bulkspace}.
\end{proof}

By \eqref{eq:loop-residue}, the normalization at $t^{\can}$ is
equivalent to $P_-\one=\one+O(z^{-2})$ coefficientwise.
The computation of $P_-$ uses only loop incidence and ordinary
cup product. For comparison, the small $J$-function with its
classical exponential removed also has no $z^{-1}$ term
\cite[(1) and Definition~2.4]{GI}.

\subsection{Two features of the normalization}
We illustrate the first step of this inverse construction
when the anticanonical degree is zero. We then give an example
where taking the closure of the coefficient ideals is essential.

\begin{example}[A quintic threefold]\label{ex:quintic}
Let $M\subset\PP^4$ be a smooth quintic containing a line
$\ell$, with $D=A$ a smooth hyperplane section of class $h$.
By the Lefschetz hyperplane theorem
\cite[Chapter~1, \S1.1, Corollary~1.1]{Huy},
$H^2(M;\C)=\C h$. Thus the hyperplane degree detects numerical
curve classes, and the line gives $E=\N\ell$. Adjunction gives
$c=0$. Write $q=Q^\ell$ and $C_0=C_t|_{t=0}$. We obtain
\[
 \mathcal T=q\C\llbracket q\rrbracket{}h,\qquad
 t^{\can}=\sum_{j\ge1}a_jq^jh,\qquad
 a_1 h=-[z^{-1}]\Big((z+\operatorname{ad}L_A)^{-1}
                              ([q]C_0)\Big)\one .
\]
Indeed at pole loss one the recurrence \eqref{eq:cal-recurrence}
has right side $[q]C_0$. Its polar part gives the first
coefficient of $P_-$, so the inverse step with $s=0$ gives
the displayed formula by \eqref{eq:loop-residue}. Here
$(z+\operatorname{ad}L_A)^{-1}$ acts on endomorphisms before
we evaluate on $\one$. Positive powers of $z$ in $[q]C_0$
can therefore enter the residue. The coefficient $[q]C_0$
itself remains to be computed for the quintic.
\end{example}

\begin{example}[Closure of the coefficient ideal]\label{ex:closure}
The ideal generated algebraically by $\Lplus$ in $\Lambda\llbracket z\rrbracket$
can be smaller than $\ker[Q^0]$, even in the entries of a
regular change of frame of degree zero. Let $S=C\times C$
for an elliptic curve
$C$ with origin $o$, and let $B$ be the exterior tensor product
of two copies of $\mathcal O_C(3o)$. Use the quotient convention
for
\[
 \pi:M=\PP_S(\mathcal O_S\oplus B^{-1})\longrightarrow S .
\]
Take $A=D$ a smooth very ample divisor. Write $S_0$ for the
section with quotient $B^{-1}$, and $\beta_i$ for the class
in $S_0$ of the graph of multiplication by $i\ge1$. The
restriction of $B$ to this graph has degree $3(1+i^2)$.
Since $TS$ is trivial and $N_{S_0/M}=B^{-1}$, we have
\[
       c(\beta_i)=-3(1+i^2),\qquad d_i=d(\beta_i)>0 .
\]

We claim that each $\beta_i$ is indecomposable in $E$.
The globally generated line bundle $\mathcal O_M(1)\otimes\pi^*B$
has degree zero on $\beta_i$, hence on every irreducible
component of an effective representative. Such a component
cannot be vertical since the bundle restricts to $\mathcal O(1)$
on a fiber. On the normalization of the component the degree-zero
quotient of the pullback of $B\oplus\mathcal O_S$ kills the
positive-degree summand. The component therefore lies in $S_0$.

On $S_0$ pull back a point by $(x,y)\mapsto y-[i]x$.
This nef divisor has degree zero on the graph, so every
component maps to a point and is a translate of the graph.
The total degree over the first factor is one, proving the
claim. The classes are distinct by their anticanonical degrees.

The scalar matrix
\[
 R=\exp\left(\sum_{i\ge1}Q^{\beta_i}z^{-c(\beta_i)}/d_i\right)\id
\]
converges by Lemma~\ref{lem:bounded-degree}, has degree zero
and satisfies $[Q^0]R=\id$. Differentiation gives
$zR^{-1}E_A(R)=\sum_i Q^{\beta_i}z^{1-c(\beta_i)}\id$.
Thus $R$ is the regular factor in Lemma~\ref{lem:cal-factors}
for $C=L_A+\sum_i Q^{\beta_i}z^{1-c(\beta_i)}\id$.
If $R-\id=\sum_{j=1}^r a_j V_j$ with $a_j\in\Lplus$ and
regular matrices $V_j$, indecomposability would imply
\[
 \frac{z^{-c(\beta_i)}}{d_i}\id
   =\sum_{j=1}^r [Q^{\beta_i}]a_j\,[Q^0]V_j .
\]
The left sides are linearly independent over $\C$ because
their powers of $z$ are distinct. The right sides lie in
the span of the finitely many matrices $[Q^0]V_j$. The same
contradiction applies to coefficientwise Laurent matrices.
\end{example}

\section{Rational classes and specializations}\label{sec:spec}

We now prove Theorem~\ref{thm:pos}. Although every effective
curve class gives a scalar translation, the principal graph
starting at pole loss zero can acquire only sums of classes of
rational curves. If $-K_M$ is positive on these curves, a
correction to $\tau_A(0)$ must be a scalar of anticanonical
degree one in the curve variable. We detect that scalar by
evaluating at a constant arc with general center. Finally
we describe the dependence on the boundary coefficients and
the specializations of the resulting algebra.

\subsection{The rational-curve monoid}

Let $E_{\rm rat}\subset E$ be the submonoid generated by the
classes of the images of nonconstant maps $\PP^1\to M$. Put
\[
          \Lambda_{\rm rat}=
                \prod_{\lambda\in E_{\rm rat}}\C Q^\lambda .
\]
A curve-labelled configuration belongs to the \emph{rational
locus} if $\beta_x\in E_{\rm rat}$ at every distinct marked
point $x$. This is a condition on each label separately.

\begin{proposition}[Restriction to rational curves]\label{prop:rat-mon}
Suppose $t_\lambda=0$ for $\lambda\notin E_{\rm rat}$.
In the evaluation frame the product has coefficients in
$\Lambda_{\rm rat}$ and the incidence matrix has coefficients
in $\Lambda_{\rm rat}\llbracket z\rrbracket$. Moreover,
\[
           t^{\can}\in
           (H\widehat\otimes(\Lambda_{\rm rat})_+)^2 .
\]
The loop cohomology algebra over $\Lambda$ is obtained by completed
scalar extension from the algebra on the rational locus.
\end{proposition}
\begin{proof}
The rational locus is closed. Indeed by Lemma~\ref{lem:wedge}
every increment in \eqref{eq:transport} is a sum of classes of
rational curves, with multiplicities. Thus the face maps in
Lemma~\ref{lem:finite} preserve the condition. It is also
preserved by separation and translation by classes in
$E_{\rm rat}$. The dense graph used to define the principal
graph has all labels zero. Its closure lies in this locus,
as do the graphs with the prescribed insertions.

Consequently proper trace of the closed inclusion intertwines
the boundary systems, the evaluation lifts, the localization
boundary for the product and the incidence operator. For the
pointed complex on the rational locus the loss-zero calculation
is unchanged. Lemma~\ref{lem:translate} retains precisely the
summands indexed by $E_{\rm rat}$. The filtered evaluation
argument of Theorem~\ref{thm:fil} and its equivariant version
therefore give frames in which trace is just inclusion of
coefficients. This proves the assertions about the product
and incidence.

Both recursions in Lemma~\ref{lem:cal-factors} add exponents.
Hence \eqref{eq:loop-residue} gives $\tau_A(t)$ supported in
$E_{\rm rat}$. The recursive inverse in the proof of
Theorem~\ref{thm:cal} preserves this support as well, by applying
the same observation to the lower-loss truncation at each step.
Taking $s=0$ gives the assertion about $t^{\can}$. Scalar
extension now follows from the finite free evaluation frames.
\end{proof}

On the rational locus we can sometimes use anticanonical
degree in place of ample degree. One distinction matters here.
Even if $-K_M$ is positive on rational curves, a fixed
anticanonical degree need not give an ample degree bound by
the preceding argument. We therefore retain the weight
truncation until the last step.

\begin{lemma}[Filtration by anticanonical degree]\label{lem:antifil}
Suppose
\begin{equation}\label{eq:rat-positive}
            c(\lambda)>0\qquad(0\ne\lambda\in E_{\rm rat}).
\end{equation}
For insertions supported in $E_{\rm rat}$, filter the
equivariant pointed complex on the rational locus by the
supports $\sum_x c(\beta_x)\ge b$. This filtration is complete.
With $K^z$ the equivariant loss-zero complex, its grade $b$ is
\[
           \prod_{\substack{\lambda\in E_{\rm rat}\\
                             c(\lambda)=b}}Q^\lambda K^z .
\]
The evaluation frame respects the filtration in both directions.
\end{lemma}
\begin{proof}
By \eqref{eq:transport} and positivity these supports are
closed. Only finitely many occur through weight $N$. In a
specialization preserving the total anticanonical degree
the increment has degree zero and hence vanishes. On a
weight fiber of exact grade $b$ we may therefore delete
$d(\lambda)$ pole marks at $0$ as in Lemma~\ref{lem:translate}.
The resulting translation equivalence through weight $N$
has source
\[
 \bigoplus_{\substack{\lambda\in E_{\rm rat},\ c(\lambda)=b\\
                         d(\lambda)\le N}}
           Q^\lambda K^z_{\le N-d(\lambda)} .
\]
Indeed the detached factors contributing to the prescription
in this quotient have $c=0$, hence pole loss zero. Regard the
finite sum as a product of towers with zero initial terms
when $N<d(\lambda)$. Passing to the limit in $N$ commutes
with this product and gives the asserted grade. Taking the
filtration limit before the weight limit proves completeness.
Evaluation is the translated classical equivalence on each
grade, hence on finite intervals and on the limit.
\end{proof}

\subsection{Anticanonical degree one}

Under \eqref{eq:rat-positive} the degree of $t_\lambda$
is $2-2c(\lambda)$, so only $c(\lambda)=1$ can enter the
canonical parameter. In that degree the relevant ordinary
cohomology group is $H^0(M;\C)$. We first give the geometric
reason why a general point detects no contribution.

\begin{lemma}[Rational curves of anticanonical degree one]\label{lem:one}
For each fixed effective class $\lambda$ with $c(\lambda)=1$
there is a dense open subset of $M$ disjoint from the images
of all maps $\PP^1\to M$ of class $\lambda$.
\end{lemma}
\begin{proof}
The parameter scheme of these maps has finite type. In the
embedding given by $A$ take tuples of forms of degree
$d(\lambda)$ without common zero, modulo common rescaling,
and impose the equations of $M$. The degrees of the detecting
line bundles select a union of connected components, since
a path gives homotopic maps with the same Chern numbers.

Suppose evaluation from the reduction of one irreducible
component times $\PP^1$ were dominant. At a general smooth
point $(f,y)$ the differential of evaluation would be
surjective by separability. Varying $f$ gives sections of
$f^*TM$, and varying $y$ gives values of sections induced
by the global vector fields of $\PP^1$. Thus these sections
span $f^*TM$ at $y$. At a general such point $\dd f_y\ne0$.
Wedging $\dd f$ with $n-1$ suitable sections now gives a
nonzero morphism
\[
          \mathcal O_{\PP^1}(2)=T\PP^1
                    \longrightarrow\det(f^*TM).
\]
This is impossible since the line bundle on the right has
degree one. The finitely many closures of evaluation images
are therefore proper, proving the assertion.
\end{proof}

The residue in \eqref{eq:loop-residue} can involve several
columns of the incidence matrix, since the inverse in
\eqref{eq:cal-recurrence} contains powers of $\operatorname{ad}L_A$.
We test the scalar part of each of the relevant columns.

\begin{proposition}[Detection of the scalar correction]\label{prop:scalar-test}
Under \eqref{eq:rat-positive}, let $\lambda\in E_{\rm rat}$
satisfy $c(\lambda)=1$. Put $C_{0,\lambda}=[Q^\lambda]C_0$,
where $C_0$ means $C_t$ at $t=0$. Then
\[
            [z^j]\,C_{0,\lambda}(a^j)=0
                              \qquad (0\le j\le n).
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:rat-mon} we may work on the rational
locus. Positivity makes $\lambda$ indecomposable in
$E_{\rm rat}$. We can therefore apply the restriction argument
of Lemma~\ref{lem:label-restrict} in this monoid with
$\mathcal W=\{0,\lambda\}$. Consider the discrepancy
\begin{equation}\label{eq:discrepancy}
              \mathcal J F_0(a^j)-F_0(a^{j+1}),
\end{equation}
in the equivariant pointed complex. We first construct a
representative with a prescribed support, then identify the
possible centers of the arcs in that support.

\smallskip
\noindent\emph{A representative at positive pole loss.}
At each weight take the supported cap on the principal
graph with $a_*=0$,
\[
 c_1^Z(\mathcal L,\zeta)\cap
   \big(\ev_*^*(a^j)\cap[\Gamma_{I;\{*\}}]\big),
       \qquad Z=\{F(0)=0\}.
\]
By Lemma~\ref{lem:inc-open} the trace forgetting the
evaluation record represents \eqref{eq:discrepancy}.
For the chosen cochains of $a\smile a^j$ and $a^{j+1}$,
pull back one primitive of their difference on $M$, also
when $j=n$. On each separation locus the condition $F(0)=0$
is pulled back from the distinguished block. The cap is
the exterior product of the cap on this block with the
other principal classes. The deletion comparisons for
\eqref{eq:cartier-roots} therefore give a lift with the
stated support on the entire diagram.

By Lemma~\ref{lem:separate-marks} and \eqref{eq:sheet},
$F(0)=0$ forces positive pole loss at $0$. Since the only
allowed positive total label is $\lambda$, this entire label
occurs at $0$. The lift thus belongs to $G^{d(\lambda)}$,
the only nonzero positive grade in this quotient. Its class
there is $Q^\lambda C_{0,\lambda}(a^j)$ under
Lemmas~\ref{lem:label-restrict} and~\ref{lem:translate}. Indeed the evaluation frame splits
the two coefficient pieces and the constant coefficient
of \eqref{eq:discrepancy} vanishes.

In the initial weight $d(\lambda)$ of this summand, all pole
marks are at $0$ and the remaining contact vector is zero.
There are no separation loci meeting this support. Deleting
the pole marks with the divided multiplicity of
Lemma~\ref{lem:translate} therefore gives the projection of
the translated class to weight zero. Here it is essential
that the cap already takes values on the closed support.
The operation requires no restriction of Borel--Moore chains
to a closed fiber.

\smallskip
\noindent\emph{Centers after translation.}
We claim that the centers of these arcs lie on rational
curves of class $\lambda$. Fix a point of the graph closure
in the indicated support on a finite factor. We explain
why it is reached by a trait whose generic point is on the
graph where $F$ has no common zero.

Pull back to the finite normalization of the underlying
reduced chart. Properness gives a lift of the chosen point
in the closure of the inverse image of the dense graph.
Near that lift fix the norm frames of
Lemma~\ref{lem:label-coordinates} for the cluster. On the
loss-zero graph all actual labels are zero. Prescribing
the cluster coordinates of our lift therefore amounts
to finitely many constructible order conditions on the
normalization. With the evaluation record included, the
lift lies in the closure of this constructible locus.
Cut an algebraic curve through the lift generically in
the locus, normalize and complete. This gives a trait with
the prescribed limiting label by Lemma~\ref{lem:finite}.

Resolve the tuple on the resulting surface as in
Lemma~\ref{lem:wedge}. The exceptional tree meets the strict
transform of the special disk at its center. Its image cycle,
with the multiplicities of the special fiber, has class
$\lambda$. Since $c(\lambda)=1$, positivity implies that
exactly one component maps nonconstantly, with multiplicity
one and degree one onto its image. Every constant component
between it and the disk maps to the same point as the center
of the extended arc. This proves the claim.

\smallskip
\noindent\emph{Detection at a constant arc.}
Choose by Lemma~\ref{lem:one} a nonempty open in $X$ disjoint
from the images of these curves. The translated weight-zero
class vanishes on arcs centered there. Under classical
evaluation the projection to weight zero is restriction to
$X$ followed by pullback to arcs. Pull back further to a
constant arc with center in this open. The arc is fixed
by rotation, so the last pullback kills all positive
ordinary cohomological degrees and detects
$H^0(M;\C)\llbracket z\rrbracket$ since $M$ is connected. Now
$C_{0,\lambda}(a^j)$ has total degree $2j$ because
$c(\lambda)=1$. Its detected part is exactly
$[z^j]C_{0,\lambda}(a^j)$ multiplied by $z^j$, which proves the
assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos}]
By Proposition~\ref{prop:rat-mon}, \eqref{eq:bulkspace}
and \eqref{eq:rat-positive}, only $\lambda\in E_{\rm rat}$
with $c(\lambda)=1$ can contribute to $\tau_A(0)$. At such
a $\lambda$ there is no decomposition into two nonzero
elements of $E_{\rm rat}$. Thus the right side of
\eqref{eq:cal-recurrence} is $C_{0,\lambda}$, and the
factorization in Lemma~\ref{lem:cal-factors} simply takes
the polar and regular parts at this coefficient. The residue
\eqref{eq:loop-residue} is therefore
\[
 \begin{aligned}
 [Q^\lambda]\tau_A(0)
  &=\sum_{j=0}^{2n}\frac{(-1)^j}{d(\lambda)^{j+1}}
          [z^j](\operatorname{ad}L_A)^j(C_{0,\lambda})\one\\
  &=\sum_{j=0}^n\frac{[z^j]C_{0,\lambda}(a^j)}{d(\lambda)^{j+1}}
    =0.
 \end{aligned}
\]
To see the second equality, expand the commutator power into
left and right multiplications by $a$. A term with $i>0$
left multiplications requires the factor
$[z^j]C_{0,\lambda}(a^{j-i})$ of ordinary degree $-2i$,
which vanishes. With $i=0$ the sign is $(-1)^j$, cancelling
the sign of the inverse. Now use $a^{n+1}=0$ and
Proposition~\ref{prop:scalar-test}. This proves $\tau_A(0)=0$,
so $t^{\can}=0$ by Theorem~\ref{thm:cal}.

If $M$ is Fano, the ample divisor $-K_M$ gives
\eqref{eq:rat-positive} and finiteness of bounded intervals
of $c$ on all of $E$. In the evaluation frame $\Phi_0$, a
product of two ordinary classes of degrees $i,j$ has a
coefficient in $Q^\beta H^l(M;\C)$ only if
\[
                    2c(\beta)=i+j-l,\qquad 0\le l\le2n .
\]
Thus only finitely many $\beta$ occur in such a product.
The same argument applies to the unit, of degree zero.
It follows that $\Phi_0(H\otimes_\C\C[E])$ is a unital
$\C[E]$-subalgebra. Since it is a finite free module,
extending scalars to $\Lambda$ gives the completed algebra
of Theorem~\ref{thm:fil}.
\end{proof}

\subsection{Characters and specialization}

The boundary components can be weighted independently at
a transverse contact. At a collision some of this contact
can pass to a curve class. The combination preserved by the
collision is precisely the boundary degree vector.

\begin{proposition}[Weighting the boundary components]\label{prop:boundary-characters}
For $\ba=(a_i)\in(\C^\times)^r$ set
\[
 \chi_{\ba}(\beta)=\prod_i a_i^{D_i\cdot\beta},\qquad
 \theta_{\ba}(Q^\beta)=\chi_{\ba}(\beta)Q^\beta .
\]
Give a transverse contact with $D_i$ the additional factor
$a_i$ and transport the insertions and the evaluation lifts
as below. The resulting algebra is the base change of the
canonical algebra by the continuous graded automorphism
$\theta_{\ba}$ of $\Lambda$. In the transported frames the
dependence on $\ba$ factors through $\chi_{\ba}$.
\end{proposition}
\begin{proof}
On each locus of fixed total boundary degree vector
$\rho=\sum_x(v_x+d_D(\beta_x))$, multiply by
$\ba^\rho=\prod_i a_i^{\rho_i}$. Negative entries are
allowed since $a_i\ne0$. By \eqref{eq:transport} and
Lemma~\ref{lem:wedge} this vector is locally constant.
It adds on separated blocks. Thus the scaling intertwines
the extension equations for the boundary system, the radial
boundary and incidence.

A transverse contact with $D_i$ at pole loss zero has vector $e_i$
and acquires the factor $a_i$. Adding a label $\lambda$
changes the vector by $d_D(\lambda)$ and contributes the
factor $\chi_{\ba}(\lambda)$. The scaling is therefore
$\theta_{\ba}$-semilinear for scalar translations. In
\eqref{eq:insweight} it replaces $t$ by $\theta_{\ba}(t)$
in the weighted principal construction and takes the
evaluation lifts to the corresponding weighted lifts.

In these frames the two incidence matrices are related by
$\theta_{\ba}$. This automorphism commutes with $E_A$,
preserves regularity in $z$ and acts trivially at curve
class zero. By uniqueness in Lemma~\ref{lem:normalized} it
carries the normalized lifts to the normalized lifts, hence
transports the mirror map and its inverse. In particular it
transports the canonical parameter.
\end{proof}

\begin{corollary}[Specialization of the polynomial form]\label{cor:coef-specialization}
For $M$ Fano the polynomial form
$\LH^*(M,D,A;\C[E])$ admits the graded specialization
\[
  \C[E]\to\C[T]\subset S=\C[T,T^{-1}],\qquad
  Q^\beta\mapsto\chi_{\ba}(\beta)T^{c(\beta)},\qquad |T|=2 .
\]
Under Conjecture~\ref{conj:main} the specialization at
$\ba=(1,\ldots,1)$ gives the one-variable small quantum algebra,
independent of $D,A$ up to isomorphism. For arbitrary $M$
there is a continuous specialization to $\C\llbracket s\rrbracket$ by
$Q^\beta\mapsto\chi_{\ba}(\beta)s^{d(\beta)}$, preserving
at least parity.
\end{corollary}
\begin{proof}
For $M$ Fano, $c(\beta)$ is a nonnegative integer and
$|Q^\beta|=2c(\beta)$, so the first substitution is graded.
If the comparison of Conjecture~\ref{conj:main} holds, apply
the fixed-degree argument of Theorem~\ref{thm:pos} to this
graded map and its inverse on a basis of ordinary classes.
Both maps restrict to the polynomial forms. Extending scalars
at unit boundary coefficients thus gives the one-variable
quantum algebra.

For arbitrary $M$ the coefficient of $s^m$ involves only
the finitely many $\beta$ with $d(\beta)=m$. This substitution
sends pole loss at least $e$ into $(s^e)$, proving continuity.
The distinction between the two coefficient rings is essential.
For $\beta\ne0$ the element $1-Q^\beta$ is invertible in
$\Lambda$, so $Q^\beta\mapsto1$ cannot be defined there.
\end{proof}

For $D\in|-K_M|$ and $A=kD$ we have
$c(\beta)=\sum_i D_i\cdot\beta$. Thus, after inverting $T$,
the first substitution in Corollary~\ref{cor:coef-specialization}
factors through \eqref{eq:boundary-torus} by $q_i=a_iT$.
We next use this coefficient torus to study the critical
equations for all boundary coefficients at once.

\part{Loop mirrors and mirror certificates}\label{part:mirror}
\section{The loop mirror of a Fano pair}\label{sec:LG}

Let $M$ be a smooth Fano variety of dimension $n$ and let
$D=D_1+\cdots+D_r\in|-K_M|$ be a reduced simple normal crossings
divisor. Write $X=M\setminus D$. Fix a rational volume form
$\Omega$ with $\operatorname{div}_M\Omega=-D$ and an integer
$k>0$ for which $A=kD$ is very ample. Thus $k_i=k$ for every $i$,
$d(\beta)=k c(\beta)$ and $c(\beta)=D\cdot\beta$. By
Theorem~\ref{thm:pos} we may use the principal boundary system
$b(0)$.

Two features of this choice of boundary will be important.
First, $\Omega$ gives every contact locus a fundamental class
of degree zero in the loop cohomology of $X$. Secondly, a simple
contact with \emph{any} component of $D$ uses exactly $k$ pole
marks. We shall see how the corresponding $r$ classes enter
the same differential in Theorem~\ref{thm:height}. The hypotheses
that $D$ is maximal and that the loop mirror of $X$ is smooth
will first be used in Section~\ref{sec:jac}.

\subsection{Functions on the loop mirror of \texorpdfstring{$X$}{X}}
Use the embedding $g:X\hookrightarrow\A^N$ of
Definition~\ref{def:poles}. The pole stage $F_m\sL X$ consists
of loops $\gamma$ for which each $w^m g_\nu(\gamma)$ is regular
at $0$. Write $B_{\Omega,m}$ for its loop complex with the
volume grading and put
\[
 B_\Omega=\operatorname*{colim}_{m\ge0}B_{\Omega,m},\qquad
 L=H^*(B_\Omega)=\LH_\Omega^*(X;\C),\qquad A_X=L^0 .
\]
The transition maps are the proper traces for the closed pole
inclusions \cite[Definitions~3.6, 3.18 and 4.1]{LM}. In
particular $B_{\Omega,m}$ uses all loops of pole bound $m$.
The complex $B_m^{\rm num}$ of Definition~\ref{def:index}
also records a curve class.

For $v\in\N^r$ let $I(v)=\{i:v_i>0\}$ and set
\[
 D_I^\circ=\left(\bigcap_{i\in I}D_i\right)
                    \setminus\bigcup_{j\notin I}D_j,
 \qquad D_\varnothing^\circ=X.
\]
A nonzero contact label $p=(v,C)$ consists of $v\ne0$ and a
connected component $C$ of $D_{I(v)}^\circ$. The corresponding
contact locus consists of loops whose extended arc has center
in $C$ and contact vector $v$. Write $v(p)=v$. For the label
$0$ take the arcs in $X$ and put $v(0)=0$. We use $e_i$ for
both the $i$-th coordinate vector and the label of simple contact
with $D_i$. The labels occurring at bound $m$ are exactly those
with $k|v(p)|\le m$ by Lemma~\ref{lem:separate-marks}.

\begin{lemma}[Volume index and cohomology of a pole stage]\label{lem:affine-amplitude}
On a finite factor retaining the contact conditions, the volume
index at fixed positions equals the complex dimension of the
corresponding exact contact locus. In particular
\[
 H^j(B_{\Omega,m})=L^j=0\qquad(j\notin[0,2n]).
\]
The normalized fundamental classes $\vartheta_p$ of the contact
closures form a basis of $H^0(B_{\Omega,m})$ for the labels at
bound $m$. They are compatible with the pole inclusions and give
the loop theta basis of $A_X$, with $\vartheta_0=1$.
\end{lemma}
\begin{proof}
Choose a cotangent frame $e$ regular on each extended arc.
For the lattice of a finite presentation $\pi$,
Lemma~\ref{lem:index} gives
\[
 [L_\pi:L_e]=d_{\mathbf v}+\sum_x |v_x|,\qquad
 \ord_q(\Omega/h_e)=-\sum_x |v_x| .
\]
Here the second formula uses the norm of $\Omega$ in the determinant line. Indeed each branch through the center contributes the
negative of its contact order. Thus $\delta(\Omega)=d_{\mathbf v}$,
where the dimensions exclude the positions. The lattice argument
of Lemma~\ref{lem:index} applies before adjoining curve labels,
so this index is locally constant in families.

At a single point filter $F_m\sL X$ by its finitely many pole
bounds. On each successive difference the normalized complex
computes ordinary cohomology on the exact contact loci, since
the shift in \cite[(6)]{LM} is zero. Over $C\subset D_I^\circ$
the nonzero leading normal coefficients give a product over $C$
of the punctured normal line bundles for $i\in I$. The remaining
jet coordinates give affine fibers. Retraction in each punctured
line gives a torus bundle of real dimension
$2(n-|I|)+|I|\le 2n$. For contact zero one obtains the cohomology
of $X$. Localization at each pole bound, followed by exactness
of filtered colimits, gives the two vanishing assertions.

By \cite[Theorems~1.5--1.6, Proposition~15.4 and (158)--(159)]{LM}
the closure classes lift the degree-zero contact symbols. Each
has coefficient one on its dense contact locus. On a common
refinement a closed pole inclusion carries the same closure,
with this multiplicity, into the next stage. This proves the
basis assertion and its compatibility.
\end{proof}

\begin{definition}[The loop mirror of $(M,D)$]\label{def:compact-LG}
The \emph{loop mirror} of $(M,D)$ is the
Landau--Ginzburg model
\[
 \left(Y,\ W_D=\sum_i\vartheta_i\right),\qquad
 Y=\Spec A_X,\qquad \vartheta_i=\vartheta_{e_i}.
\]
Thus the loop mirror of $(M,D)$ is obtained by equipping the
loop mirror $Y$ of $X$ with the \emph{loop potential} $W_D$
determined by the boundary. The \emph{loop mirror of $(M,D)$ with
boundary coefficients} is the family over $\mathbb T_D=\Spec R_D$
given by
\[
 \left(Y\times\mathbb T_D,\quad
        \mathcal W_D=\sum_{i=1}^r q_i\vartheta_i\right).
\]
Here $R_D$ is as in \eqref{eq:boundary-torus}. We call $\mathcal W_D$
the \emph{weighted loop potential}. Its critical scheme is relative
to $\mathbb T_D$, so we differentiate only in the $Y$ directions.
\end{definition}

The ring of functions on $Y$ is the fusion algebra in degree
zero. Its multiplication includes the terms of lower contact
in each product of theta functions. The compactification specifies
which functions enter $W_D$.

\subsection{Height and pole loss}
At a distinct marked point $x$ write $m_x$ for the number of pole
marks there and $v_x$ for the contact vector of the extended arc.
For a curve label $\beta_x$ satisfying \eqref{eq:sheet} put
\begin{equation}\label{eq:two-numbers}
 h_x=m_x/k=|v_x|+c(\beta_x),\qquad b_x=h_x-|v_x|=c(\beta_x).
\end{equation}
Thus the \emph{height} $h=\sum_xh_x$ counts the pole marks in
units of $k$ and $b=\sum_xb_x=h-\sum_x|v_x|$ is the pole loss
in the same units. We distinguish the integer $h$ from the pole
polynomial $h(w)$. Translation by $Q^\lambda$ adds $c(\lambda)$
to both integers. Under specialization the height stays fixed,
whereas $b$ increases by $c(\alpha)$ for total exceptional
class $\alpha$ by Lemma~\ref{lem:wedge}.

To keep track of the two effects of a translation, write
\begin{equation}\label{eq:aux-ring}
 S=\C[a_1^{\pm1},\ldots,a_{r-1}^{\pm1}],\quad a_r=1,\quad
 T=q_r,\quad q_i=a_iT,\quad R_D=S[T,T^{-1}].
\end{equation}
Here $a_i=q_i/q_r$ are coefficient variables, independent of
the positions of evaluation marks. The ring $S$ is concentrated
in degree zero, $|T|=2$ and $(R_D)_p=S T^p$. In the coefficient
formulas we use $\nu(\lambda)=(D_i\cdot\lambda)_i$ as in
\eqref{eq:boundary-torus}, the vector denoted by $d_D(\lambda)$
in Part~\ref{part:construction}. Set
$\ba^\rho=\prod_i a_i^{\rho_i}$ for $\rho\in\Z^r$. We have
\[
 \C[E]\longrightarrow S[T]\longrightarrow R_D,\qquad
 Q^\lambda\longmapsto\ba^{\nu(\lambda)}T^{c(\lambda)},
\]
since $\sum_i \nu_i(\lambda)=c(\lambda)\ge0$. Individual
entries of $\nu(\lambda)$ may be negative.

We shall construct a pointed complex $\mathcal U$ over $S$ on
which $T$ acts by increasing the pole bound by $k$. Filtering it
by $b$ will give a copy of $H=H^*(M;\C)$ over $S$ in each
successive quotient, shifted by twice the filtration index.
This will identify its cohomology with the loop cohomology of $(M,D,A)$ over
$S[T]$. Filtering the same complex by $h$ will give the affine
pole stages $B_{\Omega,kh}$ with a shift by $2h$. After inverting $T$, the cohomology of each height quotient will be a shifted copy of $L\otimes S$.

\section{Forgetting numerical curve classes}\label{sec:aux}
The two filtrations require a change of spaces. At height $h$
we want the entire pole stage $F_{kh}\sL X$ at a single marked
point. A loop of that stage need not admit a curve label, and
distinct labels on a loop may have the same boundary degrees.
We first give the spaces on which we can forget the labels,
then construct a weighted proper trace to their complexes.

\subsection{The auxiliary collision families}
In the position space $\A^I\times\A^J$ of
Definition~\ref{def:poles} let $V_{I;J}$ be the reduced closed
locus where $k\mid m_x$ for every distinct marked point $x$.
If $|I|=kh$, this is the union over all partitions of $I$ into
$h$ subsets of size $k$ of the corresponding partial diagonals
in $\A^I$, times $\A^J$. On each such diagonal the positions
$w_i$ within each subset agree. Positions of different subsets
may also agree. A point of the union carries no choice of partition.
If $k\nmid |I|$, the locus is empty.

Define the auxiliary family and its projection from the
curve-labelled family by
\[
 \overline{\sZ}_{I;J}=\sZ_{I;J}|_{V_{I;J}},\qquad
 \pi:\sZ^{\rm num}_{I;J}\longrightarrow\overline{\sZ}_{I;J}.
\]
The projection forgets $(\beta_x)_x$. It factors through this
restriction by \eqref{eq:two-numbers}. On $\overline{\sZ}_{I;J}$
we still have $h_x=m_x/k$ and $b_x=h_x-|v_x|\ge0$, even when
no effective class has anticanonical degree $b_x$.

\emph{A loop outside the image of $\pi$.}
Take $M=\PP^1$, $D=\{0\}+\{\infty\}$ and $k=1$. Fix one pole
mark and one evaluation mark, both at $w=0$. The constant loop
$\gamma(w)=1$ belongs to $F_1\sL\mathbb G_m$. It has contact
zero and $h=b=1$. A lift would have to satisfy
$1=D\cdot\beta=2\deg\beta$. Thus even on a single fiber the
image of $\pi$ can be strictly smaller than the auxiliary family.

\begin{lemma}[Index and pole loss on the auxiliary family]\label{lem:aux-space}
On $\overline{\sZ}_{I;J}$ the index
$\bar\delta=\delta(\Omega)+h$ satisfies the refinement, position
pullback and separation rules of Lemma~\ref{lem:index}.
The projection $\pi$ is proper on retained finite factors and
$\pi^*\bar\delta=\delta$. The conditions $b\ge e$ are closed.
Both $h$ and $b$ add on separated products.
\end{lemma}
\begin{proof}
Retain the position coordinates in the finite presentations of
Proposition~\ref{prop:finite-charts}. Restriction to $V_{I;J}$
leaves the omitted coordinates unchanged. On a separation open
each distinct marked point belongs to a single block, so both
the divisibility conditions and the integers $h,b$ are computed
block by block. Lemma~\ref{lem:affine-amplitude} gives
$\bar\delta=d_{\mathbf v}+h$. This expression has the stated
comparison rules and pulls back to \eqref{eq:index} by
\eqref{eq:two-numbers}. Properness follows from
Lemma~\ref{lem:finite} since $V_{I;J}$ is closed.

For closedness of the pole loss condition one must also consider
points outside the image of $\pi$. The contact conditions make
$b$ constructible on each retained factor. On a trait,
Lemma~\ref{lem:wedge}, summed over all boundary components and
all groups of coalescing points, gives
\[
 b_{\rm sp}-b_{\rm gen}
   =\sum_x|v_x^{\rm gen}|-\sum_y|v_y^{\rm sp}|=D\cdot\alpha .
\]
Here $\alpha$ is the total effective exceptional class. Since
$D$ is ample, this is nonnegative and can vanish only if
$\alpha=0$. The curve criterion for constructible sets proves
closedness of $\{b\ge e\}$.
\end{proof}

We use Definition~\ref{def:chains} with index $\bar\delta$,
taking invariants for the permutations of the pole marks.
At one point we divide the ordered value of weight $m$ by $m!$
as in Proposition~\ref{prop:root-action}. We extend scalars to
$S$ at every finite stage before taking inverse limits.

\subsection{The weighted trace}
On $\sZ^{\rm num}_{I;J}$ the total boundary degree vector
$\rho=\sum_x(v_x+\nu(\beta_x))$ is locally constant by
Lemma~\ref{lem:finite}. Write $\pi_\rho$ for the restriction of
$\pi$ to the open and closed subset with vector $\rho$. On each
family and each open in the separation prescriptions define
\begin{equation}\label{eq:weighted-trace}
 \mathcal P_{\ba}(u)=\sum_\rho\ba^\rho(\pi_\rho)_*(u|_\rho),
 \qquad \ba^\rho=\prod_i a_i^{\rho_i}.
\end{equation}
Only finitely many vectors occur at a fixed weight by
Lemma~\ref{lem:bounded-degree}. The equality of indices in
Lemma~\ref{lem:aux-space} makes this a map of degree zero.

\begin{proposition}[Weighted proper trace]\label{prop:aux-trace}
The traces \eqref{eq:weighted-trace} carry the principal
boundary system $b(0)$ to a boundary system $\bar b_{\ba}$ on
the auxiliary families. Write $\mathcal U=\sR_{\bar b_{\ba}}$
for its pointed complex at $0$. They induce maps
\[
 \mathcal P_{\ba}:\sC_0\longrightarrow\mathcal U,\qquad
 \bar F_{\ba}:H\otimes S\longrightarrow\mathcal U,\quad
 \bar F_{\ba}(u)=\mathcal P_{\ba}(F_0(u))\quad(u\in H).
\]
Here the second map is extended $S$-linearly. The first map
preserves height and pole loss and intertwines the collision
products. Reserving $k$ pole marks at zero defines a translation
$T$ on $\mathcal U$ of degree two, bilinear for the product in
the sense that $T\mu(x,y)=\mu(Tx,y)=\mu(x,Ty)$. We have
\[
 \mathcal P_{\ba}(Q^\lambda x)=
 \ba^{\nu(\lambda)}T^{c(\lambda)}\mathcal P_{\ba}(x).
\]
\end{proposition}
\begin{proof}
\emph{Separation.}
Over the separation open for a partition $\sigma$, the projection
$\pi$ is the restriction of the product of the projections
$\pi_B$ for $B\in\sigma$. A choice of boundary degree vectors
$\rho_B$ on the factors has total vector $\sum_B\rho_B$ and
multiplier $\prod_B\ba^{\rho_B}$. Summing over these choices
gives
\[
 \mathcal P_{\ba}\left(\left.\boxtimes_{B\in\sigma}u_B
                       \right|_{U_\sigma}\right)
   =\left.\boxtimes_{B\in\sigma}\mathcal P_{\ba}(u_B)
                       \right|_{U_\sigma}.
\]
This equality also supplies the comparisons on refinements of
partitions. On compactly supported cochains the dual construction
pulls back along $\pi$ and multiplies by the locally constant
weight. In any sequence of refinements the resulting pullback
and the product of weights are those for the final blocks. The
comparisons therefore agree before taking derived sections.
They respect permutations and closed supports. Restriction in
the positions gives Cartesian squares, and smooth base change
gives the same maps on refinements of finite presentations.

\emph{The pointed complex and its product.}
Lemma~\ref{lem:prescriptions} now applies to the diagrams on
flags of partitions. The empty value is unchanged, giving
$\bar b_{\ba}$ and the map of pointed complexes. On the principal
graph the projection formula allows one to cap with the
evaluation cochain before applying the composite proper trace.
This gives $\bar F_{\ba}$. The equality of heights and the
identity $\pi^*b=\ell/k$ give the filtered maps.
For multiplication use the assignment opens of
Lemma~\ref{lem:pack}. On an intersection, partition the pole
marks by the tuples of their assignments. The separated product
calculation applies to every block, including those with no
evaluation mark. The resulting map of localization triangles
commutes with the inward boundary in \eqref{eq:radial}.

\emph{Translation by $T$.}
For a set $K$ of $k$ output pole marks define $\iota_K$ by
placing these marks at $0$ and multiplying the tuple $F$ in
\eqref{eq:F} by $w^k$. The evaluation mark at $0$ makes the old
and new completion ideals cofinal. The equations $w_i=0$ for
$i\in K$ and $w^k\mid F_\nu$ for all output coordinates describe
the image. Division by $w^k$ is inverse there. Thus $\iota_K$
is closed on retained factors by
Proposition~\ref{prop:finite-charts}. It increases $\bar\delta$,
$h$ and $b$ by one. On ordered values put
\[
                    T=k!\sum_{|K|=k}(\iota_K)_* .
\]
In a flag with nonempty inverse image all marks of $K$ belong
to the distinguished block. Delete them throughout the flag,
using the identity comparison for repeated partitions, as in
\eqref{eq:dummy}. This gives compatibility with the prescriptions.
For two evaluation marks we can make the same construction at
either position $y$, using $(w-y)^k$. The deletion commutes with
assignments, and both choices specialize to the same map at the
collision. Naturality of the boundary gives bilinearity.

For $l$ translations, a fixed union of $kl$ reserved marks
occurs with multiplier
\[
               (k!)^l\,\frac{(kl)!}{(k!)^l}=(kl)! .
\]
For $l=c(\lambda)$ this is exactly the multiplier in
\eqref{eq:dummy}, since $d(\lambda)=kl$. Forgetting the curve
label in that formula leaves the same map of cleared tuples.
Adding $\lambda$ changes the boundary degree vector by
$\nu(\lambda)$, giving the indicated factor $\ba^{\nu(\lambda)}$.
The same count for any ordered list of disjoint subsets proves
compatibility on all truncations and hence on the inverse limit.
\end{proof}

\subsection{The loss filtration and the change of coefficients}
Let $\mathcal U_{\le N}$ denote the pointed construction
\eqref{eq:ind} through height $N$, i.e.\ through weight $kN$.
Intermediate weights add nothing since their auxiliary families
are empty. Put $\mathcal U_{\le N}=0$ for $N<0$ and
$\mathcal U=\holim_N\mathcal U_{\le N}$. For $e\ge0$ use
$\bar G^e$ for the subcomplex with closed support $b\ge e$,
on both terms of the restriction in \eqref{eq:ind}. On a
separation open the support condition on the distinguished
block implies the total support condition. Thus
Definition~\ref{def:rootfil} applies by Lemma~\ref{lem:aux-space},
and products add support bounds as in
Proposition~\ref{prop:filtered-radial}. Write $\bar K_{\le N}$
for the pointed complex on the open $b=0$. Localization gives
$\bar K_{\le N}\simeq\gr_{\bar G}^0\mathcal U_{\le N}$.

\begin{lemma}[Translation on the pole loss quotients]\label{lem:aux-loss}
For $e\ge0$, translation induces an equivalence
\[
    T^e\bar K_{\le N-e}\ \xrightarrow{\ \sim\ }\
                  \gr_{\bar G}^{e}\mathcal U_{\le N}.
\]
Here $T^e\bar K_{\le N-e}=\bar K_{\le N-e}[-2e]$.
Evaluation induces a quasi-isomorphism
$H\otimes S\to\bar K=\holim_N\bar K_{\le N}$.
\end{lemma}
\begin{proof}
\emph{Translation on successive quotients.}
Since $T$ raises both $b$ and $h$ by one, $T^e$ induces the
displayed map. We compare the fibers of its two sides under
truncation from $N$ to $N-1$. For $N<e$ both complexes vanish.
For $N\ge e$, take the cofiber of the supports $b\ge e+1$
inside $b\ge e$ in \eqref{eq:ind}. Finite limits commute with
cofibers. By localization the new fiber on the right is supported
where all $kN$ pole marks are at $0$ and $b=e$. Its possible
contact vectors satisfy $|v|=N-e$. At fixed $b$ the exceptional
increment is zero by ampleness, so the contact formula of
Lemma~\ref{lem:wedge} prevents specialization between distinct
such vectors.

For each $v$ the common factor of the cleared tuple has order
$kN-k|v|=ke$. Division by $w^{ke}$ identifies this contact
locus with the one at height $N-e$ and pole loss zero. This
also covers $N=e$, when the latter consists of arcs in $X$.
The two indices differ by $e$ and the scalar in the divided
convention is
\[
             \binom{kN}{ke}\frac{(ke)!(kN-ke)!}{(kN)!}=1 .
\]
Thus the map on the new fibers is an equivalence. Induction
proves the assertion for all $N$.

\emph{Evaluation at pole loss zero.}
On $b=0$ every loop admits the unique label $\beta_x=0$ at
every marked point. The projection there is a proper bijection
on finite factors and hence a homeomorphism. The total contact
vector $\sum_xv_x$ is locally constant there. Multiplying by
$\ba^{\sum_xv_x}$ is invertible, and additivity on separated
products identifies the unweighted prescriptions with the
weighted ones, including evaluation. We obtain
\[
              \bar K_{\le N}\simeq K_{\le kN}\otimes_\C S,
\]
where $K_{\le kN}$ is the truncation by weight in
Section~\ref{sec:classical}.

At height $h$ the new fiber of $\bar K_{\le h}$ has cohomology
in degrees at least $2h$ by smoothness of the exact contact loci
and the index formula. Thus in each fixed degree the truncation
maps on cohomology are eventually isomorphisms, also after
tensoring with $S$. The Milnor exact sequence computes the
cohomology of the limit from the stabilized groups. Apply
Proposition~\ref{prop:class-eval} to conclude.
\end{proof}

\begin{proposition}[Polynomial scalar extension]\label{prop:aux-coeff}
The weighted trace induces an isomorphism of graded algebras
\begin{equation}\label{eq:aux-coeff}
 \LH^*(M,D,A;S[T])\ \xrightarrow{\ \sim\ }\
            \bigoplus_j H^j(\mathcal U),
 \qquad Q^\lambda\longmapsto\ba^{\nu(\lambda)}T^{c(\lambda)}
 \quad\text{on coefficients}.
\end{equation}
\end{proposition}
\begin{proof}
We first compute the right hand side as an $S[T]$-module.
The filtration $\bar G$ is complete, since
$\bar G^{N+1}\mathcal U_{\le N}=0$ and the two inverse limits
over $e$ and $N$ commute. Explicitly, the limit over $e$ of
$\mathcal U_{\le N}/\bar G^e$ recovers $\mathcal U_{\le N}$
for each $N$. Consider the filtered map
\[
 \begin{aligned}
 \prod_{e\ge0}(H\otimes S)[-2e]&\longrightarrow\mathcal U,\\
 \sum_{e\ge0}u_eT^e&\longmapsto\sum_{e\ge0} T^e\bar F_{\ba}(u_e).
 \end{aligned}
\]
Through height $N$ only $e\le N$ contributes. The source has
the $T$-adic filtration, and the map on its $e$-th graded piece
is evaluation on $b=0$ followed by the translation of
Lemma~\ref{lem:aux-loss}. It is therefore an equivalence on
each graded piece, hence on every finite filtration quotient by
induction and on the inverse limit by completeness.

The differential of the source is zero. In degree $j$ its
summand with index $e$ can contribute only for
$0\le j-2e\le 2n$. Taking the direct sum of homogeneous
cohomology groups consequently gives $(H\otimes S)[T]$ as
a module, with basis the images under $\bar F_{\ba}$ of a
homogeneous basis of $H$.

On the left of \eqref{eq:aux-coeff}, Theorems~\ref{thm:fil}
and~\ref{thm:pos} give the corresponding basis $\Phi_0(u)$.
Proposition~\ref{prop:aux-trace} gives a map on this scalar
extension, sends each $\Phi_0(u)$ to $[\bar F_{\ba}(u)]$ and
preserves multiplication. The resulting bijective algebra map
also preserves the unit.
\end{proof}

The comparison uses the pole loss filtration \emph{before}
taking height quotients. In particular it needs no flatness of
$\C[E]\to S[T]$. An identification of the individual height
quotients by forgetting curve labels would already encounter
the missing arcs in the example of $\PP^1$.
\section{The height spectral sequence}\label{sec:ht}
At height $p$ the auxiliary family permits every pole loss
$0\le b\le p$ compatible with the contacts. The new fiber of
the pointed construction therefore sees a whole affine pole
stage. We compute the product of these fibers and the transition
maps needed to invert $T$.

\begin{proposition}[The height quotients]\label{prop:height-gr}
Let $F^p\mathcal U=\fib(\mathcal U\to\mathcal U_{\le p-1})$,
so that $F^p\mathcal U=\mathcal U$ for $p\le0$. For $p\ge0$,
\[
 \gr_F^p\mathcal U\simeq B_{\Omega,kp}[-2p]\otimes S,\qquad
 H^j(F^p\mathcal U)=0\quad(j<2p).
\]
The product of the quotients of heights $p,p'$ is affine fusion
at bounds $kp,kp'$. Translation by $T$ from height $p$ to
$p+1$ is the pole inclusion from $kp$ to $k(p+1)$ with these
shifts.
\end{proposition}
\begin{proof}
The fiber of $\mathcal U_{\le p}\to\mathcal U_{\le p-1}$
computes $\gr_F^p\mathcal U$. As in \eqref{eq:plane}, it is
the complex on the closed locus where all $kp$ pole marks are
at the evaluation mark $0$. The divisibility condition holds
automatically. The completion is along $w^{kp+1}$ and hence
is the usual completion along $w$. The bound on the loop is
$kp$ and $\bar\delta-\delta(\Omega)=p$. This proves the
description of the quotient, including $p=0$.

By Lemma~\ref{lem:affine-amplitude} every finite interval
$F^p\mathcal U/F^{N+1}\mathcal U$, $N\ge p$, has vanishing
cohomology in degrees below $2p$, by induction on its length.
For $j<2p$ this applies to both $j$ and $j-1$, so the Milnor
sequence gives the same vanishing on $F^p\mathcal U$.

For the product put the two evaluation marks at $0,s$.
On $s\ne0$, in the least possible output height $p+p'$, all
pole marks must belong to these two points by the assignment
argument of Proposition~\ref{prop:filtered-radial}. The
assignments have disjoint supports and their divided multiplier is
\[
       \binom{k(p+p')}{kp}\frac{(kp)!(kp')!}{(k(p+p'))!}=1 .
\]
For a given assignment the pole polynomial is
$w^{kp}(w-s)^{kp'}$. The completion polynomial
$w^{kp+1}(w-s)^{kp'+1}$ and $w(w-s)$ divide powers of each
other over the entire $s$-line. Hence restriction to this
assignment gives exactly the two-point collision family of
bounds $kp,kp'$, with output bound $k(p+p')$ at $s=0$.
The index shift $p+p'$ is the sum of the input shifts. Taking
the boundary of the inward ray as in \eqref{eq:radial} gives
affine fusion \cite[Definition~10.4 and Proposition~10.5]{LM}.
Indeed translation by $-s/2$ takes the two positions to
$(-s/2,s/2)$ and fixes the central fiber. In the symmetric
parameter of \cite[Definition~10.4]{LM} the ray is then negative.
Both inward rays represent the same Borel--Moore class on the
punctured line, by rotation, with the input coordinates centered
at the two moving points.
For $T$, multiplying the cleared tuple by $w^k$ keeps the loop
fixed and increases the pole bound by $k$. The same divided
count gives scalar one, as asserted.
\end{proof}

\begin{proposition}[Localization and convergence]\label{prop:ht-limit}
There is a strongly convergent multiplicative spectral sequence
with first page and abutment as in Theorem~\ref{thm:height}.
\end{proposition}
\begin{proof}
\emph{Localization and its filtration.}
For $p\in\Z$ put
\[
 \mathcal U_{\rm loc}=\operatorname*{colim}_{l\ge0}T^{-l}\mathcal U,
 \qquad
 F^p\mathcal U_{\rm loc}=\operatorname*{colim}_{l\ge0}
                  T^{-l}F^{p+l}\mathcal U.
\]
Here $T^{-l}$ lowers cohomological degree by $2l$. The
transition $T^{-l}x\mapsto T^{-l-1}(Tx)$ preserves both total
degree and localized height. By exactness of filtered colimits
and \eqref{eq:aux-coeff}, the direct sum of the homogeneous
cohomology groups of $\mathcal U_{\rm loc}$ is
$\LH^*(M,D,A;R_D)$.

The triangles
\[
 F^{p+1}\mathcal U_{\rm loc}\longrightarrow F^p\mathcal U_{\rm loc}
   \longrightarrow \gr_F^p\mathcal U_{\rm loc}
   \xrightarrow{\partial} F^{p+1}\mathcal U_{\rm loc}[1]
\]
give the exact couple, with $E_1^{p,j}=H^j(\gr_F^p\mathcal U_{\rm loc})$.
For each $p$ we may start the colimit at $l=\max(0,-p)$. By
Proposition~\ref{prop:height-gr} we have
\[
 \gr_F^p\mathcal U_{\rm loc}\simeq
 \left(\operatorname*{colim}_{l\ge\max(0,-p)}
           B_{\Omega,k(p+l)}\right)[-2p]\otimes S
 \simeq B_\Omega[-2p]\otimes S .
\]
Indeed the transitions are the pole inclusions and the bounds
$k(p+l)$ are cofinal. Writing $T^p$ for the shift identifies
$E_1^{p,j}$ with $L^{j-2p}\otimes S T^p$. In particular each
element on the first page can be represented at a finite pole
bound.

\emph{Products.}
Use $\mu(T^{-l}x,T^{-l'}y)=T^{-l-l'}\mu(x,y)$. The support
calculation of Proposition~\ref{prop:filtered-radial} puts the
result in $F^{p+p'}$ for inputs in $F^p,F^{p'}$. The deletion
of reserved pole marks in Proposition~\ref{prop:aux-trace}
commutes with restrictions to all height intervals, so the
pairings pass to the colimits in both variables. On the first
page we obtain fusion by Proposition~\ref{prop:height-gr}.
The boundary of an exterior product on the localization
triangles gives the Leibniz rule with sign $(-1)^j$ on the
second term for first input of total degree $j$. Associativity
and graded commutativity pass from the first page to each
subsequent page by taking cohomology. On the abutment these
properties follow from \eqref{eq:aux-coeff}.

\emph{Convergence.}
Every representative $T^{-l}x$ belongs to $F^{-l}$, so the
filtration is exhaustive. For the upper end,
Proposition~\ref{prop:height-gr} gives
$H^j(F^p\mathcal U_{\rm loc})=0$ for $j<2p$ by passage to the
colimit. For the lower end the quotient at $p$ has cohomology
only in $[2p,2p+2n]$ by Lemma~\ref{lem:affine-amplitude}. Thus
\[
 H^j(F^{p+1}\mathcal U_{\rm loc})\longrightarrow
 H^j(F^p\mathcal U_{\rm loc})
 \quad\text{is an isomorphism if }j-1>2p+2n .
\]
By exhaustiveness the stable value is $H^j(\mathcal U_{\rm loc})$.
For any fixed $j$ choose bounds valid simultaneously in degrees
$j-1,j,j+1$. Beyond them the exact couple has stabilized on both
ends, and all layers contributing to degree $j$ or to its incoming
and outgoing differentials lie in a finite interval. The
finite-filtration convergence theorem on these intervals gives
strong convergence with the asserted product.
\end{proof}

\section{The first differential}\label{sec:first}
The boundary used for multiplication takes an inward ray in
the separation parameter. The boundary relating two consecutive
heights takes the whole punctured complex line. We first identify
the two inputs for this second boundary. Dilation of the source
then relates the two operations. This extends the computation
of Lemma~\ref{lem:koszul} to arbitrary pole loss.

\subsection{A single moving block of pole marks}
For $P,Q\ge0$ use the affine collision family over the $s$-line
with pole polynomial $(w-s)^P w^Q$ and completion along
$w(w-s)$. For $s\ne0$ the input of bound $P$ is at $s$ with
coordinate $w-s$, and the input of bound $Q$ is at $0$ with
coordinate $w$. At $s=0$ the output has bound $P+Q$ and
coordinate $w$. Use the volume index on the loop directions.
The splitting over $\mathbb G_m=\A^1\setminus\{0\}$ identifies
the boundary of \eqref{eq:loc} with a map
\[
 \begin{aligned}
 \partial_{P,Q}:\;
 &H^d(\mathbb G_m;\C)\otimes H^a(B_{\Omega,P})
          \otimes H^b(B_{\Omega,Q})\\
 &\hspace{35mm}\longrightarrow H^{a+b+d-1}(B_{\Omega,P+Q}).
 \end{aligned}
\]
Indeed we cap the first input with the complex fundamental class
of $\mathbb G_m$, obtaining a Borel--Moore class of cohomological
degree $d-2$. The boundary raises degree by one. Throughout we
put the parameter first.

For $u\in H^a(B_{\Omega,P})$, $v\in H^b(B_{\Omega,Q})$ put
\[
        B_{P,Q}(u,v)=\partial_{P,Q}(1\otimes u\otimes v).
\]
Closed pole inclusions give maps of the localization triangles,
so these operations induce $B:L\otimes L\to L$ of degree $-1$.

\begin{lemma}[The contribution of one moving block]\label{lem:detach}
On the first page of Proposition~\ref{prop:ht-limit},
\[
       d_1(xT^p)=\sum_i a_i B(\vartheta_i,x)T^{p+1}
       \qquad(x\in L).
\]
\end{lemma}
\begin{proof}
Choose $l\ge0$ so that $h=p+l\ge0$ and $x$ is represented
at pole bound $kh$. Before localization we must compute
\[
 H^j(\gr_F^h\mathcal U)\longrightarrow
 H^{j+1}(\gr_F^{h+1}\mathcal U),\qquad j=|x|+2h ,
\]
for homogeneous $x$. It is the boundary for the interval of
heights $h,h+1$. By the pullback \eqref{eq:ind}, we apply the
prescription $p^*_{k(h+1)}$ of Definition~\ref{def:root} on
the punctured position space and then the localization boundary
to the origin. The input in the fiber of height $h$ is the
closed trace from the configuration with all $kh$ pole marks
at zero, with zero restriction to its complementary open.

\emph{Support of the prescription.}
On a separation open the block containing the distinguished
evaluation mark must contain at least $kh$ pole marks, since
the input vanishes on lower truncations. Each other block
contains at least $k$ pole marks by divisibility. Hence there
are precisely two blocks. The distinguished block has its $kh$
pole marks at zero. The other block has $k$ pole marks at a
single position $s\ne0$.

More explicitly, each set $K$ of $k$ detached marks gives the
line
\[
       w_i=s\quad(i\in K),\qquad w_i=0\quad(i\notin K).
\]
The punctured lines are closed and pairwise disjoint in the
punctured position space. On each the partition into these two
blocks is the only proper separating partition. Thus no longer
nondegenerate flag contributes to the supported prescription.
By naturality for closed traces we can take the boundary on each
line and then add the outputs at the common origin. The total
multiplier after division is
\[
             \binom{k(h+1)}{k}\frac{(kh)!\,k!}{(k(h+1))!}=1 .
\]

\emph{The input at $s$.}
Translate to the coordinate $w-s$ and separate the fundamental
class of the moving position. By Lemma~\ref{lem:principal}
the dense contact loci of the principal graph with $k$ pole
marks and no evaluation marks are the simple contacts $e_i$
with curve label zero. Each has multiplicity $k!$ before
division. The projection on each closure is proper, has degree
one on its dense locus and has image the corresponding contact
closure. On retained finite factors the frontier has smaller
dimension, so a top class there cannot change the proper trace.
This determines the trace also where the pole disappears.
The boundary degree vector on the closure is $e_i$. After
division and weighting, the input at $s$ is therefore
$\sum_i a_i\vartheta_i$ at bound $k$.

On the assigned line the completion polynomial
$(w-s)^k w^{kh+1}$ has cofinal powers with $w(w-s)$, including
at the origin. We obtain $B_{k,kh}(\sum_i a_i\vartheta_i,x)$
since the entire punctured $s$-line enters with its complex
orientation. The affine degree drops by one and the shift
increases by two. Multiplication by $T^{-l}$ and passage to the
colimit give the formula.
\end{proof}

\subsection{Dilation of the collision family}
Let $\eta_s\in H^1(\mathbb G_m;\C)$ integrate to one on
the counterclockwise circle. Denote affine fusion with bounds
$P,Q$ by $\mu_{P,Q}$. With the inward ray oriented to give
coefficient $+1$ at its endpoint we have
\begin{equation}\label{eq:eta-fusion}
      \partial_{P,Q}(\eta_s\otimes u\otimes v)=\mu_{P,Q}(u,v).
\end{equation}
In polar coordinates the complex orientation is given by
$\dd r\wedge\dd\arg s$. Capping with $\eta_s$ gives the inward
ray in Borel--Moore homology. Push the localization triangle of
the closed half-line to that of the $s$-line. Translation by
$-s/2$ identifies $(s,0)$ with $(s/2,-s/2)$ and is the identity
on the output. The change of parameter $s\mapsto s/2$ preserves
the oriented ray. Thus \cite[Definition~10.4, Proposition~10.5
and Lemma~10.9]{LM} give \eqref{eq:eta-fusion}, with the same
sign as in Lemma~\ref{lem:koszul}.

Recall that the BV operator $\Delta$ on $L$ is induced by
$\gamma(w)\mapsto\gamma(tw)$ as $t$ traverses the unit circle
counterclockwise. The following identity determines the boundary
with parameter class $1$ from the boundary with class $\eta_s$.

\begin{proposition}[Localization and rotation]\label{prop:rot}
For homogeneous $u,v$ we have
\[
 B(u,v)=\Delta(uv)-(\Delta u)v-(-1)^{|u|}u\Delta v.
\]
\end{proposition}
\begin{proof}
Work at bounds $P,Q$ throughout. Over the extra parameter
$t\in\mathbb G_m$, the substitution
\begin{equation}\label{eq:dilation}
       (t,s,\gamma(w))\longmapsto(t,s/t,\gamma(tw))
\end{equation}
is an isomorphism of the collision family preserving the closed
fiber and its complement. The pole factors change by units and
substitution by $w/t$ gives the inverse. In the centered coordinates
we have $tw-s=t(w-s/t)$ at the moving point, and the coordinate
$w$ at the fixed point becomes $tw$. Thus the two inputs rotate
simultaneously while $s$ goes to $s/t$.
At $s=0$ only the output rotates. These changes are isomorphisms
of families. They act on localization diagrams by
Lemma~\ref{lem:chains} and \cite[Proposition~12.4]{LM}, comparing
transported finite presentations on common refinements.

Take the exterior product of the localization triangle with the
oriented $t$-factor and remove its even dimension shift. Put
$\eta_t=\dd\arg(t)/(2\pi)$ in cohomology. On both the open and
closed terms the pullback by \eqref{eq:dilation} on a constant
input $z$ has K\"unneth decomposition
\[
                 1\otimes z+\eta_t\otimes D z.
\]
The constant component is obtained at $t=1$. For the closed
term $D=\Delta$ by \cite[Definition~12.5 and
Proposition~12.14(i), (131)]{LM}. For the open term order the
factors as $t,s,u,v$. On $z=u\otimes v$ the rotations alone give
\[
 D_{\rm in}z=\Delta u\otimes v+(-1)^{|u|}u\otimes\Delta v.
\]
Since $\eta_{s/t}=\eta_s-\eta_t$ and $\eta_t^2=0$, the open
term has coefficient
\[
 D_{\rm op}(\eta_s\otimes z)=-1\otimes z-\eta_s\otimes D_{\rm in}z.
\]
The second minus sign comes from moving $\eta_t$ past $\eta_s$.
The boundary on the product triangle is $1\otimes\partial_{P,Q}$,
of degree one. On a term with $\eta_t$ in the first factor it
therefore contributes one more minus sign. Comparing the
coefficients of $\eta_t$ in the naturality square gives
\[
          \partial_{P,Q}D_{\rm op}=-\Delta\partial_{P,Q}.
\]
Apply this equality to $\eta_s\otimes z$. By
\eqref{eq:eta-fusion} we obtain
\[
 B_{P,Q}(u,v)+\mu_{P,Q}(\Delta u,v)
       +(-1)^{|u|}\mu_{P,Q}(u,\Delta v)
       =\Delta\mu_{P,Q}(u,v).
\]
All terms are compatible with pole inclusions, giving the identity
on $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:height}]
For homogeneous $u$ the convention of
\cite[Definition~12.1, (125)]{LM} gives
$\{u,v\}=(-1)^{|u|-1} B(u,v)$ by Proposition~\ref{prop:rot}.
Since the $\vartheta_i$ have degree zero, Lemma~\ref{lem:detach}
now gives
\[
 d_1(xT^p)=-\sum_i a_i\{\vartheta_i,x\}T^{p+1}
          =-\{\mathcal W_D,xT^p\}.
\]
Proposition~\ref{prop:ht-limit} supplies the product and convergence.
\end{proof}

\section{The Jacobian algebra}\label{sec:jac}
In this section and the next assume that $D$ is maximal and
that $Y$ is smooth. Thus $D$ has a zero-dimensional stratum.
By \cite[Theorems~1.7--1.8]{LM} the loop mirror $Y$ of $X$ has
dimension $n$ and there is a canonical isomorphism of BV algebras
\[
         L\simeq\Gamma(Y,\textstyle\bigwedge^\bullet T_Y).
\]
For $f\in A_X$ the operator $-\{f,-\}$ becomes contraction
by $\dd f$ \cite[proof of Lemma~17.1]{LM}. We must therefore
compute the Koszul homology of $\dd_Y\mathcal W_D$. We do this
over the full coefficient torus. The loop cohomology of $(M,D,A)$,
which is the abutment, will then control specialization to every point
of that torus.

\subsection{Finiteness of the primitive functions}
We first bound the dimensions of the loci on which the
differentials of the primitive theta functions have a prescribed
rank. The essential finiteness statement follows from the
leading terms of fusion.

\begin{lemma}[The primitive theta morphism]\label{lem:finite-theta}
The morphism
$\Theta:Y\to\A^r$ given by $(\vartheta_1,\ldots,\vartheta_r)$
is finite.
\end{lemma}
\begin{proof}
Give $A_X$ its increasing contact filtration for $kD$.
Its associated graded is the boundary face algebra of
\cite[Theorems~1.5--1.6]{LM}. Denote by $z_{v,C}$ the symbol of
$\vartheta_{(v,C)}$ and by $z_i$ the symbol of $\vartheta_i$.
Write $\one_I=\sum_{i\in I}e_i$. For $I=I(v)\ne\varnothing$
the face product \cite[(5)]{LM} gives
\[
               z_{v,C}=z_{\one_I,C}\prod_{i\in I}z_i^{v_i-1}.
\]
Indeed multiplication by $z_i$ for $i\in I$ leaves the support
$I$ and component $C$ unchanged. Thus the unit and the finitely
many $z_{\one_I,C}$ generate the face algebra as a module over
$\C[z_1,\ldots,z_r]$.

Lift these module generators to their loop theta functions.
For a given element of $A_X$ express its highest contact symbol
in the generators, then subtract the same combination of lifts
with $z_i$ replaced by $\vartheta_i$. The contact bound strictly
decreases. By induction these lifts generate $A_X$ as a module
over $\C[\vartheta_1,\ldots,\vartheta_r]$. This proves finiteness
of $\Theta$.
\end{proof}

Write $Z\subset Y\times\mathbb T_D$ for the zero scheme of
$\dd_Y\mathcal W_D=\sum_i q_i\dd\vartheta_i$. Here and below
$\dd_Y$ is the differential over $\mathbb T_D$.

\begin{proposition}[The universal critical equations]\label{prop:regular-section}
The section $\dd_Y\mathcal W_D$ of the pullback of $T^*Y$ to
$Y\times\mathbb T_D$ is regular. Its Koszul complex is exact in
positive exterior degrees.
\end{proposition}
\begin{proof}
For $0\le s\le\min(n,r)$ let $Y_s$ be the locally closed
rank-$s$ locus of $\dd\Theta$. We claim $\dim Y_s\le s$.
Indeed let $V$ be an irreducible component of its reduction.
By Lemma~\ref{lem:finite-theta} the map from $V$ to the closure
of its image is generically finite. It is generically separable
in characteristic zero. At a general smooth point $y$ of $V$,
$\dd\Theta_y$ restricted to $T_yV$ thus has rank $\dim V$,
whereas its rank on $T_yY$ is $s$.

For fixed $y\in Y_s$ the fiber of $Z\to Y$ consists of those
$q\in(\C^\times)^r$ in the kernel of
\[
              \C^r\longrightarrow T_y^*Y,\qquad
              q\longmapsto \sum_i q_i\dd\vartheta_i(y).
\]
This linear map has rank $s$. Consequently
$\dim(Z|_{Y_s})\le \dim Y_s+r-s\le r$ for each nonempty
restriction. It follows that $\dim Z\le r$.

Locally $Z$ is defined by $n$ equations in a smooth scheme
of pure dimension $n+r$. By the height theorem each irreducible
component of $Z$ has codimension at most $n$, hence exactly $n$.
In the regular local rings along $Z$ the equations form part of
a system of parameters and thus a regular sequence. Away from
$Z$ the Koszul complex is locally contractible.
\end{proof}

\subsection{The edge and its specializations}
The preceding dimension bound permits exceptional fibers of
positive dimension over $\mathbb T_D$. We now use the height
spectral sequence to exclude them.

\begin{proposition}[The edge isomorphism]\label{prop:jac-edge}
The multiplicative edge in Theorem~\ref{thm:height} gives the
algebra isomorphism in \eqref{eq:jac-main}. The relative critical
scheme is finite free over the coefficient torus and its Koszul
resolution remains a resolution on every fiber.
\end{proposition}
\begin{proof}
\emph{Degeneration.}
By the polyvector comparison, the first page equipped with its
differential is the complex
\[
 \left(\Gamma(Y,\textstyle\bigwedge^\bullet T_Y)\otimes R_D,
                                    \iota_{\dd_Y\mathcal W_D}\right).
\]
A $u$-vector of coefficient height $p$ has total degree
$j=u+2p$. Contraction changes $(p,u)$ to $(p+1,u-1)$. Since
$Y\times\mathbb T_D$ is affine,
Proposition~\ref{prop:regular-section} gives
\[
 E_2=\mathcal O(Z)=\Jac_{R_D}(A_X\otimes R_D,\mathcal W_D).
\]
Indeed the image of the one-vectors is the ideal generated by
the relative derivatives of the potential. This page is supported
on $j=2p$. A differential $d_l$ shifts $(p,j)$ by $(l,1)$,
hence $u$ by $1-2l$. All differentials with $l\ge2$ vanish.

\emph{The edge.}
Let $F^p\LH^j(M,D,A;R_D)$ be the image of
$H^j(F^p\mathcal U_{\rm loc})$ in the abutment.
Strong convergence gives
\[
\begin{gathered}
 \LH^{2p}(M,D,A;R_D)=F^p\LH^{2p}(M,D,A;R_D),\\
 F^{p+1}\LH^{2p}(M,D,A;R_D)=0,\qquad \LH^{2p+1}(M,D,A;R_D)=0.
\end{gathered}
\]
In degree $2p$ projection to the filtration quotient and
identification with $E_2^{p,2p}$ therefore give an isomorphism
without a choice of splitting. The product of symbols is induced
by the filtered product, so these maps together give a unital
algebra isomorphism. They are $S$-linear. Multiplication by $T$
increases height by one and acts on the representatives by pole
inclusion, so the isomorphism is $R_D$-linear.

\emph{Specialization.}
Theorems~\ref{thm:fil} and~\ref{thm:pos} identify the underlying
module of the abutment with $H\otimes R_D$. Thus $\mathcal O(Z)$
is free of rank $\dim_\C H$ over $R_D$, and each fiber has that
positive length. Since $R_D$ is concentrated in even degrees,
the vanishing of the odd abutment also forces $H^{\rm odd}=0$.

Each term of the Koszul resolution is $R_D$-flat. Its degree-zero
homology is now known to be $R_D$-free. Starting at the
augmentation to $\mathcal O(Z)$, the short exact sequences of
successive kernels show inductively that all kernels are flat.
Tensoring with any $R_D$-algebra therefore preserves exactness.
Smoothness of $Y$ identifies the base changes of the differential
forms and their duals with the corresponding relative bundles
after base change. The resulting complex resolves the critical
scheme of the specialized potential.
\end{proof}

\section{Divisor classes and the Gross--Siebert mirror}\label{sec:gs}
It remains to compute the edge on the boundary classes. At
height one a degree-two class has symbol in $H^0(B_{\Omega,k})$,
with basis $1,\vartheta_1,\ldots,\vartheta_r$. The transverse
contacts determine the coefficients of the $\vartheta_i$. To
determine the constant coefficient we must also study limits
where a pole disappears.

\subsection{The evaluation mark}

\begin{proposition}[The symbol of a boundary divisor]\label{prop:primitive-mark}
Under the edge of Proposition~\ref{prop:jac-edge},
$\Phi_0([D_i])$ maps to $[q_i\vartheta_i]$.
\end{proposition}
\begin{proof}
\emph{The lift to height one.}
Let $\sigma_i$ be the canonical section of $\mathcal O_M(D_i)$
and represent $[D_i]$ by its supported first Chern class. Pull
this class back by evaluation at the distinguished mark $0$
on the principal graph, cap with the principal class and then
apply the weighted proper trace. By
Propositions~\ref{prop:systems} and~\ref{prop:aux-trace} this
represents the image of $\Phi_0([D_i])$.

At height zero the center lies in $X$ and $\sigma_i$ is
invertible there. The supported cap thus gives a lift to
$F^1\mathcal U$. At height one its support lies over the
configuration with all $k$ pole marks at $0$. Indeed on every
separation open the block containing $0$ has height zero, so the
cap vanishes on this block and on all the corresponding flags.
Under Proposition~\ref{prop:height-gr} the supported lift gives
an element of
\[
 H^2(\gr_F^1\mathcal U)=H^0(B_{\Omega,k})\otimes S.
\]
We compute the generic coefficient on each contact closure as
in Lemma~\ref{lem:affine-amplitude}.

\emph{Simple contact.}
Near a general contact with $D_j$ use a local equation $x_j$
of $D_j$. The chart of Lemma~\ref{lem:principal} on the locus
of pole loss zero gives
\[
              x_j(f(w))=(w-s)u_j(w),\qquad u_j(0)\ne0 ,
\]
where $s$ is the common position of the $k$ pole marks. For
$i=j$ the evaluation section is represented by $-s u_j(0)$.
Its supported first Chern class cuts out $s=0$ with complex
multiplicity one. For $i\ne j$ the section is invertible near
the general contact. The multiplicity $k!$ of the principal
class cancels under division. The boundary degree vector $e_j$
gives multiplier $a_j$, so the coefficient of $\vartheta_j$
is $\delta_{ij}a_i$.

\emph{Arcs.}
At height one a point of the curve-labelled graph over an arc
must have $c(\beta)=1$. Before forgetting the evaluation record,
apply the trait construction of
Proposition~\ref{prop:scalar-test}. On a retained finite factor
approach the graph point by a trait from the locus of pole loss
zero, with the prescribed limiting label. Resolve the cleared
tuple by Lemma~\ref{lem:wedge}. The exceptional cycle, with
the multiplicities of the special fiber, has $D$-degree one.
Since $D$ is ample, exactly one exceptional component maps
nonconstantly and its multiplicity is one. The tree of exceptional
components joins it to the strict transform of the special arc.
Any intervening components map to points. The center of the
special arc therefore lies on the image of a rational curve of
class $\beta$.

By Lemmas~\ref{lem:bounded-degree} and~\ref{lem:one}, the images
for all such classes miss a common dense open of $X$. Over arcs
with centers there the principal graph has no point contributing
to the trace. This proves that the coefficient of $1$ is zero.

Thus the symbol is $a_i\vartheta_i$ at height one.
Proposition~\ref{prop:height-gr} gives
$H^2(F^2\mathcal U)=H^3(F^2\mathcal U)=0$. Upon localization
the symbol is $a_iT\vartheta_i=q_i\vartheta_i$ and the edge
takes its class modulo the critical ideal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jac}]
Combine Propositions~\ref{prop:jac-edge} and~\ref{prop:primitive-mark}
and sum $[D_i]$ to obtain the assertion on $c_1(TM)$.
\end{proof}

\subsection{The Gross--Siebert algebra}
To apply \cite[Theorem~E]{ILM}, choose a finitely generated
saturated sharp monoid $P\supset E$ in the numerical curve
lattice, with $A$ positive off zero and finite slices of bounded
$A$-degree. Indeed, the slice of the closed cone of curves at
$A$-degree one is compact by Lemma~\ref{lem:bounded-degree}.
Enclose it in a rational polytope in that hyperplane. The lattice
points in the cone over this polytope give such a $P$ by
Gordan's lemma.

By \cite[Theorem~E(ii)]{ILM}, the product in $R^{\rm loop}_{M,D,P}$
in the basis $\Theta_p$ is the finite sum
\begin{equation}\label{eq:gs-product}
 \Theta_p\Theta_{p'}
   =\sum_{s,\beta} N^{s,\beta}_{p,p'} Q^\beta\Theta_s,
\end{equation}
where $N^{s,\beta}_{p,p'}$ are the Gross--Siebert structure
constants in numerical class $\beta$. For every nonzero term,
boundary balancing \cite[Corollary~1.17]{GS} gives
\begin{equation}\label{eq:gs-balance}
           \nu(\beta)=v(p)+v(p')-v(s).
\end{equation}
Since $D$ is anticanonical, summing \eqref{eq:gs-balance}
over the components makes \eqref{eq:gs-product} homogeneous for
$|\Theta_p|=2|v(p)|$ and $|Q^\beta|=2c(\beta)$.

\begin{lemma}[The change of basis over the boundary torus]\label{lem:gs-rescale}
Extend \eqref{eq:boundary-torus} to $\C[P]$ by
$Q^\beta\mapsto q^{\nu(\beta)}$. The following are isomorphisms
of graded $R_D$-algebras with potential.
\[
 \begin{array}{ccccc}
 \mathcal R^{\rm GS}_{M,D}\otimes_{\C[P]}R_D &\longrightarrow&
 R^{\rm loop}_{M,D,P}\otimes_{\Q[P]}R_D &\longrightarrow&
 A_X\otimes_\C R_D\\[2pt]
 \vartheta_p^{\rm GS} &\longmapsto& \Theta_p &\longmapsto&
 q^{v(p)}\vartheta_p\\[2pt]
 W^{\rm GS} &\longmapsto& \sum_i\Theta_{e_i} &\longmapsto&\mathcal W_D .
 \end{array}
\]
\end{lemma}
\begin{proof}
The first map inverts the base change of \cite[Theorem~E(ii)]{ILM}.
The second is a graded change of basis. At each
$\ba\in(\C^\times)^r$ it is multiplicative by
\cite[proof of Corollary~7.22, p.~47]{ILM} applied to the
character $\beta\mapsto\ba^{\nu(\beta)}$. Hence it is
multiplicative over $R_D$, since the coefficients in
\eqref{eq:gs-product} become Laurent polynomials. Finally
$q^{v(e_i)}=q_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gs}]
Both maps in Lemma~\ref{lem:gs-rescale} identify the relative
derivations by conjugation, hence also the critical ideals.
On the quotients the edge of Theorem~\ref{thm:jac} sends
$\Phi_0([D_i])$ to $[q_i\vartheta_i]$, which corresponds to
$[\Theta_{e_i}]$ and thus to $[\vartheta_{e_i}^{\rm GS}]$.
\end{proof}

\subsection{Specializing the certificate}
Now fix $\ba=(a_1,\ldots,a_r)\in(\C^\times)^r$. Here $a_r$ is
arbitrary. Pull back along $q_i=a_iT$, with $T$ a Laurent
variable of degree two. The coefficient of $\beta$ becomes
$\chi_{\ba}(\beta)T^{c(\beta)}$, where
$\chi_{\ba}(\beta)=\ba^{\nu(\beta)}$. The weighted loop potential
becomes $TW_{\ba}$ with $W_{\ba}=\sum_i a_i\vartheta_i$.
Since $T$ is an invertible scalar, $TW_{\ba}$ and $W_{\ba}$
have the same relative critical ideal. By the base change
assertion of Proposition~\ref{prop:jac-edge} we obtain
\begin{equation}\label{eq:diag-cert}
 \LH^*(M,D,A;\C[E])\otimes_{\C[E],\,Q^\beta\mapsto
       \chi_{\ba}(\beta)T^{c(\beta)}}\C[T,T^{-1}]
   \ \simeq\ \Jac_{\C}(A_X,W_{\ba})\otimes_\C\C[T,T^{-1}].
\end{equation}
The images of the boundary classes on the right are
$[a_i T\vartheta_i]$. In particular the critical scheme of
$W_{\ba}$ on $Y$ has length $\dim_\C H$, with multiplicities.

Put $\Lambda_T=\C[T,T^{-1}]$ and take $\ba=(1,\ldots,1)$.
The left hand side of \eqref{eq:diag-cert} is then
$\LH^*(M,D,A;\Lambda_T)$. The following form of the comparison
uses only the loop cohomology algebras of $X$ and $(M,D,A)$ and
the boundary functions.

\begin{corollary}[The diagonal specialization]\label{cor:diagonal-edge}
Under the hypotheses of Theorem~\ref{thm:jac} there is a canonical
isomorphism of graded unital $\Lambda_T$-algebras
\[
 \kappa_T:\LH^*(M,D,A;\Lambda_T)\xrightarrow{\ \sim\ }
 H^*\bigl(L\otimes_\C\Lambda_T,-T\{W_D,-\}\bigr),
 \qquad \Phi_0([D_i])\longmapsto[T\vartheta_i].
\]
\end{corollary}
\begin{proof}
On polyvector fields the differential $-T\{W_D,-\}$ is
contraction by $T\dd W_D$. Proposition~\ref{prop:jac-edge}
ensures that after this specialization the Koszul complex
still resolves the critical scheme. The map from functions to
cohomology is therefore surjective with kernel the critical
ideal. Compose \eqref{eq:diag-cert} with the induced isomorphism
from the quotient to cohomology. This argument changes
coefficients on the polynomial form of loop cohomology and the resolved
Jacobian algebra. It requires no base change theorem for
spectral sequences.
\end{proof}

The coefficient map specifies what can be recovered from these
comparisons. If $\nu(\beta)=\nu(\beta')$, then
$Q^\beta$ and $Q^{\beta'}$ have the same image already over
$R_D$. Their contributions are combined in
Theorem~\ref{thm:gs}. On the diagonal $\ba=(1,\ldots,1)$,
\eqref{eq:diag-cert} combines all contributions of the same
anticanonical degree.

\part{Examples}\label{part:examples}
\section{The full toric boundary}\label{sec:toric}

We prove Theorem~\ref{thm:toric} by computing the collision of
two torus loops. The winding of the output is the sum of the
windings of the inputs. Their contact vectors need not add.
The difference will determine the curve monomial in the product.
We first do the calculation with effective curve coefficients,
then compare with the localized arc algebra of Arkhipov and
Kapranov. We allow arbitrary positive $k_i$ for which
$A=\sum_i k_iD_i$ is very ample.

\subsubsection*{Winding and contact}
Throughout, $M$ is smooth projective toric Fano, $X$ its dense
torus and $D$ its toric boundary. By Theorem~\ref{thm:pos},
$t^{\can}=0$. Write $N$ for the cocharacter lattice of $X$,
$N^\vee$ for its dual, and $u_i\in N$ for the primitive generator
of the ray of $D_i$. The dual toric divisor sequence is
\begin{equation}\label{eq:fanseq}
 0\longrightarrow G\xrightarrow{d_D}\Z^r
   \xrightarrow{U}N\longrightarrow0,\quad
 d_D(\beta)_i=D_i\cdot\beta,\qquad U(e_i)=u_i .
\end{equation}
Here $G=\operatorname{Hom}(\operatorname{Pic}(M),\Z)$ is the
integral curve lattice \cite[\S\S2.1--2.4]{AK}, and
$c(\beta)=\sum_i d_D(\beta)_i$.

A vector of $N$ lies in the relative interior of a unique cone
of the fan, since the fan is complete. Smoothness implies that
the primitive rays of that cone extend to a lattice basis.

\begin{definition}[Winding and the curve class of a collision]\label{def:toric-index}
The winding $u$ of a loop $\gamma$ in $X$ is given by
$\langle\xi,u\rangle=\ord_w\chi^\xi(\gamma)$ for every
character $\chi^\xi$, $\xi\in N^\vee$. Let $v(u)\in\N^r$
be the coordinates of $u$ in the primitive rays of its
smallest cone, extended by zero. For $u,u'\in N$ define
$\alpha(u,u')\in G$ by
\begin{equation}\label{eq:toricdefect}
 d_D(\alpha(u,u'))=v(u)+v(u')-v(u+u').
\end{equation}
We call $\alpha(u,u')$ the \emph{defect} of the two windings.
For a configuration with total boundary degree vector $\rho$
as in Definition~\ref{def:sheets}, put
\[
 p=\sum_i\rho_i=\sum_y\bigl(|v_y|+c(\beta_y)\bigr),\qquad
 m=k\cdot\rho=\sum_y\bigl(k\cdot v_y+d(\beta_y)\bigr).
\]
These are its \emph{height} and its weight, respectively.
When $A=kD$ this agrees with the height of
Section~\ref{sec:LG}. Let $F^p\sC_0$ denote the pointed complex
with support in height at least $p$ in every term of
\eqref{eq:ind}.
\end{definition}

\begin{lemma}[Effectivity of the defect]\label{lem:toric-index}
The contact of a loop of winding $u$ is $v(u)$.
The defect $\alpha(u,u')$ is effective and vanishes precisely
when $u,u'$ belong to a common cone. Moreover $E$ generates $G$.
\end{lemma}
\begin{proof}
In a smooth maximal cone containing $u$, the characters dual
to the ray basis are regular parameters. Their orders are the
coordinates of $u$. This proves the contact formula. Since
$Uv(u)=u$, \eqref{eq:fanseq} gives existence and uniqueness in
\eqref{eq:toricdefect}. Apply Lemma~\ref{lem:wedge} to the two
marked points $0,s$ of the source line and the family
\[
 \chi^\xi(\gamma_s(w))=
            w^{\langle\xi,u\rangle}(w-s)^{\langle\xi,u'\rangle}.
\]
For every monomial section $\chi^\xi s_0$ of $A$,
$\langle\xi,u_i\rangle\ge-k_i$. Thus the bounds
$k\cdot v(u),k\cdot v(u')$ suffice even on the total family.
The special winding is $u+u'$, so the exceptional cycle has
class $\alpha(u,u')$. Its class is zero precisely when the two
contact vectors add to $v(u+u')$, equivalently when their
combined support lies in a cone.

To see that $E$ generates $G$, take $b\in\N^r$. Write $b$ as a
sum of coordinate vectors and add the corresponding rays one at
a time. Summing \eqref{eq:toricdefect} over these additions gives
an effective class $\gamma_b$ satisfying
\[
                 d_D(\gamma_b)=b-v(Ub).
\]
For $\lambda\in G$ take the positive and negative parts of
$d_D(\lambda)=b^+-b^-$. The equality $Ub^+=Ub^-$ and injectivity
of $d_D$ give $\lambda=\gamma_{b^+}-\gamma_{b^-}$.
\end{proof}

\emph{Example.}
For the two-point boundary of $\PP^1$ order the rays as $1,-1$.
Then $v(1)=(1,0)$, $v(-1)=(0,1)$ and $v(0)=(0,0)$.
The loop $w/(w-s)$ has windings $1,-1$ at $0,s$ and specializes
to the constant loop $1$. Its defect is the line class $\ell$
since $d_D(\ell)=(1,1)$. Thus a collision with no remaining
contact can contribute a nonconstant curve. We next calculate
its multiplicity, and the analogous multiplicity for every fan.

\subsubsection*{Lifting the one-point classes}
\begin{lemma}[Lifts of the winding classes]\label{lem:toric-lift}
The filtration $F$ is complete and multiplicative, and
\[
 \gr_F^p\sC_0\simeq
 \bigoplus_{\substack{u\in N,\ \beta\in E\\ |v(u)|+c(\beta)=p}}
                 C^*(X;\C)[-2p],
 \qquad H^j(F^p\sC_0)=0\quad (j<2p).
\]
Projection identifies $H^{2p}(F^p\sC_0)$ with
$H^{2p}(\gr_F^p\sC_0)$. Denote the image in $H^*(\sC_0)$ of
the unique lift of the unit for $(u,0)$ by $x_u$. For
$(u,\beta)$ the image is $Q^\beta x_u$.
\end{lemma}
\begin{proof}
\emph{The filtration.}
By Lemma~\ref{lem:finite}, at each weight the condition on the
total boundary degree vector is open and closed. The height is
additive on separation loci and preserved under collision.
As $A$ and $-K_M$ are ample, their degrees bound each other by
positive multiples on $E$. Together with
$|v|\le k\cdot v\le(\max_i k_i)|v|$, this gives constants
$C_1,C_2>0$ with $C_1p\le m\le C_2p$ for configurations of
height $p$ and weight $m$. Thus the height filtration is complete
by the weight construction. The product respects these supports
by the assignment and localization argument of
Proposition~\ref{prop:filtered-radial}.

\emph{The quotient of height $p$.}
Each nonempty group of pole marks separated from the evaluation
mark has positive height. For a pointed cochain of height at least
$p$, its product with such a boundary factor has height at least
$p+1$. Thus in $F^p/F^{p+1}$ the prescription off the origin is
zero. By the pullback \eqref{eq:ind} and localization, the quotient
is a direct sum over weights of the complexes supported where all
pole marks coincide with the evaluation mark. Only finitely many
weights occur by the inequalities just proved.

At this single marked point $\rho$ determines $u=U\rho$ and
$d_D(\beta)=\rho-v(u)$, hence also $\beta$. In a character basis
a loop of winding $u$ has coordinates
\[
          w^{\langle\xi_j,u\rangle}a_j(w),\qquad
                  a_j(w)\in\C\llbracket w\rrbracket^\times,\quad 1\le j\le n.
\]
The constants $a_j(0)$ vary in $X$ and all higher coefficients
are free. Proposition~\ref{prop:site-actions} gives the summand
$C^*(X;\C)[-2p]$. Finiteness also follows directly from
$|v(u)|\le p$, $c(\beta)\le p$ and Lemma~\ref{lem:bounded-degree}.

\emph{Lifts.}
The bound in cohomology follows first by finite extensions
and then by the inverse limit, since both degrees $j,j-1$
vanish below $2p$. The next tail starts in degree $2p+2$,
so the long exact sequence gives the asserted isomorphism.
Translation \eqref{eq:dummy} on the divided symbols has
coefficient one and raises height by $c(\beta)$.
\end{proof}

\subsubsection*{The two-point calculation}
\begin{proposition}[Fusion and divisors]\label{prop:toric-products}
In the polynomial form of $H^*(\sC_0)$, $x_0=\one$,
$x_{u_i}\bmod\Lplus=[D_i]$, and
\begin{align}
 x_u x_{u'}&=Q^{\alpha(u,u')}x_{u+u'},\label{eq:toricmult}\\
 \sum_i\langle\xi,u_i\rangle x_{u_i}&=0
                       \qquad(\xi\in N^\vee).\label{eq:linrel}
\end{align}
\end{proposition}
\begin{proof}
\emph{Step 1. The support of the product.}
All classes are homogeneous, hence polynomial by
Theorem~\ref{thm:pos}. In degree zero reduction identifies
$x_0$ with the unit. Put $p=|v(u)|+|v(u')|$.
By Lemma~\ref{lem:toric-lift} it suffices to compute the
product of the two lifts in $H^{2p}(\gr_F^p\sC_0)$.
There are no detached groups at that height. Writing
$m=k\cdot v(u)$ and $m'=k\cdot v(u')$, the divided
coefficient of the two-point operation is
\[
            \binom{m+m'}{m}\frac{m!\,m'!}{(m+m')!}=1 .
\]

\emph{Step 2. Closure of the prescribed windings.}
On the separation locus a character of the input loop is
$w^a(w-s)^{a'}$ times a unit. We must show that the two powers
can be divided out in a finite-factor presentation across $s=0$.
This determines the multiplicity as well as the output winding.

For a character basis choose $K\ge1$ bounding the polynomial
degrees in the affine generators of the characters and their
inverses. Write
\[
 h=w^m(w-s)^{m'},\qquad W=w^{m+1}(w-s)^{m'+1}.
\]
For a basis character $\chi^\xi$ put
$a=\langle\xi,u\rangle$, $a'=\langle\xi,u'\rangle$.
Then $|a|\le Km$, $|a'|\le Km'$ by the pole bounds. Impose
the monic remainder equations
\[
 P_\pm=w^{Km\pm a}(w-s)^{Km'\pm a'}
       \ \mid\ h^K\chi^{\pm\xi}(\gamma).
\]
They hold on the reduced separated locus of windings $u,u'$. Since $P_\pm\mid W^{2K}$,
they are finite closed tests, and the quotients modulo $W^b$
are determined by the numerators modulo $W^{b+2K}$ even at
$s=0$. Moreover $P_+P_-=h^{2K}$, so cancellation shows that
the quotients are inverse units. Conversely arbitrary basis
units give such loops by multiplying back the character
powers. The monomial inequalities of Lemma~\ref{lem:toric-index}
give the required bounds. These identifications are inverse
after the indicated refinements.

The finite unit jets are open in vector bundles over the
$s$-line. Hence the separated part is dense and the reduced
cut is its closure. Since $U\rho=u+u'$ and
$\rho=v(u)+v(u')$, there is only one possible curve label on
the central fiber, namely $\alpha(u,u')$ by \eqref{eq:toricdefect}.
The projection of the labelled closure onto this locus is proper,
has dense image on the separated part and is bijective. It is
therefore a homeomorphism. The parameter $s$ is a coordinate
transverse to the central fiber in the unit-jet presentation.
Specialization along the inward ray consequently gives multiplicity
$+1$. This proves \eqref{eq:toricmult}.

\emph{Step 3. Linear relations.}
For the linear relation take the connecting homomorphism
\[
 H^1(X)=H^1(\gr_F^0\sC_0)\longrightarrow H^2(F^1\sC_0)
                         \xrightarrow{\sim} H^2(\gr_F^1\sC_0).
\]
A group of pole marks separated from the evaluation mark
and carrying the principal class at height one has a single
transverse contact $e_i$ on its dense locus. Its boundary degree
vector is $e_i$. Since $Ue_i\ne0$, it cannot specialize to an
arc in $X$ with a positive curve label. If its position is $s$,
the character at the fixed evaluation mark acquires the factor
$(-s)^{\langle\xi,u_i\rangle}$. This contributes
$\langle\xi,u_i\rangle$ times the angular generator in the
$s$-plane. By Lemma~\ref{lem:koszul} the connecting map sends
the angular class of $\chi^\xi$ to the corresponding linear
combination of the ray symbols. Its image in $H^2(\sC_0)$
vanishes by exactness, giving \eqref{eq:linrel}.

\emph{Step 4. Reduction of the ray classes.}
On restriction to pole loss zero, height becomes contact length.
Cap the principal graph with the supported class of the section
of $\mathcal O(D_i)$ at the fixed evaluation mark. This lift of
$[D_i]$ has length at least one. In length one its section
is $-s$ times a unit for contact $e_i$ and invertible for
the other contacts. The simple zero has sign $+1$ and the
factor $k_i!$ cancels in the divided convention. The two
lifts thus agree in length one and hence in degree two,
since length at least two starts in degree four.
\end{proof}

For the two rays of $\PP^1$, Steps~2 and~3 give
$x_1x_{-1}=Q^\ell$ and $x_1=x_{-1}$. Step~4 identifies their
common reduction with the point class.

\subsubsection*{A presentation over the effective monoid}
To compare with quantum cohomology we isolate the algebraic
consequence of the collision formula. The use of the positive
and negative parts of a vector avoids division by any divisor
class.

\begin{definition}[The algebra of winding classes]\label{def:toric-ring}
Over $\C[E]$ put
\[
 R=\bigoplus_{u\in N}\C[E]X_u,\quad
 X_uX_{u'}=Q^{\alpha(u,u')}X_{u+u'},\quad |X_u|=2|v(u)|.
\]
Set
\[
 R_{\rm div}=R\big/\Big(\sum_i\langle\xi,u_i\rangle X_{u_i}
                                     :\xi\in N^\vee\Big).
\]
This product is associative since both iterated defects have
image $\sum_{j=1}^3 v(u_j)-v(\sum_{j=1}^3u_j)$ under $d_D$.
The unit is $X_0$ and the grading follows by summing the
entries of \eqref{eq:toricdefect}.
\end{definition}

\begin{lemma}[A presentation by divisor classes]\label{lem:toric-presentation}
Let $B$ be a graded-commutative $\C[E]$-algebra free of rank $\dim H$
with nonnegative grading. Suppose $B/\C[E]_{>0}B=H$ and
$b_i\in B^2$ lift $[D_i]$. If the $b_i$ satisfy the linear
relations \eqref{eq:linrel} and, for $\lambda\in E$,
\[
      b^{d_D(\lambda)^+}=Q^\lambda b^{d_D(\lambda)^-},
\]
where the two exponents are the positive and negative parts of the
signed vector, then $X_u\mapsto b^{v(u)}$ induces an
isomorphism $R_{\rm div}\to B$.
\end{lemma}
\begin{proof}
In \eqref{eq:toricdefect} subtract the componentwise minimum
of $v(u)+v(u')$ and $v(u+u')$ from both vectors, apply the
assumed relation and multiply the common monomial back.
This proves multiplicativity without cancellation in $B$.
The special fiber of $R$ is the Stanley--Reisner ring. Products inside a cone have zero defect, and a product
leaving a cone acquires a positive defect at the first such
step. Monomials supported in cones correspond bijectively
to $N$. By the classical presentation
\cite[Proposition~2.3]{AK}, $R_{\rm div}$ reduces to $H$,
and the map reduces to the identity. Homogeneous lifts of
a basis of $H$ generate both modules by induction on degree,
since every positive curve monomial has positive degree.
The composite of the free module on these lifts with
$R_{\rm div}\to B$ is a surjection of free modules of the
same finite rank, hence invertible by the determinant.
Both surjections are therefore isomorphisms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:toric}]
\emph{Step 1. The polynomial algebras.}
Write $X^b=\prod_i X_{u_i}^{b_i}$ for $b\in\N^r$.
Telescoping gives
\[
          X^b=Q^\gamma X_{Ub},\qquad d_D(\gamma)=b-v(Ub).
\]
Write $d_D(\lambda)=b^+-b^-$ for $\lambda\in E$. Then
$Ub^+=Ub^-$ and $\gamma_{b^+}=\lambda+\gamma_{b^-}$.
Thus $X^{b^+}=Q^\lambda X^{b^-}$ already in $R$.
By Proposition~\ref{prop:toric-products}, the elements $x_{u_i}$
satisfy these relations and the linear ones, and they lift $[D_i]$.
Theorems~\ref{thm:fil} and~\ref{thm:pos} give the required free
module for Lemma~\ref{lem:toric-presentation}.

For the quantum algebra take $b_i=[D_i]$. We use the computation
of McDuff and Tolman in the notation of Gonz\'alez and Iritani
\cite[Introduction, (2), and Remark~3.9]{GI}. For toric Fano
varieties the normalized Seidel elements equal the divisor
classes and satisfy the multiplicative relations of Batyrev.
For $\lambda\in E$ the terms in the relation are polynomial by
the dimension axiom and ampleness of $-K_M$. The inclusion into
the localized coefficient module is injective on the free
basis $H$, so the relations hold over $\C[E]$. The linear
relations hold in $H^2(M;\C)$. Applying the lemma twice gives
\[
 \LH^*(M,D,A;\C[E])\ \xleftarrow{\ \sim\ }\ R_{\rm div}\
       \xrightarrow{\ \sim\ }\ \QH^*(M;\C[E]),\qquad
            x_{u_i}\longleftarrow X_{u_i}\longmapsto[D_i].
\]
Both maps induce the classical presentation in curve degree
zero. Complete on the free bases to obtain the assertion over
$\Lambda$.

\emph{Step 2. Comparison with the toric arc quotient.}
To identify the localization put
$G_+=\{\lambda\in G:d_D(\lambda)\in\N^r\}$. In the notation
of \cite[\S\S2--4]{AK}, $A=G$, $A_+=G_+$. For the irrelevant
locus $Z$ of the Cox construction, their arc quotient is
\[
 \Lambda^0 M=(\sL^+\A^r\setminus\sL^+ Z)/
       \operatorname{Hom}(\operatorname{Pic}(M),\C^\times),
\]
where $\sL^+$ denotes arcs and the quotient uses constant
torus elements. Its ring is generated by the hyperplane
classes $h_i$ of the constant coefficients with just the
linear relations \eqref{eq:linrel}
\cite[Proposition~3.3 and Corollary~3.5]{AK}. The Gysin
action of $Q^\lambda$ for $\lambda\in G_+$ is multiplication
by $h^{d_D(\lambda)}$. Shifting each series by
$w^{d_D(\lambda)_i}$ cuts out that many coefficient
hyperplanes of class $h_i$, and pullback by the shift is
the identity \cite[Propositions~4.3, 4.5 and Corollary~4.6]{AK}.

We explain the two coefficient changes. If $\lambda\in G_+$,
apply the telescoping calculation to $b=d_D(\lambda)\ge0$.
Since $Ub=0$ and $v(0)=0$, we get $\lambda=\gamma_b\in E$.
Thus $G_+\subset E\subset G$. Although both monoids generate
the same group, a curve in $E$ can have negative intersection
with a component of $D$.

Choose $g\in G_+$ by taking $d_D(g)=\sum_i(e_i+v(-u_i))$.
This vector is in the kernel of $U$ and is positive in every
coordinate. Each element of $G$ becomes an element of $G_+$
after adding a large multiple of $g$. In both algebras the
product of the respective generators with exponents $d_D(g)$
equals $Q^g$. Thus each generator is invertible over $\C[G]$,
and $h^{d_D(\lambda)}=Q^\lambda$ for every $\lambda\in G$.
The assignments
\[
 R_{\rm div}\otimes_{\C[E]}\C[G]\ \rightleftarrows\
 H^*(\Lambda^0M;\C)\otimes_{\C[G_+]}\C[G],
 \qquad X_u\longmapsto h^{v(u)},\quad h_i\longmapsto X_{u_i}
\]
are well defined by \eqref{eq:toricdefect} and the telescoping
identity. They are inverse since $X_u=X^{v(u)}$.
Under the comparison above, $X_{u_i}$ maps to $[D_i]$ in
$\QH^*(M;\C[G])$. Thus $h_i\mapsto[D_i]$ identifies the entire
localized arc algebra with small quantum cohomology as in
\cite[Theorem~4.7]{AK}.
\end{proof}

\subsection{The loop potential and the arc generators}
Write $z^u$ for the group-algebra monomial of $u\in N$.
Here $z^u$ is independent of the Euler class used in
Section~\ref{sec:cal}. The log volume form on the torus gives
the fundamental class of each winding component degree zero.
Multiplying a tuple of units by the character powers of $u$
identifies this component with the arc space of the torus.
The two-point calculation in Proposition~\ref{prop:toric-products}
with the curve labels forgotten gives $z^u z^{u'}=z^{u+u'}$.
Thus
\[
 A_X=\C[N],\qquad
 \mathcal W_D=\sum_i q_i z^{u_i},\qquad
 \partial_\xi\mathcal W_D=\sum_i\langle\xi,u_i\rangle q_i z^{u_i}
       \quad(\xi\in N^\vee),
\]
where $\partial_\xi$ is the logarithmic derivation attached to $\xi$.
On replacing $Q^\lambda$ by $q^{d_D(\lambda)}$, the map
\[
       X_u\longmapsto q^{v(u)}z^u
\]
respects \eqref{eq:toricmult} by \eqref{eq:toricdefect}.
It is a bijection on the rescaled free bases before taking the
linear relations. Those relations become precisely the logarithmic
derivatives. Thus on the coefficient torus the arc generator
$h_i$, the class $x_{u_i}$ and the function $q_i z^{u_i}$
give the same class. For $A=kD$ this is the edge computation. The symbol of $x_{u_i}$ is the transverse class with boundary degree vector $e_i$,
hence its weighted trace has symbol $q_i z^{u_i}$. This identifies
the two maps on generators. The computation of
Theorem~\ref{thm:toric} also gives the polynomial algebra before
any monomials are inverted.

\section{Projective space with two different boundaries}\label{sec:projective}
Let $M=\PP^n$, $n\ge1$, let $\ell$ be the class of a line
and put $q=Q^\ell$. We obtain the relation $x^{n+1}=q$ for
two choices of $D$. With the $n+1$ coordinate hyperplanes the
relation follows from the windings of torus loops. With just
one hyperplane the complement has zero loop cohomology.
In this case we shall recover the coefficient of $q$ directly
from a collision of two evaluation marks on the principal graph.

\subsection{The coordinate hyperplanes}
For the full toric boundary take the rays $e_1,\ldots,e_n$
and $-\sum_i e_i$. Writing $q_0$ for the coefficient of the
last ray, we obtain
\[
 \mathcal W_D=\sum_{i=1}^n q_i x_i+
                   \frac{q_0}{x_1\cdots x_n}.
\]
The equations $x_i\partial_{x_i}\mathcal W_D=0$ say
$q_i x_i=q_0/(x_1\cdots x_n)=h$ for every $i$. Consequently
\[
 \Jac_{R_D}(R_D[x_1^{\pm1},\ldots,x_n^{\pm1}],\mathcal W_D)
   \simeq R_D[h]/(h^{n+1}-q_0\cdots q_n).
\]
Indeed $h$ is a unit and $x_i=h/q_i$ defines the inverse substitution.
A line meets each hyperplane once, so $Q^\ell\mapsto q_0\cdots q_n$.
Over $\C[Q^\ell]$ the linear relations in the toric presentation
identify all the ray classes, and their product is $Q^\ell$.
Thus $h$ lifts the hyperplane class already in the polynomial
presentation. On the diagonal $q_i=T$ the equation becomes
$h^{n+1}=T^{n+1}$ and $[\mathcal W_D]=(n+1)h$.

\subsection{One hyperplane in projective space}\label{subsec:linear}
Let $M=\PP^n$, $n\ge1$, and $A=D=(X_0=0)$. Write $h=[D]$,
$q=Q^\ell$ for a line $\ell$ and $x_j=\Phi_0(h^j)$ for
$0\le j\le n$. Then $d(\ell)=1$, $c(\ell)=n+1$,
$\Lambda=\C\llbracket q\rrbracket$ and $\mathcal T=0$.

Here $X=\A^n$. We first determine what is forced by the grading.
We then compute the one scalar left undetermined. The computation
of incidence in Proposition~\ref{prop:linear-inc} will use the
same family with only one evaluation mark.

\begin{lemma}[The pole stages of $X$ and the grading constraint]\label{lem:linear-open}
For $X=\A^n$ the loop cohomology $\LH^*(X)$ vanishes. In the
loop cohomology of $(\PP^n,D,D)$, $x_0=\one$, $x_j=x_1^j$ for $j\le n$, and
$x_p x_{p'}=\lambda q\one$ if $1\le p,p'\le n$, $p+p'=n+1$,
for a single $\lambda\in\C$.
\end{lemma}
\begin{proof}
With the coordinate volume form, the affine pole stage and its
finite factor of negative coefficients are
\[
  F_m\sL\A^n=\left(\bigoplus_{j=1}^m w^{-j}\C^n\right)
                     \times\C\llbracket w\rrbracket^n
      \longrightarrow \A^{nm}.
\]
The omitted lattice is the standard lattice, of index zero.
The normalized complex on the finite factor is consequently
$\C[2nm]$ by \cite[Definition~3.18]{LM}. Successive groups
are concentrated in distinct degrees, so the maps of degree zero
vanish on cohomology. The filtered colimit is zero.

For $(\PP^n,D,D)$ the free frame of Theorem~\ref{thm:fil}
reduces to cup product, and $|q|=2n+2$. Thus degrees at most
$2n$ have no corrections, and degree $2n+2$ is spanned by
$q\one$. Associativity gives the same scalar for all $p,p'$.
\end{proof}

\begin{lemma}[The incidence multiplicity]\label{lem:linear-mult}
The collision of complementary conditions of codimensions
$p,p'$ as in Lemma~\ref{lem:linear-open} has multiplicity
$\lambda=1$.
\end{lemma}
\begin{proof}
\emph{Step 1. Locating the support.}
Choose a decomposition $\C^{n+1}=U\oplus V$ with $\operatorname{codim}U=p$,
$\operatorname{codim}V=p'$ and $X_0$ nonzero on each summand.
At the evaluation marks $0,s$ impose the supported Thom classes of $\PP(U)$
and $\PP(V)$. For $s\ne0$ the product prescription on each
assignment open is the trace of these caps on the two
evaluation graphs, including their closures when pole marks
reach the evaluation marks. Take the localization boundary with these
supports and then forget the evaluations by the proper trace.
Its support lies in the image at $s=0$ of the closure of the
incidences. On the complementary open the relative cochains
and their restriction data are zero. A nonzero cleared tuple
at zero would give the same center in two disjoint subspaces.
Consequently the boundary has support in pole loss at least one.

\emph{Step 2. Extracting the coefficient.}
The product has degree $2n+2$. A term of pole loss at least
two would have degree at least $4n+4$ by Theorem~\ref{thm:fil}.
The only possible contribution in pole loss one is therefore
$qH^0(M;\C)$. By Lemma~\ref{lem:translate}, projection onto
weight one on this quotient is the restriction
\[
 qH^0(M;\C)\longrightarrow qH^0(X;\C).
\]
This is an isomorphism since both spaces are connected. Thus
one pole mark of position $a$ suffices for the computation,
and the remaining contact must be zero. Write the cleared tuple
as $(w-a,G(w))$. By \eqref{eq:dummy}, $q\one$ is represented
here by the fundamental class of the smooth locus
\begin{equation}\label{eq:linear-loss}
                    a=0,\qquad G(0)=0 .
\end{equation}
Indeed the normal coordinates are $a$ and the $n$ entries
of $G(0)$, and division by $w$ leaves an unconstrained arc.
On this support the pole mark coincides with the evaluation
mark, so the separated term is empty. It suffices
to compute the multiplicity at a general point.

\emph{Step 3. Multiplicity at a general point.}
Use monic division by the completion polynomial $w(w-s)(w-a)$
and retain the coefficients $u,b,e$ of the remainder in the
basis $1,w,w(w-s)$. Thus
\[
 G=u+wb+w(w-s)e+w(w-s)(w-a)R,\qquad u,b,e\in\C^n .
\]
The series $R$ contains the remaining coefficients. Set $Y=(-a,u)$, $B=(1,b)$, and write $\pi_U,\pi_V$ for
the two projections. The necessary equations on the closure
are
\[
       Y\in U,\quad Y+sB\in V
           \quad\Longleftrightarrow\quad Y=-s\pi_U B .
\]
Indeed $Y=F(0)$ and $Y+sB=F(s)$. The two projections
give $\pi_VY=0$ and $\pi_UY=-s\pi_U B$. These equations persist
on taking the closure even when one of the vectors vanishes.
For general $b$, $\mu=(\pi_U B)_0\notin\{0,1\}$ since $X_0$
is nonzero on both summands. Thus $a=s\mu$ avoids both marks
for $s\ne0$, and
\[
 (0,G(a))=s(\mu B-\pi_U B)+s^2\mu(\mu-1)(0,e).
\]
The linear coefficient is nonzero because $\pi_U$ has only
eigenvalues $0,1$. Near a general point of \eqref{eq:linear-loss}
and for small nonzero $s$ the solution therefore has unique
evaluations and no common zero. It is transverse, since
$Y\mapsto(\pi_VY,\pi_UY)$ is an isomorphism. The inward
boundary of this single graph over $s,b,e,R$ is
\eqref{eq:linear-loss} with multiplicity $+1$ by the
complex orientation.
\end{proof}

This computation already determines the ring. We next calculate
the normalization of the evaluation lifts without assuming any
comparison with a quantum connection. Recall the matrix $C_t$
of Proposition~\ref{prop:inc-op} and the solution $P$ of
Lemma~\ref{lem:cal-factors}.

\begin{proposition}[Incidence for a single hyperplane]\label{prop:linear-inc}
In the classical basis $1,h,\ldots,h^n$ the matrix $C_0$
and the solution $P=\sum_{d\ge0}q^dP_d$ of the normalization
equation satisfy
\[
 C_0(h^j)=
 \begin{cases}h^{j+1}&j<n,\\ q\one&j=n,\end{cases}
 \qquad
 P_0=\id,\qquad P_d(h^j)=
 \frac{(h+dz)^j}{\prod_{i=1}^d(h+iz)^{n+1}}\quad(d>0).
\]
In particular the evaluation lifts are normalized,
$P_-=P$, $P_+=\id$ and $\tau_A(0)=0$.
\end{proposition}
\begin{proof}
\emph{Incidence.}
The degree and \eqref{eq:cal-classical} allow only a multiple
of $q\one$ on $h^n$ as correction, already visible at $z=0$.
Represent $h^n$ by $[1:b_*]\in X$. Incidence of a pole mark
at $0$ forces a common zero, since otherwise the
center belongs to $D$. In the graph with one pole mark the
affine evaluation $[1:y]$ satisfies $G(0)=-ay$ with
$a,y$ free. The locus $a\ne0$, $G(a)\ne0$ is dense in this
chart. Intersecting $y=b_*$ with $a=0$ is transverse and
forgetting $y$ gives \eqref{eq:linear-loss} isomorphically.
Its class is $q\one$.

\emph{The normalization equation.}
The equation for $P$ now reads
\[
 (h+dz)P_d(h^j)=
 \begin{cases}P_d(h^{j+1})&j<n,\\P_{d-1}(\one)&j=n.\end{cases}
\]
Here $C_0$ is independent of $z$, so the evaluation lifts are
normalized by Lemma~\ref{lem:normalized}. Left multiplication
by $h$ in the recurrence is classical. Solving in $H(\!(z)\!)$
gives the formula, with only negative powers for $d>0$.
Since $C_0(\one)=h$, Theorem~\ref{thm:cal} gives $\tau_A(0)=0$.
\end{proof}

\begin{corollary}[Loop cohomology of projective space]\label{cor:linear-ring}
For $x=x_1$,
\begin{equation}\label{eq:linear-ring}
 \LH^*(\PP^n,D,D;\Lambda)
      \simeq\Lambda[x]/(x^{n+1}-q)\simeq\QH^*(\PP^n;\Lambda).
\end{equation}
The polynomial form, localized at $q$, is the localized
Arkhipov--Kapranov arc algebra for $\PP^n$.
\end{corollary}
\begin{proof}
The two lemmas give the indicated relation and free basis
$1,x,\ldots,x^n$ over $\C[q]$ before completion. For the
quantum product see \cite[calculation following (66)]{FP}.
The arc quotient of \cite[\S1, Corollary~4.6 and
Theorem~4.7]{AK} is the projectivization of $\C^{n+1}\llbracket w\rrbracket$.
Simultaneous multiplication by $w$ imposes $n+1$ coefficient
hyperplanes. Its localized ring is therefore
$\C[q,q^{-1},x]/(x^{n+1}-q)$, with $x$ the hyperplane class.
Localizing the completion instead gives coefficients $\C(\!(q)\!)$.
\end{proof}

The two calculations agree on the hyperplane generator and the
line monomial. In the single-hyperplane calculation the nonzero
coefficient of the line comes from an incidence on the principal
graph despite the vanishing of the loop cohomology of $X$.

\section{Further examples and the scope of the loop mirror certificate}\label{sec:examples}
We end with three tests of the hypotheses. When there are no
rational curves, the curve monoid can be nontrivial even though
the product is classical. On the Hirzebruch surfaces $\mathbb F_2$
and $\mathbb F_3$ the negative section explains two distinct
limitations of the Fano argument.

\subsection{The absence of rational curves}
\begin{example}[No rational curves]\label{ex:curveless}
If every map $\PP^1\to M$ is constant, the monoid of classes of sums of rational curves
$E_{\rm rat}$ is zero. Over this monoid Theorem~\ref{thm:fil}
gives only the loss-zero term. Incidence is $L_A$, so the
evaluation lifts are normalized and $t^{\can}=0$.
Extension of coefficients as in Section~\ref{sec:spec} gives
\[
  \LH^*(M,D,A;\Lambda)=(H\widehat\otimes\Lambda,\cup)
                      =\QH^*(M;\Lambda),
\]
since every component of a genus-zero stable map is constant.
Examples are abelian varieties (invariant differentials span
the cotangent spaces) and products of curves of positive genus
(Riemann--Hurwitz on each projection). Here $E$ need not be zero.
\end{example}

\subsection{Hirzebruch surfaces}
Take the full toric boundary of
$\mathbb F_j=\PP_{\PP^1}(\mathcal O\oplus\mathcal O(j))$ with
a very ample $A$ supported on it. Write $S$ for the section of
square $-j$ and $F$ for a fiber. The nef divisors $F,S+jF$
are respectively the pullback of $\mathcal O_{\PP^1}(1)$ and
the tautological quotient class. Their intersections with
$aS+bF$ are $a,b$. Hence
\[
 E=\N S+\N F,\qquad c(S)=2-j,\qquad c(F)=2,
\]
where the last two equalities follow by adjunction.

\begin{example}[A section of anticanonical degree zero]\label{ex:F2}
For $j=2$ formula \eqref{eq:bulkspace} gives
\[
 \mathcal T=\prod_{m\ge1}Q^{mS}H^2(\mathbb F_2;\C).
\]
Indeed a positive fiber coefficient gives $c\ge2$.
Order the rays as $(1,0),(0,1),(-1,2),(0,-1)$. The second
divisor is $S$. The two adjacent divisors meet $S$ once each.
Translation by $S$ changes the boundary degree vector of a transverse contact $e_2$ to
\[
          e_2+(1,-2,1,0)=(1,-1,1,0)
\]
without changing cohomological degree. Its weight is
$k_2+d(S)>0$.
More generally, translation by $mS$ increases
the weight by $m\,d(S)$ and preserves degree. This illustrates
exactly which terms the grading permits. It does not calculate
their coefficients in $t^{\can}$.
\end{example}

\begin{example}[A section of negative anticanonical degree]\label{ex:F3}
For $j=3$, the $Q^S$ coefficient in \eqref{eq:bulkspace} belongs
to $H^4$, since $c(S)=-1$. One can also test the proposal that
the sum of the primitive ray monomials should give a Jacobian
presentation. The rays are $(1,0),(0,1),(-1,3),(0,-1)$.
Over a characteristic-zero field $K$, let $a,b,c,d\in K^\times$.
For the four toric ray monomials put
$W=ax+by+cy^3/x+d/y$. Then
\[
 K[x^{\pm1},y^{\pm1}]/(xW_x,yW_y)
       \simeq K[y]/\big((d-by^2)^2-9ac\,y^5\big).
\]
Indeed the two logarithmic derivatives give
\[
              ax=cy^3/x,\qquad 3ax+by=d/y .
\]
Eliminating $x$ gives the displayed polynomial in $y$.
Its constant coefficient is $d^2\ne0$ and it has no common
root with $d-by^2$. Thus $y$ and $d-by^2$ are units in the
quotient, so $x=(d-by^2)/(3ay)$ gives the inverse map. The
polynomial has degree five, and the Jacobian algebra has
dimension five over $K$ for every choice of the four nonzero
coefficients.
For $K=\operatorname{Frac}\C\llbracket Q^S,Q^F\rrbracket$, the loop cohomology algebra
after extension of scalars to $K$ has dimension four by
Theorem~\ref{thm:fil} and the projective bundle formula.
\end{example}

Thus the simple sum of the four primitive monomials cannot give
the loop cohomology algebra in this example, even over the fraction field.
Here the section $S$ has negative anticanonical degree, so the height
argument of Part~\ref{part:mirror} does not apply.

\end{document}